\documentclass[11pt]{article}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\usepackage[T1]{fontenc}
\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,graphicx}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Symmetry, Molecularity and Algebraic Limit Cycles in Planar Chemical Systems},
  pdfauthor={Kerem Kat},
  pdfsubject={Reflection bounds for polynomial fields and the cost of reversibility for prescribed ovals},
  pdfkeywords={algebraic limit cycles, affine reflection, mass-action kinetics, molecularity, weak reversibility, polynomial potentials, local cyclicity}
}
\usepackage{xurl}
\usepackage{microtype}

\newcommand{\DeltaThree}{\Delta_3}
\newcommand{\dd}{\,\mathrm d}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\title{Symmetry, Molecularity and Algebraic Limit Cycles\\
in Planar Chemical Systems}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\url{https://orcid.org/0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
How does the geometry of a collection of limit cycles constrain the
field that realizes them? For a planar polynomial field of degree
\(d\ge1\), at most \(d-1\) limit cycles are individually invariant
under a fixed affine reflection. All are algebraic, even when the
field has no such symmetry. The bound is sharp.

In two-species mass-action systems of molecularity \(m\ge3\), at most
\(m-2\) positive limit cycles lie on one affine image of
\(y^2+V(x)=0\). Suppose \(V\) has degree \(2k\), positive leading
coefficient and \(2k\) simple real roots, with \(k\ge2\).
Realizing all \(k\) ovals requires molecularity exactly \(2k\)
under weak reversibility. For directed networks the minimum over
potentials is \(k+2\) for even \(k\) and for \(k=3\), and \(k+3\)
for odd \(k\ge5\). For two wells the trimolecular inequalities
force every preserving cubic field to vanish when both ovals are
positive. We characterize the joint multipliers in a reversible
quartic family and determine when a quintic potential oval can
have multiplier one in a cubic field.

A reversible system of molecularity four has exactly three positive
periodic orbits, all hyperbolic attractors on a smooth quartic.
Another has fifteen nested hyperbolic cycles near a center of local
cyclicity fifteen.
\end{abstract}



\section{Introduction}

A cubic polynomial field can have two limit cycles on a single
quartic potential curve. Can a chemical reaction network realize
both cycles using at most three molecules on each side of each
reaction? We show that this is impossible, whatever the position
and orientation of the ovals in the positive quadrant. Allowing up to four molecules
on each side suffices.

\newpage
\begin{center}\small
\begin{tabular}{@{}llr@{}}
\toprule
Principal results & Theorem & Page\\
\midrule
Vanishing of the cubic field for two wells & \ref{thm:sparse-obstruction} & \pageref{thm:sparse-obstruction}\\
Uniform reversible realization for two wells & \ref{thm:quartic-sharp-molecularity} & \pageref{thm:quartic-sharp-molecularity}\\
Joint multipliers of the two ovals & \ref{thm:multiplier-coordinates} & \pageref{thm:multiplier-coordinates}\\
Three attracting cycles on one smooth quartic & \ref{thm:three-positive-quartic} & \pageref{thm:three-positive-quartic}\\
Nested cycles in degrees four through eight & \ref{thm:quartic-fifteen} & \pageref{thm:quartic-fifteen}\\
Sharp bound for cycles sharing a reflection & \ref{thm:common-affine-reflection} & \pageref{thm:common-affine-reflection}\\
At most \(m-2\) positive cycles on one potential curve & \ref{thm:chemical-many-ovals} & \pageref{thm:chemical-many-ovals}\\
Minimum molecularity for weakly reversible networks & \ref{thm:all-wells-sharp} & \pageref{thm:all-wells-sharp}\\
Minimum over potentials for directed networks & \ref{thm:directed-well-parity} & \pageref{thm:directed-well-parity}\\
Multiplier one on a quintic oval & \ref{thm:quintic-multiplier-transition} & \pageref{thm:quintic-multiplier-transition}\\
Prescribed multipliers at the degree bound & \ref{thm:all-degree-distant-roots} & \pageref{thm:all-degree-distant-roots}\\
\bottomrule
\end{tabular}
\end{center}

The same question arises for any number of wells. Let \(V\) have
positive leading coefficient and \(2k\) distinct real roots, with
\(\deg V=2k\) and \(k\ge2\). The curve \(y^2+V(x)=0\) then has
\(k\) ovals. In a weakly reversible network the least molecularity
at which all of them can be positive limit cycles is \(2k\)
(Theorem~\ref{thm:all-wells-sharp}). The lower bound allows every
affine placement. A single placement works in the construction
once the potential is monic and the roots lie in \([-1,1]\).

One-way reactions change the answer. When the wells may vary,
the minimum drops to \(k+2\) for even \(k\) and for \(k=3\),
and to \(k+3\) for odd \(k\ge5\)
(Theorems~\ref{thm:threshold} and~\ref{thm:directed-well-parity}).
The gap between this minimum and the cost of prescribed wells
can itself grow without bound. For example, six narrow wells
can require only eight molecules, whereas geometric spacing of
the endpoints can force at least nine
(Theorem~\ref{thm:geometric-wells}).

Llibre and Zhao
\cite[Proposition~19]{LlibreZhao2007} exhibited a cubic system with two
limit cycles on a symmetric quartic potential curve. Bendjeddou and
Cheurfa \cite[Lemma~2.2 and Theorem~2.4]{BendjeddouCheurfa2011}
determined the complete cubic family preserving the symmetric curves
\(y^2+\delta(x^2-\alpha^2)(x^2-\beta^2)=0\) and gave conditions
under which both ovals are hyperbolic limit cycles. Neither construction imposes chemical constraints.

For mass-action systems, both polynomial coefficients and the reaction
graph constrain the dynamics. Craciun and Erban
\cite[Section~2]{CraciunErban2025} distinguish a bound on reactant
molecularity from a bound on both reactant and product molecularity,
and study algebraic cycles under these restrictions. We use the latter
convention. A two-species trimolecular realization has complexes
\[
 \DeltaThree=\{(i,j)\in\mathbb Z_{\ge0}^2:i+j\le3\},
\]
allows the zero complex, and assigns a positive rate to each displayed
reaction. Its mass-action field in concentrations \((u,v)\) is
\[
 (\dot u,\dot v)=\sum_{z\to z'}k_{zz'}u^{z_1}v^{z_2}(z'-z),
 \qquad z,z'\in\DeltaThree,\quad k_{zz'}>0.
\]
The graph may contain one-way arrows and may omit complexes or
reactions. A network is reversible if every reaction has its reverse
and weakly reversible if every reaction belongs to a directed cycle.
A limit cycle is an isolated nonstationary periodic
orbit. We call it positive if it lies in the open positive quadrant.
All affine changes of coordinates in this paper are invertible.

Plesa, Erban, Gasull and Craciun \cite[Theorem~5.3]{PlesaEtAl2026}
constructed a reversible quartic system with two attracting algebraic
cycles for one symmetric quartic potential. Their cubic example
with two algebraic cycles \cite[Theorem~4.5]{PlesaEtAl2026} has
coefficient vector \((1,5)\) at the source \(3X\), so its coordinate
sum violates the trimolecular constraint in the displayed coordinates.
Two questions remain for this construction. Could an affine placement
admit any trimolecular realization? And can a reversible
quartic construction succeed uniformly as the potential varies?

Let
\begin{equation}
 V_{\theta,c}(x)=\frac{x^4}{4}-\frac{x^2}{2}+\theta x+c,
 \qquad
 f_{\theta,c}(x,y)=\frac{y^2}{2}+V_{\theta,c}(x),
 \label{eq:potential-normal-form}
\end{equation}
and let \(\mathcal R_4\) be the set of pairs \((\theta,c)\) for which
\(V_{\theta,c}\) has four ordered simple real zeros
\(r_1<r_2<r_3<r_4\).  Every quartic with positive leading coefficient
and four simple real roots reduces to this form by an affine
coordinate change and a positive rescaling of its equation.

\begin{theorem}[Sharp molecularity]\label{thm:threshold}
For every \((\theta,c)\in\mathcal R_4\), the minimum molecularity
for realizing both ovals of \(f_{\theta,c}=0\) as positive limit
cycles, over all affine placements and directed two-species
networks, is four. The minimum is attained with a reversible network
and two hyperbolic attracting cycles. These are its only positive
periodic orbits. Moreover, no
trimolecular two-species system has two positive limit cycles on a single
affine image of \(y^2+V(x)=0\) for any real polynomial \(V\).
\end{theorem}

The lower bound rests on a stronger result about all fields
preserving the curve. Write a field of degree at most three in
chemical coordinates as
\(\sum_{i+j\le3}(p_{ij},q_{ij})u^iv^j\).
A source missing one species cannot consume it, and a source of
total degree three cannot increase the total number of molecules.
Thus trimolecular realizability requires
\begin{equation}
 p_{0j}\ge0,\qquad q_{j0}\ge0,\qquad
 p_{j,3-j}+q_{j,3-j}\le0\qquad (0\le j\le3).
 \label{eq:chemical-signs}
\end{equation}
We call these the twelve closed coefficient inequalities.

\begin{theorem}[Complete quartic-potential obstruction]
\label{thm:sparse-obstruction}
Fix \((\theta,c)\in\mathcal R_4\). Let \(F\) be a polynomial field
of degree at most three satisfying
\(F\cdot\nabla f_{\theta,c}=Kf_{\theta,c}\) for some polynomial \(K\).
Let \(T\) be an invertible affine map placing both ovals of
\(f_{\theta,c}=0\) in the open positive quadrant.
If the coefficients of the transformed field
\((T_*F)(Tz)=DT\,F(z)\) satisfy \eqref{eq:chemical-signs}, then
\(F=0\). In particular no nonzero field preserving the quartic
has a trimolecular realization there, even if neither oval is
required to be a periodic orbit.
\end{theorem}

The identity involving \(K\) says that the quartic is a Darboux
curve of the field. It holds whenever either oval is a periodic
orbit. Indeed the quartic is absolutely irreducible, as proved
below, so tangency along an oval makes \(f_{\theta,c}\) divide
\(F\cdot\nabla f_{\theta,c}\) by B\'ezout's theorem.
Without the chemical inequalities both ovals can be hyperbolic
limit cycles for every potential in the chamber
(Corollary~\ref{cor:nonvacuous}).
Even if we impose only the eight inequalities on the axes,
realizing either oval as a limit cycle forces finite-time escape
for an open set of positive initial conditions
(Theorem~\ref{thm:kinetic-escape}).

This restriction concerns a \emph{single} potential curve.
In \href{https://doi.org/10.5281/zenodo.25818589}{\emph{Algebraic Limit Cycles
and Local Cyclicity in Reversible Cubic Chemical Systems}} we obtain
\(W^a(3)\ge2\) on different carriers, a circle and an irreducible cubic.

\paragraph{Plan and further results.}
Sections~2 and~3 describe all cubic fields preserving the quartic
and determine when their ovals are isolated. Sections~4--8 prove
Theorem~\ref{thm:sparse-obstruction} by combining the homogeneous
coefficient inequalities with a test on the two chemical axes.
The proof of the obstruction uses neither isolation nor hyperbolicity.

Section~\ref{sec:quartic-sharp-molecularity} gives two constructions
in one placement throughout \(\mathcal R_4\). The first uses seventeen
reversible pairs. Its two attracting cycles exhaust the positive
periodic orbits, and their ordered multipliers recover the potential
parameters at fixed compression. The second uses fifteen pairs
forming a single circuit. For each displayed field the corresponding
pair count is minimal in its coordinates. Both constructions allow all
four stability assignments. We then choose rates giving at least
four hyperbolic cycles, exactly two of which are algebraic
(Theorems~\ref{thm:four-positive-quartic} and~\ref{thm:quartic-other-carriers}).

Write \(W(m)\) for the maximum number of positive limit cycles
in weakly reversible two-species systems of molecularity at most
\(m\), and \(W^a(m)\) for the corresponding algebraic count.
Plesa et al.\ \cite[Theorem~5.3]{PlesaEtAl2026} give two algebraic
cycles at molecularity four. By leaving the potential class we
obtain \(W^a(4)\ge3\) on one smooth quartic
(Theorem~\ref{thm:three-positive-quartic}).

For ordinary cycles Craciun and Erban give \(W(4)\ge6\)
\cite[Lemma~6]{CraciunErban2025}. Section~\ref{sec:nine-quartic}
gives nine hyperbolic cycles on seventeen pairs by perturbing
two Hamiltonian wells. A different perturbation gives
\(W(4)\ge15\) on a circuit of fifteen reversible pairs
(Section~\ref{sec:higher-rank-centers}). The number fifteen is
also the exact local cyclicity of the limiting center.

Section~\ref{sec:potential-degree-cutoff} completes the proof of
Theorem~\ref{thm:threshold} for potentials of arbitrary degree.
Section~\ref{sec:common-affine-reflection} treats orbits sharing a
reflection even when their carriers differ.
Section~\ref{sec:chemical-many-ovals} proves the chemical bounds
for several wells and constructs the reversible realization
attaining \(2k\). Section~\ref{sec:directed-well-cost} determines
how the directed cost depends on the wells. We return to a single
oval in Sections~\ref{sec:quintic-multiplier-transition}
and~\ref{sec:sharp-degree-distant-roots}. For cubic fields the
attainable multipliers at the degree cutoff change at a precise
root ratio. The signs of the chemical coefficients exclude all
these quintic ovals at molecularity three
(Theorem~\ref{thm:quintic-chemical-obstruction}). For each field degree \(m\ge3\) we construct an oval
at the cutoff admitting every positive multiplier.
Section~\ref{sec:chemical-even-attainment} constructs reversible
examples one degree below the cutoff.

\section{Quartic potentials and all preserving cubic fields}

Begin with \(\eta y_0^2+q(t)=0\), \(\eta>0\), and depress the
positive-leading quartic
\(q(t)=At^4+Bt^3+Ct^2+Dt+E\), \(A>0\), by
\(t=X-B/(4A)\).  If \(p=C-3B^2/(8A)\) is the resulting quadratic
coefficient, then its four centered real roots \(\xi_i\) give
\(p=-A\sum_i \xi_i^2/2<0\).  With
\[
 s^2=-\frac{p}{2A},
 \qquad t=sx-\frac{B}{4A},
\]
division by \(p^2/A\), followed by
\[
 y=\frac{\sqrt{2\eta A}}{|p|}\,y_0,
\]
gives \eqref{eq:potential-normal-form}.  Conversely, every member of
\(\mathcal R_4\) has two smooth ovals: the sign of \(V_{\theta,c}\) is
negative precisely on \((r_1,r_2)\cup(r_3,r_4)\), and a singular point on
\(f_{\theta,c}=0\) would be a common zero of \(V_{\theta,c}\) and its
derivative.  We shall use
\begin{equation}
 V'_{\theta,c}=x^3-x+\theta,
 \qquad
 H_{\theta,c}=f_{\theta,c}-\frac{xV'_{\theta,c}}4
 =\frac{y^2}{2}-\frac{x^2}{4}+\frac{3\theta x}{4}+c.
 \label{eq:potential-remainder}
\end{equation}
The four-root hypothesis also implies
\begin{equation}
 |\theta|<\frac{2}{3\sqrt3},
 \qquad r_1<-\frac1{\sqrt3},
 \qquad r_4>\frac1{\sqrt3};
 \label{eq:root-order-bounds}
\end{equation}
the first inequality is the positive discriminant of \(x^3-x+\theta\),
and the outer two follow by interlacing the roots of \(V\) and \(V'\).

\begin{proposition}[The two parameters are projective moduli]
\label{prop:projective-modulus}
Two normalized members \(f_{\theta,c}=0\) and
\(f_{\theta',c'}=0\) in \(\mathcal R_4\) are projectively equivalent over
\(\mathbb R\) if and only if
\[
 c'=c,
 \qquad \theta'=\pm\theta.
\]
Thus \((c,|\theta|)\) are genuine projective moduli.
\end{proposition}

\begin{proof}
After \(Y=\sqrt2\,y\), the projective closure is
\[
 G_{\theta,c}=X^4-2X^2Z^2+4\theta XZ^3+Y^2Z^2+4cZ^4=0.
\]
The polynomial \(Y^2+4V_{\theta,c}(x)\) is absolutely irreducible because
the four-root hypothesis makes \(V_{\theta,c}\) square-free and hence not a
negative square in \(\mathbb C[x]\).  If a real projective map identifies
two real loci, their transforms share a smooth real arc; B\'ezout's theorem
then identifies the complex projective curves.

The unique point at infinity is \([0:1:0]\).  It is singular with unique
tangent \(Z=0\), while every affine point is smooth.  An equivalence fixes
that point and tangent, hence is affine and triangular:
\[
 x'=Ax+B,
 \qquad Y'=Px+QY+R,
 \qquad AQ\ne0.
\]
In
\[
 G_{\theta',c'}(Ax+B,Px+QY+R,1)
 =\omega G_{\theta,c}(x,Y,1),
\]
comparison of \(Y^2,xY,Y,x^3,x^4,x^2,x,1\) gives
\[
 P=R=B=0,\qquad A^2=Q^2=\omega=1,\qquad
 c'=c,\qquad \theta'=A\theta.
\]
The identity and \(x\)-reflection give the converse.
\end{proof}

The symmetric biquadratics familiar from exact algebraic-limit-cycle
constructions \cite{LlibreZhao2007,BendjeddouCheurfa2011},
\begin{equation}
 y_0^2+\delta(x_0^2-\alpha^2)(x_0^2-\beta^2)=0,
 \qquad \delta>0,\quad 0<\alpha<\beta,
 \label{eq:classical-family}
\end{equation}
form only the codimension-one slice
\begin{equation}
 \theta=0,\qquad c=\frac{1-\chi}{4},\qquad
 \chi=\left(\frac{\beta^2-\alpha^2}{\beta^2+\alpha^2}\right)^2\in(0,1).
 \label{eq:classical-slice}
\end{equation}
Here \(4f_{0,c}=(x^2-1)^2+2y^2-\chi\).  We retain this slice below as an
explicit benchmark, but the theorem and its support-line proof range over all
of \(\mathcal R_4\).

\begin{proposition}[Complete cubic Darboux family]
\label{prop:complete-family}
For fixed \((\theta,c)\in\mathcal R_4\), every real polynomial vector field
\(F=(P,Q)\) of degree at most three for which \(f_{\theta,c}=0\) is a Darboux
curve has the four-parameter form
\begin{equation}
 \begin{aligned}
 L&=ax+by+\gamma,&
 R&=d+\frac{xL}{4},\\
 P&=yR,&
 Q&=LH_{\theta,c}-dV'_{\theta,c},&
 K&=yL,
 \end{aligned}
 \label{eq:complete-family}
\end{equation}
where \(F\mathbin{\cdot}\nabla f_{\theta,c}=Kf_{\theta,c}\).  Completeness includes
fields of degree below three.
\end{proposition}

\begin{proof}
The cofactor automatically has degree at most two, since
\(\deg(F\mathbin{\cdot}\nabla f_{\theta,c})\le6\) and
\(\deg f_{\theta,c}=4\).  (The zero cofactor causes no exception.)
At \(y=0\), the Darboux identity is
\[
 V'_{\theta,c}(x)P(x,0)=K(x,0)V_{\theta,c}(x).
\]
The polynomials \(V_{\theta,c}\) and \(V'_{\theta,c}\) are coprime because
the four roots are simple.  Therefore
\(V_{\theta,c}\mid P(x,0)\); since \(\deg P<\deg V_{\theta,c}\), both
\(P(x,0)\) and then \(K(x,0)\) vanish.  Hence
\(P=yR\), \(K=yL\), with \(\deg R\le2\) and \(\deg L\le1\).
After division by \(y\),
\[
 Q=Lf_{\theta,c}-V'_{\theta,c}R.
\]
Write \(L=ax+by+\gamma\) and let the six coefficients of \(R\) be
\(r_{20},r_{11},r_{02},r_{10},r_{01},r_{00}\).  The five terms of degree
greater than three in the last display have coefficients
\[
 \frac a4-r_{20},\quad \frac b4-r_{11},\quad-r_{02},
 \quad\frac\gamma4-r_{10},\quad-r_{01}.
\]
They belong respectively to the monomials
\[
 x^5,\qquad x^4y,\qquad x^3y^2,\qquad x^4,\qquad x^3y.
\]
Thus \(R=d+xL/4\), where \(d=r_{00}\); no higher-degree term remains, and
\(Q=LH_{\theta,c}-dV'_{\theta,c}\).  Direct substitution gives
\(F\mathbin{\cdot}\nabla f_{\theta,c}=yLf_{\theta,c}\).
\end{proof}

The example of Llibre and Zhao \cite[Proposition~19]{LlibreZhao2007}
is the choice \(\theta=0\), \(c=1/8\), \(d=20\), and \(L=8y\)
in \eqref{eq:complete-family}. The following argument supplies a
two-cycle field for every potential in the chamber, including the
asymmetric members.

Thus for a fixed placement the conditions \eqref{eq:chemical-signs}
are homogeneous linear inequalities in \((a,b,\gamma,d)\).
Theorem~\ref{thm:sparse-obstruction} asserts that their closed
solution cone is \(\{0\}\). The following example illustrates how
much the chemical conditions exclude.

\begin{corollary}[Two hyperbolic ovals without chemical constraints]
\label{cor:nonvacuous}
For every \((\theta,c)\in\mathcal R_4\), the complete family contains cubic
vector fields for which both components of \(f_{\theta,c}=0\) are hyperbolic algebraic limit
cycles.
\end{corollary}

\begin{proof}
Let \(\Gamma=\Gamma_1\cup\Gamma_2\) be the union of the two compact
ovals and put \(M=\max_\Gamma|xy|\). Take \(d=1\),
\(L=\varepsilon y\), with
\(0<\varepsilon<4/(1+M)\).  Then
\(R=1+\varepsilon xy/4>0\) on \(\Gamma\).  The restriction of the field to
\(f_{\theta,c}=0\) is \(R(y,-V'_{\theta,c})\), so it is
nonzero and each component is a periodic orbit. The regular defining
function \(f_{\theta,c}\) is a transverse coordinate. Since
\(\dot f_{\theta,c}=\varepsilon y^2f_{\theta,c}\), the multiplier of
the orbit \((x_j(t),y_j(t))\) of period \(T_j\) is
\[
 \exp\left(\int_0^{T_j}\varepsilon y_j(t)^2\,\dd t\right)>1,
 \qquad j=1,2,
\]
because \(y\) is not identically zero on either oval. Both
periodic orbits are therefore hyperbolic and isolated.
\end{proof}

\section{Orbit geometry of the complete Darboux family}

Before imposing the chemical inequalities we can settle the dynamical
question for the entire family. The sign of a single scalar decides
the direction of motion on each nonstationary oval. Comparing the
upper and lower arcs then determines isolation and stability. Let
\[
 \mathcal H=((f_{\theta,c})_y,-(f_{\theta,c})_x)
 =\bigl(y,-V'_{\theta,c}(x)\bigr).
\]

\begin{lemma}[Hamiltonian plus normal form]
\label{lem:orbit-normal-form}
The complete family \eqref{eq:complete-family} satisfies
\begin{equation}
 F=R\mathcal H+(0,Lf_{\theta,c}).
 \label{eq:orbit-normal-form}
\end{equation}
Consequently \(F|_{f_{\theta,c}=0}=R\mathcal H\), so \(R\) is the scalar speed around
each oval.
\end{lemma}

\begin{proof}
The first component is \(yR\), while
\[
 Q=L\left(f_{\theta,c}-\frac{xV'_{\theta,c}}4\right)-dV'_{\theta,c}
   =Lf_{\theta,c}-V'_{\theta,c}R.
\]
\end{proof}

On the curve, the four field parameters therefore determine a scalar
time change of the fixed Hamiltonian orbit geometry.

The following observation describes the unconstrained dynamics.
The chemical obstruction proved below is independent of it.

\begin{lemma}[Isolation and stability]
\label{lem:integrable-models}
A nonstationary oval of \(f_{\theta,c}=0\) is a limit cycle exactly
when \(bd\ne0\). In this case it is hyperbolic, with logarithmic
multiplier of sign \(\operatorname{sgn}(bdR)\) on that oval.
Otherwise it lies in a period annulus.
\end{lemma}

\begin{proof}
If \(d=0\), then \(R=xL/4\), and on either half-plane \(x\ne0\),
\[
 \frac{\dd}{\dd t}\left(\frac{f_{\theta,c}}{x^4}\right)
 =x^{-4}yLf_{\theta,c}-4f_{\theta,c}x^{-5}\frac{xyL}{4}=0.
\]
Thus
\begin{equation}
 I=\frac{f_{\theta,c}}{x^4}
 \label{eq:d-zero-integral}
\end{equation}
is a first integral.  If a candidate oval met \(x=0\), then \(R=0\) there
and the restricted field would be stationary.  A nonstationary oval
therefore avoids \(x=0\) and, by connectedness, lies in one of the two
half-planes.  On \(f_{\theta,c}=0\),
\(\nabla(f_{\theta,c}/x^4)=x^{-4}\nabla f_{\theta,c}\ne0\).  Compactness and
nonstationarity therefore give an annulus of nearby invariant regular
levels.

If \(b=0\), then \(L=L(x)\) and \(R=R(x)\).  Nonstationarity makes \(R\)
nonzero on the complete \(x\)-interval of an oval.  Choose a local primitive
\(\Psi'(x)=L(x)/R(x)\).  Equation \eqref{eq:orbit-normal-form} gives
\[
 \frac{\dd}{\dd t}\bigl(f_{\theta,c}e^{-\Psi(x)}\bigr)=0.
\]
The quartic is regular, so this first integral has nonzero gradient on the
oval.  Nearby regular levels are invariant closed curves, and the field
remains nonzero on them after shrinking the neighborhood.  Hence the oval
is not isolated.

Conversely, let the oval project to \([\alpha,\beta]\), put
\(y_+=\sqrt{-2V_{\theta,c}}\) and use subscripts \(\pm\) for the
two sheets. On the oval \(R\) has constant sign \(\sigma\ne0\).
Integrating the cofactor \(yL\) with \(\dot x=yR\) gives
\[
 \log\mu=\sigma\int_\alpha^\beta
 \left(\frac{L_+}{R_+}-\frac{L_-}{R_-}\right)\dd x
 =2\sigma bd\int_\alpha^\beta\frac{y_+}{R_+R_-}\,\dd x .
\]
The last integral is finite and strictly positive.
\end{proof}

The rational subcases \(b=\gamma=0\) and \(a=b=0\) have the explicit first
integrals \(f_{\theta,c}/R^2\) and \(f_{\theta,c}/R^4\), respectively.  The local
primitive above is needed for general \(b=0\); a zero Floquet exponent by
itself would not have proved non-isolation.

All four stability assignments occur without the chemical constraints.
For equal signs take \(d=1,\ a=\gamma=0\) and small nonzero \(b\).
For opposite signs take \(a=0,\ \gamma=4,\ d=-t\), with
\(0\ne t\in(r_2,r_3)\). Then \(R=x-t+bxy/4\) has opposite strict
signs on the ovals for sufficiently small \(|b|>0\). In each case
changing the sign of \(b\) reverses both stability assignments.

\section{Chemical inequalities and normalized placements}
\label{sec:chemical-placement}

\subsection{Coefficient inequalities}
In chemical coordinates \((u,v)\), expand
\[
 \widetilde F(u,v)=\sum_{(i,j)\in\DeltaThree}
 u^iv^jF_{(i,j)},
 \qquad F_{(i,j)}=(p_{ij},q_{ij}),
\]
and put \(m_{ij}=-p_{ij}-q_{ij}\) on \(i+j=3\).
In this notation the inequalities \eqref{eq:chemical-signs} read
\begin{align}
 (F_{(0,j)})_1&\ge0,&0\le j\le3,\label{eq:left-facets}\\
 (F_{(i,0)})_2&\ge0,&0\le i\le3,\label{eq:bottom-facets}\\
 -(1,1)\mathbin{\cdot}F_{(i,3-i)}&\ge0,&0\le i\le3.
 \label{eq:top-facets}
\end{align}
We use only the necessity of these conditions
\cite[Lemmas~1--2]{CraciunErban2025}.
Indeed, a reaction from \((0,j)\) cannot decrease the first coordinate,
one from \((i,0)\) cannot decrease the second, and one from a
total-degree-three source cannot increase total degree. Summing the
corresponding reaction vectors with positive rates proves the three
inequalities, including at a source with no outgoing arrow.

\begin{corollary}[Affine images of quartic potentials]
\label{cor:potential-affine-orbit}
The nonexistence conclusion of Theorem~\ref{thm:sparse-obstruction}
holds for every curve
\[
 \eta\,m(x,y)^2+q\bigl(\ell(x,y)\bigr)=0,
\]
where \(\eta>0\), \(q\) is a quartic with positive leading coefficient and four simple
real zeros, and the affine-linear forms \(\ell,m\) have independent linear
parts.  In particular it holds for every classical curve
\eqref{eq:classical-family} and every affine quartic
\[
 A(\ell(x,y)^2-r^2)^2+B\,m(x,y)^2=\eta,
\]
where \(A,B,r,\eta>0\), \(0<\eta<Ar^4\), and the affine-linear forms
\(\ell,m\) have independent linear parts.  Its modulus is
\(\chi=\eta/(Ar^4)\).
\end{corollary}

\begin{proof}
The depression and positive rescaling preceding
Proposition~\ref{prop:projective-modulus}, composed with the invertible map
\((x,y)\mapsto(\ell,m)\), sends the first display to a member of
\(\mathcal R_4\).  The classical formula is the slice
\eqref{eq:classical-slice}; its parameter is \(\chi=\eta/(Ar^4)\).
Composing any further affine chemical placement gives the theorem.
\end{proof}

The theorem concerns the full two-real-modulus quartic-potential chamber.
Proposition~\ref{prop:projective-modulus} shows that these curves are not
affine or projective copies of a single example. Other algebraic curves,
higher molecularity, and realizations with more species are outside its
scope. In particular, it supplies no class-wide upper bound on the number
of algebraic limit cycles in cubic mass-action systems.

\subsection{The placement and its vertex}

For the remainder of the proof fix \((\theta,c)\in\mathcal R_4\), write
\(V=V_{\theta,c}\), \(H=H_{\theta,c}\), and let
\(\Gamma=\{f_{\theta,c}=0\}\) denote the union of the two ovals.

\begin{lemma}[Affine normalization]
\label{lem:affine-normalization}
After a species swap, the \(y\)-reflection, the signed-tilt
\(x\)-reflection, and one common positive chemical scale, every invertible
placement of the complete curve
has the form
\begin{equation}
 u=x+ky+U,
 \qquad
 v=\rho w,
 \qquad
 w=\ell x+y+V_0,
 \qquad
 \rho>0,\qquad D=1-k\ell>0.
 \label{eq:normalized-chart}
\end{equation}
If \(\Gamma=\{f_{\theta,c}=0\}\), strict positive placement is equivalent to
\begin{equation}
 U>\max_\Gamma(-x-ky),
 \qquad
 V_0>\max_\Gamma(-\ell x-y).
 \label{eq:placement-bounds}
\end{equation}
In particular \(U>-r_1\); further inequalities below are extracted from the
appropriate supporting line rather than from finitely many sampled points.
These operations preserve the molecularity bound and
whether the two ovals are limit cycles.
\end{lemma}

\begin{proof}
Write the two rows of the linear part of an arbitrary affine placement as
\((\alpha,\beta)\) and \((\gamma,\delta)\), and put
\(\Delta=\alpha\delta-\beta\gamma\),
\(A=\alpha\delta\), and \(B=\beta\gamma\).  Since
\(\Delta=A-B\ne0\), either \(\Delta A>0\), or after swapping the two
chemical species, \(-\Delta B>0\).  The \(y\)-reflection preserves
\(f_{\theta,c}\), while \(x\mapsto-x\) sends
\(f_{\theta,c}\) to \(f_{-\theta,c}\).  Since the theorem is uniform in
signed \(\theta\), these maps make the selected diagonal entries
\(\alpha,\delta\) positive. Apply the common concentration scale
\(1/\alpha\), and set
\(k=\beta/\alpha\), \(\ell=\gamma/\delta\), and
\(\rho=\delta/\alpha\). This gives \eqref{eq:normalized-chart},
with \(D=\Delta/(\alpha\delta)>0\). No
independent species scaling is discarded: its ratio is \(\rho\).

Taking the minimum of each affine chemical coordinate on the compact set
\(\Gamma\) gives \eqref{eq:placement-bounds}; evaluating at \((r_1,0)\)
gives \(U>-r_1\).  Species exchange and positive scaling relabel or rescale
a reaction system, while the reflections act only on the original Darboux coordinates.
A common positive concentration scale multiplies each coefficient vector
of degree \(j\) by the same positive factor \(s^{1-j}\), where \(s\)
is the scale. A species swap permutes the inequalities. Thus these
reductions preserve the closed inequalities themselves.
\end{proof}

Under strict placement both full boundary lines miss the curve.
Write \((x_v,y_v)\) for their intersection in the original coordinates.
On \(w=0\) we have \(u=D(x-x_v)\), whereas on \(u=0\) with \(k\ne0\)
we have \(w=-D(x-x_v)/k\).

Write the affine factor \(L=ax+by+\gamma\) from
\eqref{eq:complete-family} in the new coordinates as
\begin{equation}
 L=\lambda u+\mu w+\nu.
 \label{eq:normalized-L}
\end{equation}
Its homogeneous linear part in the original coordinates is
\begin{equation}
 L_3(x,y)=a_*x+b_*y,\qquad
 a_*=\lambda+\ell\mu,\qquad b_*=k\lambda+\mu.
 \label{eq:homogeneous-L3}
\end{equation}
Let \(p^{\rm chem}_{ij},q^{\rm chem}_{ij},m^{\rm chem}_{ij}\) denote the
actual chemical coefficient margins in \((u,v)\).  For all chart computations, define
\begin{equation}
 \widehat p_{ij}=\rho^j p^{\rm chem}_{ij},
 \qquad
 \widehat q_{ij}=\rho^{j-1}q^{\rm chem}_{ij},
 \qquad
 \widehat m_{ij}=\rho^j m^{\rm chem}_{ij},
 \label{eq:chart-margin-scaling}
\end{equation}
and drop the hats.  Thus
\(\dot u=\sum p_{ij}u^iw^j\),
\(\dot w=\sum q_{ij}u^iw^j\), and on total degree three
\(m_{ij}=-p_{ij}-\rho q_{ij}\).  Every multiplier in
\eqref{eq:chart-margin-scaling} is positive, so all chemical facet signs and
zeros are unchanged.
The homogeneous rows below contain neither \(\theta\) nor \(c\).
The lower-degree coefficients retain both moduli throughout the exterior
and opposite-slope calculations.

\section{Strategy of the obstruction}

\begin{figure}[htbp]
\centering
\includegraphics[width=.79\linewidth]{quartic_charts.png}
\caption{Normalized placements in a finite window. The hyperbola
\(k\ell=1\) and its grey side are excluded by \(D>0\). Colors distinguish the five
arguments in Section~\ref{sec:charts}. The heavy horizontal ray has its own
argument. The origin belongs to the lower left case.}
\label{fig:charts}
\end{figure}

For reference, the notation in the proof of
Theorem~\ref{thm:sparse-obstruction} is summarized below.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Symbols & Meaning\\
\midrule
\(x,y\) & Potential coordinates on the original plane\\
\(u,v\) & Concentrations after the affine placement\\
\(u,w\) & Coordinates with \(w=v/\rho\) for coefficient tests\\
\(x_v,y_v\) & Potential coordinates of the chemical origin\\
\(k,\ell,D\) & Placement parameters with \(D=1-k\ell>0\)\\
\(d,L\) & Parameters of the speed \(R=d+xL/4\)\\
\(p_{ij},q_{ij},m_{ij}\) & Coefficients and margins in \eqref{eq:chart-margin-scaling}\\
\bottomrule
\end{tabular}
\end{center}

By \eqref{eq:normalized-chart}, the two numbers \(k,\ell\) describe
the directions of the chemical boundary lines. The translations
determine where the lines meet. Our task is to exclude every
nonzero choice of \(d,L\) in \eqref{eq:complete-family}, whatever
these directions and translations may be.

The cubic terms of the transformed field depend on the linear part
of the placement alone. They restrict the directions but cannot
detect whether the ovals lie in the positive quadrant. To use that
information we also evaluate the normal velocity on each boundary
ray. Section~\ref{sec:source-faces} develops both tests.

For \(d\ne0\), Section~\ref{sec:charts} combines the tests according
to the five cases in Figure~\ref{fig:charts}. The chart table indicates
the decisive step in each case. When \(d=0\) the field has the
common factor \(L\). Section~\ref{sec:zero-cone} uses zeros on
the boundary rays to force \(L=0\). Appendix~\ref{app:strict-to-closed}
records the inequalities for the individual branches.

\begin{center}
\begin{tabular}{@{}p{.22\textwidth}p{.69\textwidth}@{}}
\toprule
Affine chart & Exclusion mechanism\\
\midrule
\(k\ge0,\ \ell>0\) & Homogeneous coefficient inequalities and
zeros of the top polynomial.\\[3pt]
\(k>0,\ \ell=0\) & A top coefficient bounds \(k\). Two evaluations on
the coordinate axes then give opposite signs.\\[3pt]
\(k\le0,\ \ell\le0\) & The missing velocity and its derivatives
must be nonnegative along the chemical ray.\\[3pt]
\(k>0,\ \ell<0\) & Reflection orders the vertex. Roots on the two
boundary rays force incompatible signs of \(d\).\\[3pt]
\(k<0<\ell\) & A boundary root or monotonicity on the axis
excludes each possible ordinate of the vertex.\\
\bottomrule
\end{tabular}
\end{center}

\section{Two tests for the chemical inequalities}
\label{sec:source-faces}

\subsection{Degeneracies of the cubic part}

First consider what happens when an inequality becomes an equality
on an entire sector of directions. A linear combination of the
velocities may then lose its entire cubic part. We record what
this implies for the field parameters.

The cubic homogeneous part of \eqref{eq:complete-family} is
\begin{align}
 P_3&=\frac14ax^2y+\frac14bxy^2,\label{eq:P3}\\
 Q_3&=-\left(\frac a4+d\right)x^3-\frac14bx^2y
       +\frac12axy^2+\frac12by^3.\label{eq:Q3}
\end{align}

\begin{lemma}[Degeneracies of the cubic part]
\label{lem:homogeneous-degenerations}
Let \(F_3\) denote the homogeneous cubic part of a field in
\eqref{eq:complete-family}.
\begin{enumerate}
\item If a nonzero covector annihilates \(F_3=(P_3,Q_3)\) identically, then
  \(a=b=0\).
\item If \(F_3(1,t)=0\) for \(t\ne0\), then \(d=0\).
\end{enumerate}
In either case, a nonstationary quartic oval is not a limit cycle.
\end{lemma}

\begin{proof}
For a covector \((r,s)\), the coefficients of \(rP_3+sQ_3\), in descending
monomial order, are
\[
 -s\left(\frac a4+d\right),\quad
 \frac{ra-sb}{4},\quad
 \frac{rb+2sa}{4},\quad
 \frac{sb}{2}.
\]
If \(s=0\), the middle equations give \(a=b=0\).  If \(s\ne0\), the last,
third, and first equations successively give \(b=a=d=0\).

For the second assertion,
\[
 P_3(1,t)=\frac{t(a+bt)}4.
\]
When \(t\ne0\), its vanishing gives \(a+bt=0\); substitution in
\eqref{eq:Q3} gives \(Q_3(1,t)=-d\).  Apply
Lemma~\ref{lem:integrable-models}.
\end{proof}

\subsection{Eliminating the affine factor on a boundary line}

On either chemical axis the missing species has a nonnegative derivative
by \eqref{eq:left-facets}--\eqref{eq:bottom-facets}. On the preimage
of the axis we therefore know the sign of the normal velocity.
In \eqref{eq:complete-family} three of the four unknown coefficients
enter only through the affine factor \(L\). To eliminate them all
at once, we look for points where the coefficient of \(L\) in the
normal velocity vanishes. The quartic terms cancel, leaving an
equation of degree at most two.

\begin{lemma}[Boundary root]\label{lem:boundary}
On a line \(y=mx+n\) disjoint from both ovals, put
\[
 \phi(x)=f_{\theta,c}(x,mx+n),\quad
 E(x)=\phi(x)-x\phi'(x)/4,\qquad
 E(x)=\tfrac{m^2-1}4 x^2+\tfrac34(mn+\theta)x+c+n^2/2.
\]
Then \(\phi>0\) everywhere and
\begin{equation}
 \dot y-m\dot x=LE-d\phi',\qquad
 E(\xi)=0\ \Longrightarrow\ \xi\phi'(\xi)=4\phi(\xi)>0.
 \label{eq:boundary-root}
\end{equation}
On the horizontal axis \(y=0\) one has \(H_{\theta,c}(x,0)<0\) for
\(x\le r_1\) or \(x\ge r_4\).
\end{lemma}
\begin{proof}
The quartic \(\phi\) has no real zero and has positive leading
coefficient. Substitution of \eqref{eq:complete-family} gives
\eqref{eq:boundary-root}. At an outer root \(r\),
\(H_{\theta,c}(r,0)=-rV'(r)/4<0\). Its derivative
\(3\theta/4-x/2\) is positive to the left of \(r_1\) and negative
to the right of \(r_4\) by \eqref{eq:root-order-bounds}.
\end{proof}

Thus \(E(0)>0\), while \(E\) is negative wherever the line meets
\(y=0\) outside the outer roots. This supplies roots without solving
for any point of tangency.

Recall that \((x_v,y_v)\) is the chemical vertex in the original
coordinates. Denote the two restricted polynomials of
Lemma~\ref{lem:boundary} by \(\phi_w,E_w\) and \(\phi_u,E_u\).
In particular
\begin{equation}
 \dot w=LE_w-d\phi_w',\qquad
 \dot u=k(LE_u-d\phi_u')\quad(k\ne0)
 \label{eq:axis-tests}
\end{equation}
on the respective axes. Each expression is nonnegative on its
chemical half-line.

\section{Excluding a nonzero constant term in the speed}
\label{sec:charts}

Suppose \(d\ne0\) in \(R=d+xL/4\). We first record a consequence
of the homogeneous test that applies to all five cases. Write
\(M(u,w)=\sum_{j=0}^3m_{3-j,j}u^{3-j}w^j\).
If \(M\) vanishes at a strictly positive point then its nonnegative
coefficients all vanish. The covector
\((1+\rho\ell,k+\rho)\) then annihilates \(F_3\) and is nonzero
since \(D>0\). Lemma~\ref{lem:homogeneous-degenerations} gives
\(a=b=0\). The pure coefficients in \eqref{eq:pure-endpoints} below
give \(d\le0\) and, if \(k\ne0\), \(d\ge0\). For \(k=0\)
the top polynomial reduces to \(\rho d u^3\). Thus in every
case a zero on a positive ray would force \(d=0\).

\subsection{The \texorpdfstring{\(k>0,\ell>0\)}{k>0, l>0} chart}

Put
\[
 \sigma=k+\rho.
\]
Substitution of \(x=(u-kw)/D,\ y=(w-\ell u)/D\) into
\eqref{eq:P3}--\eqref{eq:Q3} gives the following identities.
They remain valid for either sign of each slope, where defined.
\begin{align}
 m_{30}+\sigma q_{30}&=\frac{\ell\lambda}{4D},&
 m_{03}+\frac{\sigma}{k}p_{03}&=-\frac{\rho\mu}{4D},
 \label{eq:positive-endpoints}\\
 \sum_{j=0}^3m_{3-j,j}k^{3-j}&=-\frac{\sigma b_*}{2},&
 \sum_{j=0}^3m_{3-j,j}\ell^j&=\sigma\left(d+\frac{a_*}{4}\right).
 \label{eq:positive-rays}
\end{align}
Closed facets initially give
\[
 \lambda\ge0,
 \quad \mu\le0,
 \quad b_*\le0,
 \quad d+a_*/4\ge0.
\]
Every equality is rigid.  If \(\lambda=0\), the first paired identity makes
\(m_{30}=q_{30}=0\), and \eqref{eq:pure-endpoints} gives \(d=0\).
If \(\mu=0\), the second pair similarly makes \(m_{03}=p_{03}=0\), again
forcing \(d=0\). Equality in either of \eqref{eq:positive-rays}
would be a zero on a strictly positive ray. Thus all four signs
are strict.

The remaining argument now tolerates nonnegative pure facets.  They are
\begin{equation}
 p_{03}=\frac{\mu k(1-k^2)}{4D^2}+\frac{dk^4}{D^3},
 \qquad
 q_{30}=\frac{\lambda(\ell^2-1)}{4D^2}-\frac d{D^3}.
 \label{eq:pure-endpoints}
\end{equation}
If \(0<k\le1\), put \(t=-\mu/\lambda>k\). Eliminating \(d\)
between the two inequalities gives
\[
 \ell^2-1\ge\frac{t(1-k^2)}{k^3}
 \ge\frac{1}{k^2}-1>\ell^2-1,
\]
where the last step uses \(k\ell<1\).
Finally, if \(0<\ell<1<k\), then \(d<0<a_*\) and \(b_*<0\).  The ray
\(y/x=-a_*/b_*>0\) lies inside the chemical cone; there \(L_3=0\) and the
top margin is \(\sigma d<0\).  Hence this whole chart is excluded with
closed facets.

\subsection{The endpoint \texorpdfstring{\(k=0,\ell>0\)}{k=0, l>0}}
\label{sec:kzero}

Here we can allow any \(d\). The first identity in
\eqref{eq:positive-endpoints} gives \(\lambda\ge0\), and
\(m_{03}=-\rho\mu/2\ge0\) gives \(\mu\le0\).
Two adjacent top facets are
\begin{align}
 m_{12}&=-\frac{\rho\lambda}{2}
         -\frac{1-3\rho\ell}{4}\mu,\label{eq:kzero-m12}\\
 m_{21}&=-\frac{1-3\rho\ell}{4}\lambda
         -\frac{-\ell+\rho(\ell^2-1)}{4}\mu.
 \label{eq:kzero-m21}
\end{align}
If \(\mu<0\), then \(m_{12}\ge0\) forces \(3\rho\ell\le1\).
Thus \(-\ell+\rho(\ell^2-1)<-\ell+\ell/3<0\), making
\(m_{21}<0\). Hence \(\mu=0\), and \(m_{12}\ge0\) forces
\(\lambda=0\). Now \(m_{30}+\rho q_{30}=0\) and \(q_{30}=-d\)
give \(d=0\).

\subsection{The horizontal boundary \texorpdfstring{\(\ell=0,\ k>0\)}{l=0, k>0}}
\label{sec:horizontal}

The closed inequalities give \(m_{30}=-(k+\rho)q_{30}\), hence
\(q_{30}=0\) and \(d=-\lambda/4\).
The second identity in \eqref{eq:positive-endpoints} and the first
in \eqref{eq:positive-rays} still give \(\mu\le0\) and
\(b=k\lambda+\mu<0\), since a zero on a positive ray is impossible.
If \(\lambda>0\), then
\((x,y)=(1,-\lambda/b)\) is a positive chemical direction on which
\(L_3=0\). Its top margin is \((k+\rho)d<0\). Therefore
\(\lambda<0\) and \(d>0\).

Expanding
\(\dot u=P+kQ,\ \dot w=Q\) at \(x=x_v+u-kw,\ y=w-V_0\) gives
\begin{equation}
 4m_{21}=(k^2+\rho k-1)\lambda+(k+\rho)\mu,\qquad
 4q_{20}=\lambda(x_v+3\theta)-\nu.
 \label{eq:horizontal-rows}
\end{equation}
The first inequality forces \(k<1\). On \(w=0\),
\(4E_w(x)=4c+2V_0^2+3\theta x-x^2\) has a positive root \(\xi\).
If \(x_v\le\xi\), then \(\dot w=-d\phi_w'(\xi)<0\) on the chemical
ray, including its endpoint. Hence \(x_v>\xi>0\).
In particular \(V_0>U/k\). On \(u=0\) the point \(x=0\)
has \(w=V_0-U/k>0\). There \(E_u(0)>0\) and
\(\phi_u'(0)=\theta+U/k^2>0\) by \eqref{eq:root-order-bounds}.
Hence \eqref{eq:axis-tests} gives \(\mu w+\nu>0\), so \(\nu>0\).
Now \(q_{20}\ge0\) forces \(0<x_v<-3\theta\).

Put \(t=-\theta>0\). By \eqref{eq:root-order-bounds},
\(\phi_w'(3t)=t(27t^2-4)<0\). Hence
\(E_w(3t)=\phi_w(3t)-3t\phi_w'(3t)/4>0\).
The positive root therefore satisfies \(\xi>3t>x_v\), a contradiction.

\subsection{The two nonpositive slopes}
\label{sec:nonpositive}

Let \(k\le0,\ \ell=-s\le0\). Write \(x_v=-h\), where
\(h=(U-kV_0)/D\ge U>-r_1\) since \(V_0>0\) and \(0<D\le1\).
On \(w=0\), put
\[
 \delta=1-s^2,\quad T=sV_0-\theta,\quad C=c+V_0^2/2,\qquad
 \phi_w=x^4/4-\delta x^2/2-Tx+C>0 .
\]
Here \(E_w=C-3Tx/4-\delta x^2/4\) has a positive root \(\xi\).
Indeed \(C>0\) and \(E_w(V_0/s)<0\) for \(s>0\), by
\(V_0/s>r_4\). For \(s=0\) use the negative leading coefficient.
At \(\xi\), \(\dot w=-d\phi_w'(\xi)\ge0\), hence \(r=-d>0\).
Write
\[
 J(x)=\dot w=(\alpha x+\beta)E_w+r\phi_w'.
\]
Since \(J\) has nonnegative coefficients in \(u=D(x+h)\), all
derivatives of \(J\), including order zero, are nonnegative on
\(x\ge-h\). At zero the first three conditions give
\begin{equation}
 C\beta\ge rT,\qquad C\alpha\ge3T\beta/4+r\delta,\qquad
 3T\alpha+\delta\beta\le0 .
 \label{eq:axis-derivatives}
\end{equation}

If \(T>0\), then \(\beta>0\). For \(\delta\ge0\) the last two
inequalities contradict each other. For \(\delta=-\varepsilon<0\),
the negative value of \(E_w\) gives \(9T^2>16\varepsilon C\).
Consequently
\[
 \alpha\ge\beta\left(\frac{3T}{4C}-\frac{\varepsilon}{T}\right)
 >\frac{\varepsilon\beta}{3T},
\]
again impossible. For \(T\le0\) we must have \(s<1\), since
\(s\ge1\) gives \(sV_0>r_4>\theta\). Thus \(\delta>0\).
If \(T=0\), \eqref{eq:axis-derivatives} gives \(\beta=0\).
Then \(J(0)=0\) at \(u=Dh>0\), forcing \(J\equiv0\), whereas
\(J(\xi)=r\phi_w'(\xi)>0\).

Let \(a_0>\sqrt\delta\) solve \(a_0(a_0^2-\delta)=|T|\).
If \(T<0\), then \(\theta>0\). Let \(-A_0\) and \(G_0\) be
the leftmost and rightmost roots of \(V'\). Then \(A_0>1\) and
\[
 |T|\le\theta=A_0(A_0^2-1)\le A_0(A_0^2-\delta),\qquad
 |T|\le\theta-s^2G_0=G_0(\delta-G_0^2)
 \le\tfrac{2\delta^{3/2}}{3\sqrt3}.
\]
The second bound uses \(V_0>sr_4\). Thus \(h>A_0\ge a_0\)
and \(a_0^2\le4\delta/3\), with strict inequality in the latter
bound since \(s>0\) gives a strict comparison and \(s=0\) uses
\eqref{eq:root-order-bounds}. At \(x=-a_0\) we have
\(\phi_w'=0\), so \(E_w=\phi_w>0\) and
\(\beta-\alpha a_0\ge0\). Now
\[
 0\le 2J''(-a_0)=\alpha a_0(3a_0^2-\delta)
 -\delta(\beta-\alpha a_0)-12ra_0 .
\]
Thus \(\alpha\ge12r/(3a_0^2-\delta)>4r/\delta\), contradicting
the nonnegative leading coefficient \(r-\delta\alpha/4\).

\subsection{Opposite slopes with \texorpdfstring{\(k>0,\ell=-s<0\)}{k positive}}
\label{sec:opposite}

Here \(D=1+ks\). If \(x_v>0\), reflect \(x'=-x\), keep \(y'=y\),
and take \(u'=w/s,\ v'=u/(\rho s)\). This exchanges the species
and rescales them equally. The new parameters are
\[
 (k',\ell',\rho',U',V_0',x_v',\theta')
 =(1/s,-1/k,k/(\rho s),V_0/s,U/k,-x_v,-\theta).
\]
In the field this gives
\((\lambda',\mu',\nu',d')=(s\mu,k\lambda,\nu,-d)\).
The signed chamber is invariant, so assume \(x_v\le0\).
Then \(y_v=sx_v-V_0<0\). On \(w=0\), \(E_w(0)>0\) and
\(E_w(V_0/s)<0\) by Lemma~\ref{lem:boundary}.
At an intervening positive root, \(\dot w=-d\phi_w'\ge0\)
forces \(d\le0\). Suppose \(d<0\).

By the second identity of \eqref{eq:positive-endpoints},
which holds for either sign of \(\ell\), \(\mu\le0\).
Thus \(p_{03}\ge0\) in \eqref{eq:pure-endpoints} forces \(k>1\).
If \(E_w(x_v)\le0\), then a negative root in \([x_v,0)\)
gives \(\dot w=-d\phi_w'<0\). Otherwise
\[
 E_u(x_v)=E_w(x_v)+\frac{Dx_vy_v}{4k}>0.
\]
Since \(E_u\) has leading coefficient \((1-k^2)/(4k^2)<0\),
it has a root to the left of \(x_v\). This point lies on \(u=0,w>0\)
and gives \(\dot u=-kd\phi_u'<0\). Thus only \(d=0\) is possible.

\subsection{Opposite slopes with
\texorpdfstring{\(k=-\kappa<0<\ell\)}{k=-K<0<l}}

Put
\begin{equation}
 D=1+\kappa\ell,\qquad
 x_v=\frac{-U-\kappa V_0}{D}=-z,\qquad
 y_v=\frac{\ell U-V_0}{D}.
 \label{eq:residual-vertex}
\end{equation}
The support bounds give
\begin{equation}
 x_v<r_1<0.
 \label{eq:residual-exterior-vertex}
\end{equation}
Indeed \(U>-r_1\) and
\(V_0>\max_\Gamma(-\ell x-y)\ge-\ell r_1\).

At \(\rho=\kappa\), the nonnegative normalized top polynomial vanishes
on the ray \((u,w)=(1,\ell)\), corresponding to the actual ray
\((u,v)=(1,\kappa\ell)\).  This is impossible for \(d\ne0\). For \(\rho<\kappa\), the exact involution
\begin{equation}
\begin{aligned}
 &(\kappa,\ell,\rho,U,V_0,x_v,y_v;\lambda,\mu,\nu,d)\\
 &\quad\longmapsto
 \left(\frac1\ell,\frac1\kappa,\frac{\kappa}{\rho\ell},
 \frac{V_0}{\ell},\frac U\kappa,x_v,-y_v;
 -\ell\mu,-\kappa\lambda,-\nu,-d\right)
\end{aligned}
\label{eq:S2-map}
\end{equation}
uses \((x',y')=(x,-y)\) together with the common rescaling and species
exchange \((u',v')=(v,u)/(\rho\ell)\), and satisfies
\(\rho'/\kappa'=\kappa/\rho>1\).  This map fixes both curve moduli
\((\theta,c)\).  We may therefore assume
\(\rho>\kappa\).

The endpoint identity
\begin{equation}
 m_{30}+(\rho-\kappa)q_{30}=\frac{\ell\lambda}{4D}
 \label{eq:residual-lambda}
\end{equation}
gives \(\lambda\ge0\).  If \(\lambda=0\), both terms on the left vanish,
and \(q_{30}=-d/D^3\) gives \(d=0\).  Hence \(\lambda>0\); scale the
field so that \(\lambda=1\).

We next prove \(d>0\). If \(d<0\), the
homogeneous top-axis inequality gives
\[
 d+\frac{1+\ell\mu}{4}\ge0.
\]
Equality would give a zero of \(M\) on the positive ray \((1,\ell)\).
Thus \(a_*=1+\ell\mu>0\).  If \(\mu<0\), then
\[
 b_*=-\kappa+\mu<0,
 \qquad b_*+\kappa a_*=D\mu<0.
\]
The ray \(L_3=0\) lies inside the positive chemical cone and has top margin
\((\rho-\kappa)d<0\), a contradiction: explicitly its slope
\(t=-a_*/b_*\) satisfies \(0<t<1/\kappa\) because
\(b_*+\kappa a_*=D\mu<0\).  Hence \(\mu\ge0\), and
\begin{equation}
 4D^3p_{03}=\kappa D(\kappa^2-1)\mu+4\kappa^4d\ge0
 \label{eq:residual-p03-sign}
\end{equation}
rules out \(\mu=0\) and \(\kappa\le1\), and therefore forces
\(\kappa>1\) and \(\mu>0\).  Now \(E_u\) has negative leading coefficient and is positive
at zero. Its positive root lies on \(u=0,w>0\), since \(x_v<0\).
There \(\dot u=\kappa d\phi_u'<0\). This proves \(d>0\).
The inequality \(q_{30}=(\ell^2-1)/(4D^2)-d/D^3\ge0\) then
forces \(\ell>1\).

\paragraph{The vertex at or below the axis.}
Suppose \(y_v\le0\). Then \(x_v=-U+\kappa y_v\le-U\).
On \(u=0\) the line \(y=(x+U)/\kappa\) meets \(y=0\) at
\(-U<r_1\). Hence \(E_u(-U)<0<E_u(0)\).
A root in \((-U,0)\) lies strictly to the right of \(x_v\), even
for \(y_v=0\). There \(w>0\) but \(\dot u=\kappa d\phi_u'<0\),
contrary to \eqref{eq:axis-tests}.

\paragraph{The vertex above the axis.}
Suppose \(y_v>0\). Write
\[
 \varepsilon=\ell^2-1>0,\quad A=\varepsilon/4,\quad
 S=\ell V_0+\theta,\quad C=c+V_0^2/2.
\]
On \(w=0\) we have
\[
 \phi_w=x^4/4+\varepsilon x^2/2+Sx+C,\qquad
 E_w=Ax^2+3Sx/4+C.
\]
This line meets \(y=0\) at \(x_b=-V_0/\ell<r_1\), where
\(E_w(x_b)<0\). Also \(x_v=-z<x_b\), since \(y_v=\ell z-V_0>0\).

On \(x\ge x_v\) the function
\(J(x)=\dot w=(D(x-x_v)+\nu)E_w(x)-d\phi_w'(x)\)
is nondecreasing by the coefficient signs in \(u=D(x-x_v)\).
At a minimum \(x_m\) of the strictly convex quadratic \(E_w\)
on this ray, \(E_w(x_m)<0\). If \(E_w'(x_m)=0\), we get
\[
 J'(x_m)=D E_w(x_m)-d(3x_m^2+\varepsilon)<0 .
\]
Thus \(x_m=x_v\), \(e_1=E_w'(x_v)>0\), and \(e_0=E_w(x_v)<0\).
In particular \(Dq_{10}=J'(x_v)=De_0+\nu e_1-d(3z^2+\varepsilon)\).

Finally \(p_{00}+\kappa q_{00}=Dy_v(d-z\nu/4)\ge0\), so
\(\nu\le4d/z\). Using \(e_1=3S/4-\varepsilon z/2\) now gives
\begin{equation}
 Dq_{10}\le De_0-\frac{3d}{z}(z^3+\varepsilon z-S)<0.
 \label{eq:Y-q10}
\end{equation}
Indeed, the bracket equals \(\ell y_v-V'(-z)>0\) because
\(-z<r_1\). Thus no admissible placement remains in this case.

\section{The coefficient cone is zero}
\label{sec:zero-cone}

It remains to consider \(d=0\). Then \(F=L(xy/4,H_{\theta,c})\).
On \(w=0\) the missing derivative is \(LE_w\), and on \(u=0\)
it is \(kLE_u\) when \(k\ne0\).
A polynomial with nonnegative coefficients that vanishes at a
strictly positive argument vanishes identically. Thus a root of
\(E_w\) with \(x>x_v\) forces \(L|_{w=0}=0\), since \(E_w(0)>0\).
The analogous statement holds for \(E_u\) on the positive \(w\)-ray.
This use of the whole coefficient list is stronger than testing the
direction of the field at the origin.

We will also use two consequences of positive placement.
\begin{lemma}[Reflected endpoints]\label{lem:reflected}
For every normalized placement,
\(V_0>\sqrt{3/2}\,|\theta|\) and \(U>|k|\sqrt{3/2}\,|\theta|\).
\end{lemma}
\begin{proof}
For \(\theta\ne0\) choose the outer root \(r\) with the sign of
\(\theta\). Since \(V(-r)=-2\theta r\), the points \((r,0)\)
and \((-r,\pm2\sqrt{\theta r})\) lie on the curve.
Their midpoints \((0,\pm\sqrt{\theta r})\) have positive chemical
coordinates. Now \(|r|>1/\sqrt3>3|\theta|/2\) by
\eqref{eq:root-order-bounds}. For zero tilt use positivity at the origin.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sparse-obstruction}]
Section~\ref{sec:charts} gives \(d=0\).
We prove \(L=0\). The cubic margin now factors as
\begin{equation}
 4M=-(\lambda u+\mu w)
 \big[(1+\rho\ell)xy+(k+\rho)(2y^2-x^2)\big],
 \quad x=\frac{u-kw}{D},\quad y=\frac{w-\ell u}{D}.
 \label{eq:zero-top}
\end{equation}
If \(\lambda\mu<0\), this vanishes on a strictly positive ray.
As before, all top coefficients vanish and
Lemma~\ref{lem:homogeneous-degenerations} gives \(a=b=0\), contradicting
invertibility of the linear change. Thus \(\lambda\mu\ge0\).

\paragraph{\(k\ge0,\ \ell>0\).}
The endpoint signs give \(\lambda\ge0,\ \mu\le0\), so at least
one vanishes. For \(k>0\), the ray signs \(k\lambda+\mu\le0\)
and \(\lambda+\ell\mu\ge0\) force both to vanish.
For \(k=0\) the argument in Section~\ref{sec:kzero} already
gives \(\lambda=\mu=0\).

We are left with \(L=\nu\). From \((0,0)\) in the original coordinates,
follow the negative \(y\)-axis to the first chemical boundary.
There \(x=0\), so \(P=0\) and \(Q=\nu f\) with \(f>0\).
The missing derivative is \(Q\) or \(kQ\) with \(k>0\), hence
\(\nu\ge0\). For \(k>0\) follow the negative \(x\)-axis in the same
way. The first boundary has \(x<r_1\), so \(P=0\) and
\(Q=\nu H_{\theta,c}(x,0)\) with \(H_{\theta,c}(x,0)<0\).
Hence \(\nu\le0\). For \(k=0\) evaluate
\(\dot u=-U y\nu/4\) on \(u=0\) at large positive \(y\)
to get the same conclusion.

\paragraph{\(k\le0,\ \ell\le0\).}
Here \(x_v\le-U<0\). On \(w=0\) there is a positive root of
\(E_w\), since it is positive at zero and negative at \(V_0/s\)
for \(s=-\ell>0\), or eventually negative for \(s=0\).
Thus \(L|_{w=0}=0\). If \(k<0\), the root of \(E_u\) between
\(-U\) and \(0\) likewise gives \(L|_{u=0}=0\).
If \(k=0\), the polynomial \(\dot u=-U yL/4\) on \(u=0\)
vanishes at \(y=0\), where \(w=V_0-\ell U>0\). Again \(L\)
vanishes on both lines, so it is zero.

\paragraph{\(k>0,\ \ell=-s\le0\).}
For \(x_v>0,\ s>0\) use the reflection of Section~\ref{sec:opposite}.
If \(x_v>0,\ s=0\), the root of \(E_u\) in \((-U,0)\)
lies on the positive \(w\)-ray. Thus \(L=\lambda u\), and
\(q_{30}=m_{30}=0\) forces \(\lambda=0\).

Now \(x_v=-h\le0\). The positive root of \(E_w\) again gives
\(L=\mu w\). At \(x=-U\) on \(u=0\), we have \(w=sU+V_0>0\)
and \(E_u(-U)<0\), so \(\mu\le0\). If \(\mu<0\) then
\(E_u(x_v)\le0\) by continuity along \(u=0,w>0\).
But \eqref{eq:zero-top} gives
\[
 4D^2m_{21}=-\mu\big[s+k(2s^2-1)+\rho(s^2-1)\big]\ge0.
\]
Hence \(2s^2+s/k-1\ge0\), by separating \(s<1\) and \(s\ge1\).
In particular \(s>0\) and \(4s+1/k\ge2s+1/s\ge2\sqrt2\).
Substitution of \(y_v=-sh-V_0\) gives
\begin{equation}
 4E_u(x_v)=(2s^2+s/k-1)h^2+
 \big[(4s+1/k)V_0-3\theta\big]h+4c+2V_0^2.
 \label{eq:zero-mixed}
\end{equation}
The constant is \(4\phi_w(0)>0\). The linear coefficient is
positive by Lemma~\ref{lem:reflected} and \(2\sqrt3>3\). This contradicts \(E_u(x_v)\le0\).

\paragraph{\(k=-\kappa<0<\ell\).}
Use \eqref{eq:S2-map} if necessary to arrange \(y_v\le0\), now
without restricting \(\rho\). As \(x_v=-U+\kappa y_v\le-U\),
the root of \(E_u\) in \((-U,0)\) forces \(L=\lambda u\).
At \(x=0\) on \(w=0\), \(E_w(0)>0\) and \(u>0\), so
\(\lambda\ge0\). Suppose \(\lambda>0\). Then \(E_w(x_v)\ge0\)
by continuity. The top margin at \((u,w)=(1,\ell)\) gives
\(\rho\ge\kappa\). By \eqref{eq:zero-top},
\[
 4D^2m_{12}=-\lambda\big[\kappa(1+\rho\ell)
                  +(\rho-\kappa)(2-\kappa^2)\big]\ge0 .
\]
Thus \(\kappa^2>2\). The bracket equals
\(\kappa^3-\kappa+\rho(2+\kappa\ell-\kappa^2)\), so
\(\kappa^2>\kappa\ell+2\) and
\(2\kappa-\ell>\kappa+2/\kappa\ge2\sqrt2\).
Write \(r=-y_v\ge0\), so \(x_v=-U-\kappa r\). Then
\begin{equation}
 4E_w(x_v)=(2+\kappa\ell-\kappa^2)r^2
 -\big[(2\kappa-\ell)U+3\kappa\theta\big]r+4H_{\theta,c}(-U,0).
 \label{eq:zero-residual}
\end{equation}
The constant is negative. The bracket is positive by
Lemma~\ref{lem:reflected} and \(2\sqrt3>3\). Thus \(E_w(x_v)<0\), a contradiction
even at \(r=0\). This finishes the proof.
\end{proof}

\subsection{Finite escape under the eight kinetic inequalities}
\label{sec:kinetic-escape}

Call a cubic field \emph{kinetic} if it satisfies the eight
inequalities \eqref{eq:left-facets}--\eqref{eq:bottom-facets}.
This allows products of molecularity four. Indeed each nonzero
component of a monomial coefficient can be realized separately
by an arrow from its exponent vector adding or removing one
molecule of the corresponding species. The kinetic inequalities
ensure that every removal is possible.

\begin{theorem}\label{thm:kinetic-escape}
Suppose an affine placement puts both quartic ovals in the open
positive quadrant. If a kinetic field of degree at most three has
even one of them as a limit cycle, then some open set of positive
initial conditions escapes to infinity in finite forward time.
Both concentrations tend to infinity there.
\end{theorem}

\begin{proof}
Tangency and irreducibility give the complete family
\eqref{eq:complete-family}, and Lemma~\ref{lem:integrable-models}
gives \(bd\ne0\). We show that the axis inequalities alone force
\[
 k>0,\qquad \ell>1,\qquad d>0,\qquad b>0
\]
in the normalized chart. Section~\ref{sec:nonpositive} already
excludes \(k,\ell\le0\) using only the coefficients on \(w=0\).

First suppose \(k=-\kappa\le0<\ell\). Then \(x_v=-z<r_1\).
For \(\kappa>0\) use \eqref{eq:S2-map} if necessary to make
\(d>0\). If \(y_v\le0\), the negative root of \(E_u\) between
\(-U\) and zero lies on the chemical ray, since
\(x_v=-U+\kappa y_v\le-U\). It gives \(\dot u<0\).
For \(\kappa=0\), if \(y_v<0\) then
\(\dot u=y(d-UL/4)\) on \(u=0\) vanishes at the interior point
\(y=0\). Its coefficients in \(w\) are nonnegative, so it
vanishes identically, forcing \(b=0\). If \(y_v\ge0\), then
\(x_v\le -V_0/\ell<r_1\), and the negative root of \(E_w\)
between \(-V_0/\ell\) and zero forces \(d>0\).

In the remaining cases \(d>0,\ y_v\ge0\). If \(\ell<1\), then
\(E_w(0)>0\) and \(E_w\) is eventually negative, giving a
positive root with \(\dot w<0\). Thus \(\ell\ge1\), and
\(q_{30}\ge0\) in \eqref{eq:pure-endpoints} forces
\(\ell>1,\ \lambda>0\). Normalize \(\lambda=1\).
The minimum argument leading to \eqref{eq:Y-q10} now applies
unchanged. It uses only monotonicity of \(\dot w\) on the ray,
\(E_w(-V_0/\ell)<0\) and \(\nu\le4d/z\). The latter follows
from \(p_{00}+\kappa q_{00}=Dy_v(d-z\nu/4)\ge0\) when
\(y_v>0\). When \(\kappa=y_v=0\), divide
\(\dot u=y(d-UL/4)\ge0\) by \(y>0\) and let \(y\downarrow0\).
The strict sign in \eqref{eq:Y-q10} persists because
\(\ell y_v-V'(-z)>0\).

Now \(k>0\). Both missing derivatives at boundary roots have
the sign of \(-dx\). At the vertex,
\[
 E_u(x_v)-E_w(x_v)=D x_v y_v/(4k).
\]
There is always a negative root on a chemical ray. For \(x_v\ge0\)
use \(E_u(-U)<0<E_u(0)\). For \(x_v<0,\ y_v\ge0\) we have
\(\ell>0\) and \(x_v\le -V_0/\ell\), so use
\(E_w(-V_0/\ell)<0<E_w(0)\). If \(x_v,y_v<0\), either
\(E_w(x_v)\le0<E_w(0)\) or
\(E_u(x_v)>0>E_u(-U)\), where \(x_v>-U\).
Hence \(d>0\).

If \(\ell<1\), the polynomial \(E_w\) takes a negative value
to the right of both zero and \(x_v\). For \(|\ell|<1\)
use its leading coefficient. Otherwise use \(-V_0/\ell>r_4\),
where \(u>0\). If \(x_v\le0\), this gives a positive root on
the \(w=0\) ray. If \(x_v>0\), then \(y_v<0\), so either
\(E_u(x_v)\le0<E_u(0)\) or \(E_w(x_v)>E_u(x_v)>0\).
Again a positive root lies on one of the chemical rays,
contradicting \(d>0\).

Thus \(\ell\ge1\) and \(0<k<1\). If \(\ell=1\), then
\(q_{30}=-d/D^3<0\). For \(\ell>1\), the two pure facets
\eqref{eq:pure-endpoints} give
\[
 \lambda\ge\frac{4d}{D(\ell^2-1)},\qquad
 \mu\ge-\frac{4dk^3}{D(1-k^2)},\qquad
 b=k\lambda+\mu\ge k\lambda\frac{1-k^2\ell^2}{1-k^2}>0 .
\]

The vertical direction is now interior to the positive chemical
cone. Set \(t=x/y\). By \eqref{eq:P3}--\eqref{eq:Q3}, uniformly
near \(t=0\) as \(y\to+\infty\),
\[
 \frac{Q}{y^3}=\frac b2+O(t)+O(1/y),\qquad
 \frac{P-tQ}{y^3}=-\frac b4t+O(t^2)+O(1/y).
\]
Fix \(\delta>0\) small and then \(Y\) large. The region
\(|t|\le\delta,\ y\ge Y\) lies in the open chemical quadrant
and is forward invariant up to the maximal existence time,
since \(\dot t=(P-tQ)/y\) points inward on both sides and
\(\dot y>by^3/4\). Thus the forward lifetime is finite.
Both concentrations grow at least proportionally to \(y\), which
tends to infinity because bounded solutions extend.
\end{proof}

\begin{proposition}\label{prop:kinetic-pair}
For every shape in \(\mathcal R_4\), a kinetic cubic field realizes
both positive ovals as hyperbolic repelling limit cycles.
Among kinetic cubics with both ovals as limit cycles, at most
one can attract. Either oval can be made the attracting one
exactly when it is disjoint from \(x=0\) in potential coordinates.
\end{proposition}
\begin{proof}
In the normalization of Theorem~\ref{thm:kinetic-escape},
\(\mu>-k\lambda\) gives \(a=\lambda+\ell\mu>D\lambda>0\).
Thus \(R(x,0)\) is strictly convex, with \(R(0,0)=d>0\).
It cannot be negative at both \(r_1\) and \(r_4\).
Since \(bd>0\), Lemma~\ref{lem:integrable-models} rules out
two attractors. An oval meeting \(x=0\) has \(R>0\) and repels.

For \(h>1,\ z>0\) take
\[
 u=x+\frac{y}{5h}+\frac{7z}{5},\quad w=hx+y+3hz,\quad
 \rho=d=1,\quad L=\frac{5u}{h^2-1}-\frac{w}{h(25h^2-1)} .
\]
The vertex is \((-z,-2hz)\) and \(b>0\).
Write \(t=x+z\). The two axes have equations
\(y=-rhx-(r+2)hz\) with \(r=1,5\), respectively.
On the first \(t=5u/4\), on the second \(t=-w/(4h)\).
With \(\delta=r^2h^2-1\), on either axis \(L=4t/\delta\).
Thus the cubic terms in \(\dot w\) and \(5h\dot u\), respectively,
cancel. By \eqref{eq:axis-tests} their coefficients of \(1,t,t^2\) are
\begin{align*}
 A_r&=z^3-(2rh^2+1)z-\theta,\\
 B_r&=\frac{[(2r+8)h^2-1]z^2-3\theta z+4c}{\delta}
           -3z^2-\delta,\\
 C_r&=z+\frac{3[r(r+2)h^2z+\theta]}{\delta}.
\end{align*}
Take \(z=5h\) and let \(h\to\infty\). Then
\[
 (A_r/h^3,B_r/h^2,C_r/h)\longrightarrow
 \begin{cases}
 (115,174,50),&r=1,\\
 (75,-82,26),&r=5 .
 \end{cases}
\]
These limits give all eight signs for sufficiently large \(h\).
The ovals lie in the open quadrant and \(L=O(1/h)\) uniformly
there. Thus \(R>0\) on both, giving repulsion by
Lemma~\ref{lem:integrable-models}.

To make a chosen oval disjoint from \(x=0\) attract, reflect
\(x\) if necessary so that this oval lies in \(x<0\).
It is then the left oval. Choose a negative \(\xi\in(r_2,r_3)\),
put \(g=-4/\xi\), and take \(z=25gh^2/172\).
As \(h\to\infty\), the triples \((A_r/z^3,B_r/z^2,C_r/z)\)
tend to \((1,7,10)\) and \((1,-57/25,26/5)\), respectively.
The kinetic inequalities still hold. Now \(L\to g\) uniformly
on the two ovals, so \(R\to1-x/\xi\). The limiting speed is
strictly negative on the left oval and strictly positive on the right.

For example, at \(\theta=0,\ c=1/8,\ h=2,\ z=10\) the two rows
of exact coefficients are
\[
 (910,5983/6,130),\qquad (590,-64801/198,1730/33).
\]
Here \(1/2<|x|<2,\ |y|<1\) on the ovals and \(L>19\),
so the speed signs hold already at this placement.
\end{proof}

\section{Sharp molecularity for the two quartic-potential ovals}
\label{sec:quartic-sharp-molecularity}

\subsection{A uniform quartic construction}

Plesa et al.\ \cite[Lemma~5.6 and Theorem~5.3]{PlesaEtAl2026}
construct a reversible quartic field for the symmetric potential with
\((\theta,c)=(0,1/8)\). We use their degree cancellation and compress
the two ovals towards a single point where the stability test is strict.
The extension is uniform in both moduli. A single placement and the
complete reversible graph work throughout the chamber, with a common
positive lower bound on all rates.

We now change coordinates for the construction. Throughout this
section \((x,y)\) are potential coordinates, \((u,v)\) are
compressed coordinates and \((X,Y)\) are concentrations. The
compression \(u=\tau x,\ v=\tau^2 y\) gives \(u^4\) and \(v^2\)
the same scale. Thus the leading terms keep their relative sizes
while the dependence on \(\theta,c\) enters only through small
corrections.

\begin{theorem}[Uniform reversible realization]\label{thm:quartic-sharp-molecularity}
Let
\[
 f(x,y)=\frac{y^2}{2}+V(x),\qquad
 V(x)=\frac{x^4}{4}-\frac{x^2}{2}+\theta x+c
\]
with four distinct real zeros of \(V\). The minimum molecularity at
which both ovals can be realized as positive limit cycles, allowing
arbitrary invertible affine placements and arbitrary directed
two-species networks, is four. The upper bound holds on the complete
reversible graph on \(\Delta_4=\{(i,j)\in\mathbb Z_{\ge0}^2:i+j\le4\}\)
with both ovals hyperbolic attracting. The rates can be chosen affine
in \((\theta,c)\), all at least \(10^{-4}\). The same conclusions
hold on a fixed graph with 17 reversible pairs and on a strongly
connected graph with 30 directed arrows. These two counts are minimal
among reversible and directed graphs, respectively, on \(\Delta_4\)
for each displayed field in the given coordinates.
\end{theorem}

The lower bound is Theorem~\ref{thm:sparse-obstruction}. For the upper bound
choose any fixed \(0<\tau\le1/120\), set \(u=\tau x,\ v=\tau^2y\),
and write
\[
 \mathcal F=8\tau^4 f(u/\tau,v/\tau^2)
 =2u^4+4v^2-4\tau^2u^2+8\tau^3\theta u+8\tau^4c.
\]
We combine a field tangent to all level curves with one that vanishes
on \(\mathcal F=0\). The latter controls the transverse multipliers.
Choosing the coefficient of the tangent field to cancel terms of degree
above four leads to the following construction.
\begin{align*}
 G&=447-177u+106v-17u^2+12uv-3v^2,\\
 \Delta_*&=36-3u+19v,\qquad \Omega=(\Delta_*-uG)/4,\\
 \mathcal P&=7\mathcal F-\Omega \mathcal F_v,\qquad \mathcal Q=G\mathcal F+\Omega \mathcal F_u .
\end{align*}
\begin{proof}[Proof of Theorem~\ref{thm:quartic-sharp-molecularity}, dynamical part]
The field \((\dot u,\dot v)=(\mathcal P,\mathcal Q)\)
has degree at most four since
\(\mathcal Q=G(\mathcal F-u\mathcal F_u/4)+\Delta_*\mathcal F_u/4\) and \(\mathcal F-u\mathcal F_u/4\) has degree two.
Its exact identity \(\dot{\mathcal F}=\mathcal F(7\mathcal F_u+G\mathcal F_v)\) preserves the two ovals.

Write \(r_i\) for the four roots. Comparing coefficients gives
\(\sum r_i=0,\ \sum r_i^2=4\), hence \(|r_i|\le2\) and
\(|c|=|\prod r_i|/4\le(\sum r_i^2/4)^2/4=1/4\). Interlacing with \(V'\) gives
\(|\theta|<2/(3\sqrt3)<1\).
On either closed oval disk, \(|x|\le2\) and
\(y^2\le-2V(x)\le 2\prod_i|x-r_i|/4\le128\).
Thus \(|u|\le1/60\) and \(|v|<1/1200\) on the compressed disks.
There \(|G|<451\) and \(|\Delta_*-36|<1/10\), so \(7<\Omega<11\).
Direct differentiation gives
\begin{align*}
 4\Omega^2\operatorname{div}\left(\frac{(7,G)}{\Omega}\right)
 &=\Delta_* G_v-G \partial_v\Delta_*+7(G+u G_u-\partial_u\Delta_*)\\
 &=-1527+999u+526v-70u^2+186uv-78v^2<0 .
\end{align*}
On each smooth oval \(\Gamma\), the speed is \(\Omega|\nabla \mathcal F|>0\).
The gradient points out of its disk \(D\) since \(\mathcal F<0\) inside.
The logarithm of the transverse multiplier, computed in the local
coordinate \(\mathcal F\), is therefore
\[
 \oint_\Gamma (7\mathcal F_u+G\mathcal F_v)\,\dd t
 =\oint_\Gamma \frac{(7,G)}{\Omega}\cdot n\,\dd s
 =\iint_D \operatorname{div}\left(\frac{(7,G)}{\Omega}\right)\,\dd u\,\dd v<0,
\]
where \(n\) is the outward unit normal. This proves attraction and
hyperbolicity of both cycles.
\end{proof}

\subsection{Minimal reaction graphs}

To realize the field we must express each coefficient vector as a
positive combination of outgoing reaction directions. We first find
two suitable directions per source. Room to vary each vector inside
the resulting sector will allow us to add reverse arrows without
changing the field.

\begin{proof}[Proof of Theorem~\ref{thm:quartic-sharp-molecularity}, chemical part]
Use the positive placement
\[
 X=4-2u+v,\qquad Y=3-u+2v,\qquad
 u=(5-2X+Y)/3,\qquad v=(-2-X+2Y)/3 .
\]
Its determinant is \(-3\), and the disk bounds put both images
strictly in the positive quadrant. Write
\((P,Q)=(-2\mathcal P+\mathcal Q,-\mathcal P+2\mathcal Q)\) in \(X,Y\), and denote its coefficient vector at the
source \(z=(i,j)\) by \(w_z=([X^iY^j]P,[X^iY^j]Q)\).

\emph{The graph.} Write \(ij\) for the complex \(iX+jY\).
Each column in the following arrays lists a source and its two targets
in order.
\[
\begin{array}{c|rrrrrrrr}
 z&00&01&02&03&04&10&11&12\\\hline
 z_1&40&21&13&20&03&30&04&22\\
 z_2&04&02&03&04&11&11&10&13
\end{array}
\qquad
\begin{array}{c|rrrrrrr}
 z&13&20&21&22&30&31&40\\\hline
 z_1&02&31&01&12&21&02&22\\
 z_2&12&03&30&40&10&20&00
\end{array}
\]
The graph is strongly connected. It contains the directed cycles
\[
 00,04,11,10,30,21,01,02,13,12,22,40,00
 \quad\text{and}\quad 02,03,20,31,02 .
\]
Only \(00\to04,\ 01\to02,\ 02\to03,\ 31\to02\) lack reverses.
Adding them in reverse gives 17 pairs.

\emph{Uniform determinant checks.} Write \(d_i=z_i-z\) and
\([a,b]=\det(a,b)\). For each source \([d_1,d_2]>0\).
Every determinant with \(81w_z\) and a fixed direction has the form
\[
 T=A_0+A_2\tau^2+A_3\theta\tau^3+A_4 c\tau^4,\qquad
 e(T)=\frac{|A_2|}{120^2}+\frac{2|A_3|}{5\cdot120^3}
              +\frac{|A_4|}{4\cdot120^4}.
\]
Thus \(|T-A_0|\le e(T)\). Rational arithmetic gives the following minima.
\[
\begin{array}{lcc}
 T&\text{number}&\text{minimum}\\\hline
 {}[d_1,81w_z],\ [81w_z,d_2]&30&\min(A_0-e)=100859/90000\\
 {}[z'-z,81w_z],\ z'\ne z&210&\min(|A_0|-e)=100859/180000 .
\end{array}
\]
Here is a short way to reproduce the entries. Substitute the displayed
\(u,v\) in the following four pairs, one for each coefficient
\(1,\tau^2,\theta\tau^3,c\tau^4\), respectively.
\[
 (14u^4+28v^2-2v(\Delta_*-uG),\,4v^2G+2u^3\Delta_*),
 \quad (7J,GJ+\Omega J_u)\quad (J=-4u^2,8u,8).
\]
For each pair \((a,b)\), extract the coefficient at \(z\) in
\(81(b-2a,2b-a)\), take the indicated determinants, and minimize
the two expressions over the columns. The same extraction gives
\(q>(3-j)p>0\) for \(w_{0j}=(p,q)\), \(0\le j<3\), and
\(p,q>0\) for \(j=3\), using \(A_0-e>0\) for each required sign.

\emph{Rates.} Use any directed supergraph on \(\Delta_4\) of the
listed arrows, including the graph itself. Give each arrow the baseline
\(b=10^{-4}\), and put \(r_z=w_z-b\sum_{z\to z'}(z'-z)\).
For either \(d_i\), the absolute determinant with the sum is at most
80. Indeed, for either sign the function
\[
 \sum_{z'\in\Delta_4}\max\{0,\ \pm[t-z,z'-z]\}
\]
is separately convex in \(t,z\), so its maximum is attained at two
simplex vertices. There it is at most \(4\cdot20\), since each
barycentric coordinate in the integer triple \((i,j,4-i-j)\) sums to
twenty over the sources. Thus \(81b\cdot80<1\) preserves the two
strict determinant signs. Add to the two listed arrows the rates
\[
 [r_z,d_2]/[d_1,d_2],\qquad [d_1,r_z]/[d_1,d_2].
\]
They are positive and affine in the parameters, and reconstruct
\(r_z\) by Cramer's rule. Rational \(\tau,\theta,c\) give rational
rates and hence integer rates after a common change of time.

\emph{Minimality.} The 210 nonzero determinants require two distinct
outgoing directions at every source, proving the 30-arrow bound.
In a reversible graph each \(0j\), \(j<4\), needs an upward vertical
edge. Every other direction satisfies \(\Delta y\le(3-j)\Delta x\),
contrary to the computed signs if used alone. Count degrees after
ignoring the incidences of downward vertical arrows at their sources.
Each \(0j\) with \(j<4\) still needs an upward edge and a nonvertical
one. At \(04\) at least one nonvertical edge remains, by noncollinearity.
All other degrees remain at least two. Restoring at least four ignored
incidences gives \(2|E|\ge14\cdot2+1+4=33\), proving the claim.
\end{proof}

\begin{corollary}[All supports at the fixed placement]
A directed graph on \(\Delta_4\) realizes the displayed field at one
chamber point and compression if and only if it does so at all of them.
At each source it must contain two directions \(d_1,d_2\) with
\[
 [d_1,d_2]>0,\qquad [d_1,w_z(0)]>0,\qquad [w_z(0),d_2]>0 ,
\]
where \(w_z(0)\) denotes evaluation at \(\tau=0\). These conditions
suffice even when every listed arrow must have positive rate.
\end{corollary}
\begin{proof}
A nonnegative combination in the plane reduces to at most two
directions. Indeed subtract a suitable multiple of a linear dependence
until one positive coefficient reaches zero, repeating as necessary.
Noncollinearity forces exactly two, and the 210 determinant checks
preserve their signs down to zero compression. Conversely give all
arrows baseline \(10^{-5}\). The bound
\(81\cdot80\cdot10^{-5}<100859/180000\) allows the same two
Cramer corrections at each source for any chosen admissible pair.
\end{proof}

\subsection{The multiplier map}

\paragraph{Size of the multipliers.}
Let \(\mathcal A\) be the area of an oval disk in the original
\((x,y)\) coordinates and let \(\mu_\Gamma\) be its transverse
multiplier. The change to \((u,v)\) has determinant \(\tau^3\).
On the full range \(0<\tau\le1/120\), the disk bounds put the
divergence numerator between \(-1545\) and \(-1509\). Hence
\[
 3\tau^3\mathcal A<-\log\mu_\Gamma<8\tau^3\mathcal A.
\]
At \(\tau=10^{-4}\), using \(|u|\le0.0002\) and
\(|v|<0.00000012\) gives \(8.976<\Omega<9.024\) and a numerator
between \(-1528\) and \(-1526\), tightening the two constants
to \(4.68\) and \(4.75\). For \(\theta=0\) the intervals below
enclose both \(-\log\mu_\Gamma\) and \(1-\mu_\Gamma\) for each
oval separately. The larger scale makes attraction much easier to detect.
\[
\begin{array}{c|cc}
 c & \tau=10^{-4} & \tau=1/120\\\hline
 1/8 &(2.75,2.80)\,10^{-12}&(1.01,2.74)\,10^{-6}\\
 6/25 &(2.08,2.13)\,10^{-13}&(7.7,20.8)\,10^{-8}
\end{array}
\]
To reproduce the bounds set \(h=1-4c\) and substitute
\(x^2=1+\sqrt h\,t\) in the area integral. The binomial series
converges uniformly since \(h<1\). Integrating its even terms gives
\[
 \mathcal A=\frac h{\sqrt2}\int_{-1}^1
 \frac{\sqrt{1-t^2}}{\sqrt{1+\sqrt h\,t}}\dd t
 =\frac{\pi h}{2\sqrt2}\sum_{j\ge0}
 \frac{\binom{4j}{2j}\binom{2j}{j}}{64^j(j+1)}h^j .
\]
Indeed the integral of \(t^{2j}\sqrt{1-t^2}\) equals
\(\pi\binom{2j}{j}/(2\cdot4^j(j+1))\).
Sum through \(j=12\) and bound the series tail by
\(h^{13}/(1-h)\), since each coefficient is at most one.
Use \(1-r<e^{-r}<1-r+r^2/2\) for \(r>0\).
We do not claim that \(1/120\) is optimal.

What information about the potential survives in these small
contractions? The two log multipliers integrate a common density
over disjoint disks. Varying the height \(c\) moves both boundaries
inward, while varying the tilt \(\theta\) changes their normal
velocities in proportion to \(x\). The separation of the two
projection intervals makes these effects independent.

\begin{theorem}[Multiplier coordinates]\label{thm:multiplier-coordinates}
Fix \(0<\tau\le1/120\). The negative log multipliers
\((a_L,a_R)\), ordered from left to right in \(x\), give a real
analytic diffeomorphism from \(\mathcal R_4\) onto the open region
in the positive quadrant below the decreasing arc traced when the
two inner roots coalesce. In particular every pair in
\((0,4\tau^3)^2\) is attained exactly once.
\end{theorem}
\begin{proof}
On the original disks \(D_i\), \(i=L,R\), write
\[
 a_i=\iint_{D_i}\omega\,\dd x\,\dd y,\qquad
 \omega(x,y)=-\tau^3\operatorname{div}((7,G)/\Omega)(\tau x,\tau^2 y).
\]
The same density, independent of both parameters, satisfies
\(3\tau^3<\omega<8\tau^3\) on the common bounding rectangle.
The integrals are analytic locally. Indeed scale each simple-root
interval to \(0\le w\le1\) and put \(y=t\sqrt{-2V(x)}\),
\(-1\le t\le1\). Factoring out \(\sqrt{w(1-w)}\) from the radical
leaves a positive analytic factor, with uniform analytic dependence
on nearby parameters over a compact rectangle.
Differentiation by normal displacement of \(f=0\) gives
\[
 (\partial_c a_i,\partial_\theta a_i)=-M_i(1,\bar x_i),\qquad
 M_i(1,\bar x_i)=\oint_{\partial D_i}
          (1,x)\frac{\omega}{|\nabla f|}\,\dd s .
\]
Thus the Jacobian in order \((c,\theta)\) is
\(M_LM_R(\bar x_R-\bar x_L)>0\) by the disjoint projection intervals.

For the global image let \(m\) be the middle root of \(V'\), so
\(\theta=m-m^3\) increases on \([-b,b]\), \(b=1/\sqrt3\).
For each interior \(m\), four roots require \(c_-(m)<c<c_+(m)\),
where the central maximum and the higher minimum, respectively,
have value zero at the two boundaries. At the lower boundary
\[
 c_-=(3m^4-2m^2)/4,\qquad
 4V=(x-m)^2\big((x+m)^2-2(1-m^2)\big).
\]
Let \(L(m),R(m)\) be the limiting disk integrals split at \(x=m\).
All boundary values are continuous by bounded convergence.
Along this boundary \(\dd V/\dd m=(1-3m^2)(x-m)\), so the left
disk grows strictly and the right disk shrinks strictly, with
\(L(-b)=R(b)=0\).

At the upper boundary the left integral \(L_0(m)\) vanishes for
\(m\le0\). For \(m>0\) the right minimum, at \(x_R\), is higher
since the difference of the two minimum values starts at zero
and has positive tilt derivative \(x_R-x_L\), where \(x_L\) is the
left minimum. Hence \(\dd c_+/\dd\theta=-x_R\), so the left disk
grows strictly since \(x-x_R<0\) there. Thus \(L_0\) increases
from zero to \(L(b)\) on \([0,b]\), the two boundaries meeting at
the endpoint.

Fix \(0<a<L(b)\). Strict decrease in \(c\) gives a unique height
with \(a_L=a\) precisely for
\(L^{-1}(a)<m<L_0^{-1}(a)\), using the increasing branch.
Along this level \(\dd a_R/\dd\theta=-M_R(\bar x_R-\bar x_L)<0\).
Its endpoint values are \(R(L^{-1}(a))\) and zero. This proves the
image and uniqueness assertions. At \(m=0\) each limiting disk
has area \(\int_0^{\sqrt2}2x\sqrt{1-x^2/2}\,\dd x=4/3\), giving
the asserted square. The largest such open square has side
\(L(m_*)=R(m_*)\) at the unique crossing.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{quartic_multipliers.png}
\caption{The multiplier map at \(\tau=1/120\). The left panel uses
the exact critical heights \(c_\pm\). Where the inner roots meet,
the boundary maps to the decreasing blue arc. Collapse of one oval
maps to a coordinate axis. The dashed purple curve tracks zero tilt.
The right panel uses 32-point Gauss--Legendre quadrature in each
variable to illustrate the disk integrals divided by \(\tau^3\).
Theorem~\ref{thm:multiplier-coordinates} proves the image description
and inclusion of the green open square independently of the quadrature.}
\label{fig:quartic-multipliers}
\end{figure}

\subsection{Excluding additional periodic orbits}

The multiplier calculation used the flux of \((7,G)/\Omega\) across
each oval. The same field can detect an additional periodic orbit,
even one surrounding both ovals. Dividing the original velocity by
\(\Omega\mathcal F\) would introduce poles on the ovals. Instead we
use this quotient only along the proposed orbit. Its flux there agrees
with that of \((7,G)/\Omega\), which will be regular on the whole
enclosed disk. The main geometric step is to confine that disk to a
region of negative divergence.

\begin{theorem}[Exactly two periodic orbits in the positive quadrant]\label{thm:quartic-count}
For the field of Theorem~\ref{thm:quartic-sharp-molecularity},
throughout the chamber and for every \(0<\tau\le1/120\), the two
ovals are the only periodic orbits in the open positive quadrant.
There is one source inside each oval and a saddle outside both.
These are all the positive equilibria.
\end{theorem}

\begin{proof}
Work in the preimage
\(\mathcal D=\{v>2u-4,\ v>(u-3)/2\}\) of the open quadrant.
Write \(N=4\Omega^2\operatorname{div}((7,G)/\Omega)\) for the
polynomial above. Set
\[
 V_*= \tau^4 V(u/\tau),\qquad h=8V_*-2uV_*',\qquad E=36-3u+5v.
\]
Thus \(\mathcal F=8V_*+4v^2\). The two boundary inequalities give
\(E\ge27\) and \(E\ge |u|/2\). Put
\[
 B=7V_*'+vG,\qquad A=\mathcal P-2uB=7h-2vE .
\]
At every equilibrium \(A=B=0\) since
\(\dot{\mathcal F}=8B\mathcal F\) and neither oval is stationary.

\emph{Localization.}
If \(|u|\ge1/50\) then
\(|h|=|-2\tau^2u^2+6\theta\tau^3u+8c\tau^4|\le4\tau^2u^2\).
Consequently \(A=0\) implies
\(|v|\le14\tau^2u^2/E<0.002|u|\). Thus
\[
 \frac{|vG|}{|u|^3}\le14\tau^2
 \left(\frac{447}{0.02\cdot27}+\frac{178}{27}+36\right)<1,
 \qquad 7|V_*'|>5|u|^3,
\]
contradicting \(B=0\). For \(|u|\le1/50\), substitution in \(h\)
gives \(|h|<10^{-7}\), so \(A=0\) forces \(|v|<10^{-6}\).

\emph{Equilibrium count.}
In this small rectangle \(A_v=-2(E+5v)<-53\).
Opposite signs at \(v=\pm10^{-6}\) give one graph \(v(u)\)
on which \(A=0\), with \(|v'|=|A_u/A_v|<10^{-5}\).
Put \(W=E-uG\). Along the graph
\[
 B=\frac{7W}{E}\left(V_*'+\frac{4G}{W}V_*\right).
\]
Here \(W>26,\ 0<G<455,\ E<37,\ |G'|<180,\ |E'|<4\),
so \(0<4G/W<70\) and \(|(4G/W)'|<1300\). Off the roots,
\[
 (V_*'/V_*)'=-\sum_i(u-\tau r_i)^{-2}<-2900
\]
since \(|\tau r_i|\le1/60\). Hence \(V_*'/V_*+4G/W\) has exactly
one zero in each root gap and none outside. Indeed the logarithmic
derivative is below \(-100\) to the left and positive to the right.
The roots themselves do not give zeros of \(B\).

At each common zero \(v=28V_*/W\ne0\) and
\(\mathcal F=8V_*(1+392V_*/W^2)\) has the sign of \(V_*\).
Thus \(\mathcal P=0\) and the cofactor identity gives \(\mathcal Q=0\).
At that point
\[
 \frac{v}{\mathcal F}\det D(\mathcal P,\mathcal Q)
 =\det D(A,B)=-A_v\frac{\dd}{\dd u}B(u,v(u)).
\]
The determinant of the field therefore has sign
\(-\operatorname{sgn} V_*\). The middle point is a saddle.
In the two outer gaps \(\mathcal F<0\), and
\(\operatorname{div}((\mathcal P,\mathcal Q)/(\Omega\mathcal F))
=N/(4\Omega^2)<0\) gives positive trace at each equilibrium.
These points are sources.

\emph{A region of negative divergence.}
Intersect \(\mathcal D\) with the strip
\[
 -20<u<\max\{1/4,\sqrt{\max(v,0)}/10\}.
\]
Throughout the strip \(N<0\). For \(u=-t\le0\) put
\(w=v+(t+3)/2>0\). Then
\[
 N=-2491.5-1100t+3.5t^2+(760-108t)w-78w^2<0
\]
by \(t\le20\) and \(760^2/(4\cdot78)<2491\).
For \(0\le u\le1/4\) use
\(N\le-1277+572.5\max(v,0)-78v^2<0\).
Otherwise \(v>6.25,\ u<0.04v\), giving
\(N\le-1527+566v-70v^2<0\).

The part of this strip with \(\Omega>0\) is forward invariant.
Indeed, on the two vertical boundaries \(4\Omega\) equals
\[
 -60v^2-2661v-56164,\qquad
 3v^2/4-33v/4-4171/64,
\]
respectively. Both are negative on the relevant ranges
(the second has \(-11/8\le v\le25/4\)). At \(\Omega=0\)
we have \(\dot\Omega=-\mathcal F N/4>0\), since both closed disks
lie in \(\Omega>0\). The chemical quadrant is forward invariant.
On the curved boundary \(v=100u^2,\ u\ge1/4\), put \(J=8V_*-2u^4\).
Direct expansion gives
\[
 2v\mathcal P-u\mathcal Q
 =-(2u^4+4v^2)E+14vJ-uGh-u\Delta_* J'/4<0 .
\]
Indeed \(J,h<0,\ |h|\le3\tau^2u^2,\ |J'|\le9\tau^2u\),
\(E>4v,\ 0<\Delta_*<26v,\ G\le178v+12uv\).
Using \(u^2=v/100\) bounds the last two terms together above by
\(v^3\). Thus the field points into \(v>100u^2\).

\emph{The flux test.}
Every periodic orbit in \(\mathcal D\) surrounds an equilibrium by index.
From any of the three equilibria one can go vertically to \(v=0\),
horizontally to \(u=0\), then down to \(v=-3/2\) on the chemical
boundary, staying in the invariant region until the endpoint.
Indeed \(\Omega>0\) in the small rectangle and \(4\Omega=36+19v\)
on \(u=0\). The orbit must cross this path and hence lies in the
region by periodicity. Its disk stays in the strip by horizontal
sections. It also stays in \(\Omega>0\). Otherwise follow \((7,G)\)
backward from a point with \(\Omega\le0\) until reaching the disk
boundary, in finite time since its horizontal component is constant.
At a zero of \(\Omega\) the derivative along \((7,G)\) is
\(-N/4>0\), precluding such a backward crossing.

On any additional orbit \(\mathcal F\ne0\), and
\[
 \frac{(\mathcal P,\mathcal Q)}{\Omega\mathcal F}
 =\frac{(7,G)}{\Omega}
   +\frac{(-\mathcal F_v,\mathcal F_u)}{\mathcal F}.
\]
The left side is tangent. The flux of the last term is, up to sign,
the integral of \(\dd\log|\mathcal F|\) around the orbit, hence zero.
But the flux of \((7,G)/\Omega\) is strictly negative by the divergence
theorem on the whole disk, even if it contains either oval.
\end{proof}

\begin{proposition}[The two positive basins at zero]
\label{prop:quartic-zero-basins}
For the original field of Theorem~\ref{thm:quartic-count} the stable manifold of the saddle in the open quadrant
is a proper line. Each complementary component contains one attracting
oval. Removing the source in that oval leaves precisely its basin.
\end{proposition}

\begin{proof}
Each complex of degree four has an arrow to a lower degree, so
\(\dot X+\dot Y<0\) for \(X+Y\) sufficiently large. On each
bounded triangle the constant inflows and the axis inequalities
give strict inward pointing on sufficiently small positive lower
cutoffs for \(X,Y\). These inward polygons exhaust the quadrant.

A saddle loop would lie in \(\mathcal F>0\). Since the saddle lies
inside the forward invariant region of
Theorem~\ref{thm:quartic-count}, the same strip and backward
trajectory arguments place the whole Jordan disk in \(N<0,\ \Omega>0\).
The loop is piecewise smooth at the saddle, and the integral
of \(\dd\log\mathcal F\) around it is zero. The same flux
contradiction therefore excludes a loop.

Positive trapping and Poincar\'e--Bendixson now give convergence to
one of the ovals except at the two sources and on the stable
manifold. Indeed a nontrivial equilibrium graph as a limit set
would require a saddle loop. Each stable branch is exterior to
both ovals. If it accumulated in a compact part of the quadrant
at its backward end, choose a strictly inward polygon as above large enough to contain that part in its interior. Repeated
visits arbitrarily far back force the entire negative tail to stay
there by forward invariance. A finite backward endpoint is then
extendible. An infinite backward end would have a compact alpha
limit, which cannot meet an attracting oval from outside, contain
a source inside either disk, or give a saddle loop. This is
impossible by the same planar limit set theorem. The stable line is
therefore proper. The open quadrant is homeomorphic to the plane,
so the line separates it into two components by one-point
compactification and the Jordan curve theorem. Removing the
sources does not disconnect either component. The two disjoint
open basins must occupy one component each after this removal.
\end{proof}

\subsection{Prescribing attraction and repulsion}
\begin{proposition}[All four stability assignments]\label{prop:quartic-stability}
For every potential in \(\mathcal R_4\), all four assignments of
hyperbolic attraction and repulsion to the two ovals are possible
on the same 17-pair and 30-arrow graphs. The rate floor and both
minimality statements remain valid. For rational data one can still
use rational rates.
\end{proposition}
\begin{proof}
In the construction replace \(G,\Delta_*\) by
\[
 G_t=G+t(16-8u+4v),\qquad \Delta_t=\Delta_*+t,\qquad 12\le t\le16,
\]
and write \(4\Omega_t=\Delta_t-uG_t\). The degree cancellation and
cofactor argument are unchanged. Repeating the determinant table at
\(t=12,16\) gives \(2879/1440\) for both minima at each endpoint.
All 210 signs agree between endpoints, and the lower bounds for
\(81p\) and \(81(q-(3-j)p)\) in column \(0j,\ j<4\), exceed
1000. Affinity in \(t\) now gives the
graph claims on this interval.

On the disks \(|y|<2\), since \(V\ge-1/4-2|\theta|+c>-2\).
Consequently \(|G_t|<710\) and \(4\Omega_t>36\).
The divergence numerator becomes
\[
 N_t=N+4t^2+58t+40tu+22tv,\qquad
 |N_t-C_t-(999+40t)u|<2100\tau^2,
\]
where \(C_t=4t^2+58t-1527\). At the two endpoints
\(C_t=-255,425\), respectively. Thus both ovals attract for
\(t=12\) and both repel for \(t=16\).

For opposite signs take \(13.5<t<14\) with \(|C_t|<\tau\).
This permits a rational choice since the interval contains
\((\sqrt{6949}-29)/4\). Here \(|G_t|<677\) and
\(38<4\Omega_t<62\). Hence the weight \(\Omega_t^{-2}\) has ratio
of maximum to minimum \(R<2.7\). We show that its weighted mean
of \(x\) on the original right disk exceeds \(1/40\).

Write the root pairs as \(-m\pm b,m\pm d\). Since \(b+d<2m\)
and \(4=4m^2+2b^2+2d^2\), we have \(m>1/\sqrt3\).
Vertical slice length on the right is proportional to
\[
 \sqrt{d^2-(x-m)^2}\sqrt{(x-r_1)(x-r_2)} .
\]
The second factor increases, so pairing symmetric slices gives
ordinary mean at least \(m\) and at most half the area at \(x<0\).
Since \(r_3>-1/\sqrt3\) by interlacing, the ordinary mean of
\(\max(0,-x)\) is at most \(1/(2\sqrt3)\).
Scaling the weight to lie in \([1,R]\) gives weighted mean at least
\[
 \frac{m-(R-1)/(2\sqrt3)}{R}>\frac1{40}.
\]
Reflection gives mean below \(-1/40\) on the left. As
\((999+40t)/40>1+2100/120\), the integrals of \(N_t/(4\Omega_t^2)\)
are negative on the left and positive on the right. Using
\(u=-\tau x\) and tilt \(-\theta\) exchanges the assignments.
\end{proof}

The complete count in Theorem~\ref{thm:quartic-count} concerns the
original field at \(t=0\). The modified fields prescribe stability
on the two given ovals.

\subsection{A reversible circuit through all fifteen quartic complexes}
\label{sec:quartic-fifteen-circuit}

The seventeen-pair minimum in Theorem~\ref{thm:quartic-sharp-molecularity} concerns the particular
field realized there. Changing the field while retaining the
placement permits a single reversible circuit.

\begin{proposition}\label{prop:quartic-fifteen-circuit}
For every potential in the four-root chamber and every
\(0<\tau\le1/120\), one fixed connected graph with fifteen
reversible pairs realizes both ovals as hyperbolic limit cycles.
All four assignments of attraction and repulsion are possible.
For each field constructed below, in its displayed coordinates,
the minima on \(\Delta_4\) are fifteen reversible pairs and thirty
directed arrows. The construction for two attracting cycles has
rates affine in the potential parameters for fixed \(\tau\).
\end{proposition}

\begin{proof}
Put \(u=\tau x,\ v=\tau^2 y\),
\(X=4-2u+v,\ Y=3-u+2v\), and
\[
 F=2u^4+4v^2-4\tau^2u^2+8\theta\tau^3u+8c\tau^4 .
\]
Write \(G=g_0+g_1u+g_2v+g_3u^2+g_4uv+g_5v^2\),
\(\Delta=d_0+d_1u+d_2v,\ 4\Omega=\Delta-uG\).
Take the coefficients
\[
\begin{aligned}
 (A,g_0,g_1,g_2,g_3,g_4,g_5,d_0,d_1,d_2)
 &= (1-t)(21,2264,-997,475,-51,27,-5,209,-13,67)\\
 &\quad + t(27,2787,-1224,582,-60,39,-9,243,-9,69),
\end{aligned}
\]
where \(t=0\) or \(1/6\le t\le21/100\). The field
\[
 P=AF-\Omega F_v,\qquad Q=GF+\Omega F_u
\]
is quartic since \(F-uF_u/4\) has degree two. It preserves
\(F=0\) with cofactor \(AF_u+GF_v\).

Write \(ij=iX+jY\). The circuit, with both orientations, is
\[
 00,11,10,30,21,02,03,12,31,20,22,40,01,04,13,00.
\]
Let \(w_z\) be the coefficient at \(z\) in \((Q-2P,2Q-P)\)
after substituting \(u=(5-2X+Y)/3,\ v=(-2-X+2Y)/3\).
For each source order its two neighbor directions \(a,b\) so
\(D=[a,b]>0\), where brackets denote determinants. All fifteen
pairs of directions are independent by inspection. The rates along
\(a,b\) are \([w_z,b]/D,\ [a,w_z]/D\).

Here are finite rational checks for these rates and minimality.
For a determinant \(T=T_0+\tau^2T_2+\theta\tau^3T_3+c\tau^4T_4\)
put
\[
 e(T)=|T_2|/120^2+2|T_3|/(5\cdot120^3)+|T_4|/(4\cdot120^4).
\]
The bounds \(|\theta|<2/5,\ |c|\le1/4\) follow from interlacing
and the sum of squares of the roots. In the first column of
minima let \(T=[z'-z,81w_z]\) for all 210 ordered pairs of
distinct complexes. In the other two columns let \(T\) range over
the thirty values \([81w_z,b],[a,81w_z]\).
\[
\begin{array}{c|ccc}
 t&\min(|T_0|-e)&\min(T_0-e)&\min((T_0-e)/(81D))\\\hline
 0&14281/7200&449/40&449/19440\\
 1/6&11089/5400&230297/14400&16327/291600\\
 21/100&29887/45000&4087879/240000&156841/2430000
\end{array}
\]
To reproduce the table, extract the coefficients of
\(81(Q-2P,2Q-P)\) separately for each of the four pairs
\[
 (P,Q)=(2Au^4+4Av^2-2v(\Delta-uG),\,4v^2G+2u^3\Delta),
 \qquad (P,Q)=(AJ,GJ+\Omega J_u),\quad J=-4u^2,8u,8 .
\]
The 210 signs of \(T_0\) agree between \(t=1/6\) and \(21/100\).
All determinants are affine in \(t\), so positivity of the rates
and noncollinearity hold throughout the indicated range.
Every source therefore needs two outgoing arrows. The circuit
attains both minima by the degree sum formula.

On both closed disks \(|x|\le2,\ |y|<2\) by the root and potential
bounds in Theorem~\ref{thm:quartic-sharp-molecularity}. Thus \(|u|\le2\tau\),
\(|v|<2\tau^2\) and both concentrations are positive. Substitution
gives \(170<4\Omega<258\) (use \(|G|<2282\) at zero and
\(|G|<2393\) on the interval). As in the flux calculation there,
the log multiplier is the integral of
\(N/(4\Omega^2)\) over the compressed disk, where
\[
\begin{aligned}
 N&=\Delta G_v-Gd_2+A(G+uG_u-d_1)\\
 &=C_t+(24393-360t-1434t^2)u+(7885+3085t+370t^2)v\\
 &\quad -(147+828t+96t^2)u^2+(1264+892t+112t^2)uv\\
 &\quad -(440+392t+32t^2)v^2,\qquad
 C_t=5706t^2+23505t-4596 .
\end{aligned}
\]
The remainder after the constant and linear \(u\) terms has
absolute value less than \(19000\tau^2\). Hence
\(|N-C_t|<410\). At the three tabulated values of \(t\), the
constants are respectively \(-4596,-520,2958423/5000\).
The first two give attraction on both ovals and the last gives
repulsion on both.

For opposite signs choose a rational \(t\) inside the interval
with \(|C_t|<\tau\). The ratio of largest to smallest weight
\(\Omega^{-2}\) is below \((258/170)^2<2.31\). The weighted
mean estimate in Proposition~\ref{prop:quartic-stability} therefore
applies, giving mean \(x>1/40\) on the right disk and
\(x<-1/40\) on the left. Since
\(24000/40>1+19000/120\), the two integrals have opposite signs.
Reflecting \(x\) and replacing \(\theta\) by \(-\theta\) exchanges
the assignments.
\end{proof}

\subsection{Four hyperbolic cycles for every potential in the chamber}
\label{sec:four-positive-quartic}

When both ovals repel, the divergence averaged over the left disk
can have the opposite sign from its value at the equilibrium inside.
We use this difference to obtain two more cycles.

\begin{theorem}\label{thm:four-positive-quartic}
For every \((\theta,c)\in\mathcal R_4\) and every
\(0<\tau\le1/120\), the fifteen-pair circuit admits a quartic field with at
least four hyperbolic limit cycles in the positive quadrant. The two
prescribed algebraic ovals repel. One attracting cycle lies inside
the left oval and another outside both ovals. The right oval contains
a sink. A second such field works on both the seventeen-pair graph
and its strongly connected thirty-arrow subgraph. The respective
reaction minima in the displayed coordinates persist. For rational
\(\theta,c,\tau\) the rates can be chosen rational, hence integral
after a change of time scale.
\end{theorem}

\begin{proof}
In the two constructions of Propositions~\ref{prop:quartic-stability}
and~\ref{prop:quartic-fifteen-circuit} use the common notation
\[
 V_*=\tau^4 V(u/\tau),\qquad F=8V_*+4v^2,\qquad
 Z=(P,Q)=F(A,G)+\Omega J\nabla F,\qquad J(a,b)=(-b,a),
\]
where \(A=7\) or \(21+6t\), and
\(4\Omega=\Delta-uG,\ \Delta=d_0+d_1u+d_2v\).
Use \(13.5\le t\le14\) in the seventeen-pair family and
\(1/6\le t\le21/100\) in the fifteen-pair family. In each case set
\[
 N=4\Omega^2\operatorname{div}((A,G)/\Omega),\qquad
 N(u,0)=C_t+L_tu-k_tu^2 .
\]
Both \(L_t\) and \(k_t\) are positive. We tune \(t\) by the left
equilibrium and compare its abscissa with the centroid of its disk.

\emph{The centroid estimate.}
Use brackets for ordinary area means on the uncompressed left disk.
Write \(b=\langle x\rangle=-\beta\), \(h=x-b\),
\(a_j=\langle h^j\rangle\). We claim
\[
 V'(b)>0,\qquad -V(b)<\tfrac94 V'(b),\qquad
 \langle y^2\rangle\le6a_2.
\]
By the slice argument above \(\beta>1/\sqrt3\).
Integrating the derivatives of \((-V)^{3/2}\) and \(h(-V)^{3/2}\)
between the endpoints gives
\[
 \langle V'\rangle=0,\qquad
 \langle hV'\rangle=-\tfrac23\langle V\rangle=\langle y^2\rangle .
\]
Thus \(V'(b)=3\beta a_2-a_3>0\), since \(h\le\beta+1/\sqrt3\).
In particular \(b\) lies to the right of the left minimum, so
\(\beta<2/\sqrt3\) by the three real roots of \(V'\).

We have \(a_3>0\). Indeed
\(V(b+h)-V(b-h)=2h(V'(b)-\beta h^2)\).
If \(r_2-b\le b-r_1\), this difference is nonnegative at
\(h=r_2-b\), hence positive for \(0<h<r_2-b\). The right slices
would be shorter, contradicting centering. Thus \(r_2-b>b-r_1\).
The right slice length minus the left, taking missing slices to have
length zero, changes sign once from negative to positive at some
\(h_0>0\). Integrating it against \(h(h^2-h_0^2)\) proves the assertion.

The root identities \(\sum r_i=0,\ \sum r_i^2=4\) give
\(|r_i|\le\sqrt3\) by Cauchy--Schwarz. Thus
\(\beta-\sqrt3\le h\le\beta+1/\sqrt3\), in particular
\(a_4\le3a_2\). The second integral identity now gives
\[
 \langle y^2\rangle=(3\beta^2-1)a_2-3\beta a_3+a_4\le6a_2,\qquad
 -V(b)=(6\beta^2-2)a_2-\tfrac{11}2\beta a_3+\tfrac74a_4.
\]
Using both bounds on \(h\) gives the sharper inequality
\[
 a_4\le(2\beta-2/\sqrt3)a_3+(\sqrt3-\beta)(\beta+1/\sqrt3)a_2 .
\]
Consequently in the upper bound for \(-V(b)-9V'(b)/4\) the
coefficients of \(a_2,a_3\) are
\[
 \tfrac{17}4\beta^2+\bigl(7/(2\sqrt3)-27/4\bigr)\beta-1/4,\qquad
 -2\beta-7/(2\sqrt3)+9/4 .
\]
Both are negative by convexity and evaluation at the two endpoints.

\emph{Trapping and equilibria.}
The constant terms point strictly into the quadrant, and the other
terms on either axis have nonnegative inward component by mass action.
Every degree-four source has a target of smaller degree. Consequently
the degree-four part of \(\dot X+\dot Y\) is strictly negative on
\(X+Y=1,\ X,Y\ge0\). A sufficiently large upper cutoff on \(X+Y\)
and then sufficiently small positive lower cutoffs on \(X,Y\)
give a strictly inward polygon containing both disks. Every positive
trajectory eventually enters this polygon.

As in Theorem~\ref{thm:quartic-count}, put
\[
 \begin{aligned}
 B&=AV_*'+vG,\qquad E=\Delta-2Av,\qquad H=8V_*-2uV_*',\\
 M&=P-2uB=AH-2vE,\qquad W=E-uG,\qquad \dot F=8BF .
 \end{aligned}
\]
Every equilibrium satisfies \(M=B=0\) since the two ovals are regular
orbits. Here are bounds to apply the same localization argument to
both families. The pair counts index the rows. On \(\mathcal D\),
substitution of the two lower bounds for \(v\), meeting at \(u=5/3\),
gives \(E\ge E_0\) and \(E\ge|u|/2\). For \(|u|\ge1/50\) we have
\(|H|\le4\tau^2u^2,\ |V_*'|>0.7|u|^3\). On \(M=0\),
\(|v|\le2A\tau^2u^2/E\), giving the following bounds.
\[
 \begin{array}{c|c|c|c|c}
 & E_0 & |v/u|< & |G|\le & |vG/u^3|<\\\hline
 15&170&0.007&2374+1050|u|+54u^2&3\\
 17&40 &0.002&671+290|u|+18u^2&2
 \end{array}
\]
For a bound \(p+q|u|+ru^2\) in the third estimate use
\(2A\tau^2((50p+q)/E_0+2r)\) in the last. Thus \(B\ne0\).

For \(|u|\le1/50\), \(|H|<10^{-7}\) gives \(|v|<10^{-6}\)
on \(M=0\). On this rectangle \(M_v=-2(E+(d_2-2A)v)<-90\).
Opposite signs on the horizontal sides give one graph \(v(u)\)
with \(|v'|=|M_u/M_v|<10^{-5}\). By substitution, with primes
taken along the graph,
\[
 \begin{array}{c|ccccccc}
 &E>& W>&0<G<&|G'|<&|W'|<&4G/W<&|(4G/W)'|<\\\hline
 15&214&160&2396&1050&2450&60&1000\\
 17&49&35&677&291&690&78&1600
 \end{array}
\]
Now \(B=(AW/E)(V_*'+4GV_*/W)\) along this graph. The derivative
of \(V_*'/V_*\) is below \(-2900\), so the logarithmic derivative
argument in Theorem~\ref{thm:quartic-count} gives one simple zero
in each gap and none elsewhere. At those zeros
\[
 v=4AV_*/W\ne0,\qquad F=8V_*(1+8A^2 V_*/W^2).
\]
Thus \(v/F>0,\ 4\Omega=W+2Av>0\). These are equilibria by \(P=0\)
and \(V_*'P+vQ=BF\). As before,
\[
 (v/F)\det DZ=-M_v\frac{\dd}{\dd u}B(u,v(u)),\qquad
 \operatorname{tr} DZ=FN/(4\Omega).
\]
Hence the middle point is a saddle and the other determinants are positive.

\emph{Tuning the equilibrium signs.}
At \(u=\tau b\), the table gives
\[
 \frac{W}{4\tau G}=\frac E{4\tau G}+\frac{\beta}{4}
 >\min\left\{\frac{214\cdot120}{4\cdot2396},
              \frac{49\cdot120}{4\cdot677}\right\}
    +\frac1{4\sqrt3}>\frac94 .
\]
Thus \(V'+\tau(4G/W)V\) is positive at \(b\) and negative at the
left minimum. Its unique zero \(d\) in the left gap satisfies
\(d<b\). This abscissa depends continuously on \(t\). Choose \(t\)
in the interior of its interval so that \(N(\tau d,0)=0\).
Indeed the endpoint signs are opposite in the fifteen-pair family
by its divergence estimates. In the seventeen-pair family
\(C_{13.5}=-15,\ C_{14}=69\), and \(-2<d<0\) again gives the two signs.

Throughout \(|u|\le2\tau,\ |v|\le2\tau^2\), the polynomial \(N\)
increases in both variables. At the left equilibrium \(v<0\),
and at the saddle \(x>r_2>d,\ v>0\). At the right equilibrium,
\(x>1/\sqrt3\) since \(V'>0\) there, and
\(|v|=4A\tau^4|V|/W<2\tau^4\). Thus the signs of \(N\) are
\(-,+,+\), using \(N_u>1500,\ 0<N_v<8700\) on this box.
We obtain a source on the left, a positive-trace saddle and a sink
on the right.

\emph{The two oval averages.}
Set \(f=N/\Omega^2\). On the same box the coefficients give
\[
 \begin{array}{c|cccccc}
 &\Omega&-\Omega_u>&|\Omega_v|<&|N|<&|N_v|<&|N_{vv}|<\\\hline
 15&(42,65)&500&20&1100&8700&1100\\
 17&(9,16)&100&6&100&900&160
 \end{array}
\]
These estimates, \(|\Omega_{vv}|<1\), and the quotient rule give
\(|f_{vv}|<40\). Moreover
\[
 f(\tau x,0)=\tau(x-d)R(x),\qquad
 R(x)=\frac{L_t-k_t\tau(x+d)}{\Omega(\tau x,0)^2}.
\]
In the two rows respectively \(L_t>24000,1500\) and \(k_t<330,71\).
Hence \(R>5\), and
\(R'=\tau(-k_t/\Omega^2-2R\Omega_u/\Omega)>60\tau\).
Pairing the two signs of \(y\) by Taylor's formula now gives on
either disk, using brackets for its own area mean,
\[
 \langle f(\tau x,\tau^2y)\rangle
 \ge \tau R(d)(\langle x\rangle-d)
    +60\tau^2\langle(x-d)^2\rangle-20\tau^4\langle y^2\rangle>0 .
\]
On the left use \(b>d,\ \langle(x-d)^2\rangle\ge a_2\) and the
centroid estimate. On the right \(\langle x\rangle>1/\sqrt3\)
and \(|y|<2\). The multiplier integrals give two repelling ovals.

\emph{Two further cycles.}
Remove the two closed disks and thin exterior collars from the polygon,
retaining the outer collar boundaries. This leaves a compact forward
invariant set \(K\) with only the saddle as equilibrium. Indeed, near
a hyperbolic repeller a transverse distance \(r\) on either side
satisfies \(\dot r=a(s)r+O(r^2)\) in a phase coordinate of unit speed
on the orbit, with mean \(\bar a>0\). Multiplying \(r\) by the periodic
factor \(\exp\int_0^s(\bar a-a(\xi))\,\dd\xi\) gives strictly increasing
small positive levels. A nonempty open band \(U\subset K\) just below
the large cutoff on \(X+Y\) meets no periodic trajectory, since
\(\dot X+\dot Y<0\) throughout the quadrant on each such level.

Suppose no point of \(U\) has a periodic omega limit. By
Poincar\'e--Bendixson each omega limit consists of the saddle alone
or the saddle and homoclinic trajectories. Any weak limit of the
time-average probability measures is invariant by time translation
and supported on this limit set. Each of the at most two homoclinic
trajectories has measure zero, since its half-open unit-time arcs
are disjoint translates. Thus all limiting mass lies at the saddle,
and the average divergence tends to its positive trace.
Liouville's formula for the flow gives
\(\det D\phi_j(p)\to+\infty\) for every \(p\in U\) as integers
\(j\to\infty\). This contradicts Fatou's lemma, since injectivity
gives \(\int_U\det D\phi_j\le\operatorname{area}(K)\).
Hence a nonperiodic trajectory tends to an exterior periodic orbit.
In the left disk remove a small repelling neighborhood of the source
and an inner collar of the repelling oval. The remaining trapping
annulus contains no equilibrium. A trajectory starting on its inner
boundary cannot return there by strict entry, and has a periodic
omega limit by the same planar theorem. Both limiting cycles are
isolated, since an analytic return map with distinct iterates
converging to a fixed point cannot be locally the identity.

\emph{Hyperbolicity.}
Replace \(G\) by \(G+\varepsilon M\) also in the definition of
\(\Omega\), keeping \(\Delta\) fixed. The new field
\[
 Z_\varepsilon=Z+\varepsilon U_1,\qquad
 U_1=M\bigl(F e_2-(u/4)J\nabla F\bigr),\quad e_2=(0,1),
\]
remains quartic because \(M\) and \(F-uF_u/4\) are quadratic.
We have
\[
 \dot F=8(B+\varepsilon vM)F,\qquad
 \det(Z_\varepsilon,U_1)=FM^2 .
\]
For sufficiently small \(|\varepsilon|\), the strict graph tests,
the repelling ovals and the trapping polygon persist. Compactness
in that polygon and simplicity of the equilibria preserve the census
and all three types. The preceding existence arguments still apply.

On any additional periodic orbit \(F\) has constant nonzero sign and
\(M\) cannot vanish identically. Its quadratic part
\(-2A\tau^2u^2-2d_1uv-2(d_2-2A)v^2\) is indefinite since
\(d_1^2>4A\tau^2(d_2-2A)\), so its conic contains no Jordan curve. For the variation
\(w\) of the solution with respect to \(\varepsilon\) at fixed initial
point, the variational equation gives
\[
 \frac{\dd}{\dd s}\det(Z_\varepsilon,w)
 =(\operatorname{div} Z_\varepsilon)\det(Z_\varepsilon,w)+FM^2,
 \qquad w(0)=0.
\]
The determinant at return is nonzero, and varying the return time
adds only a tangent vector. Thus the return displacement has nonzero
parameter derivative. Its zeros on a local transversal with coordinate
\(z\) form an analytic graph \(\varepsilon=\psi(z)\), with multiplier
one exactly at critical points of \(\psi\). Each graph has countably
many critical values, including the case of a constant graph.
Countably many charts suffice by second countability of the space
of triples of initial point, period and parameter, since nearby
triples can be flowed to the same transversal with return near the
given period. Avoiding these values makes all additional cycles
hyperbolic. The two approached by nonperiodic trajectories then attract.
By persistence we can take nearby rational \(t,\varepsilon\).
For rational input data the graph solves now give rational rates,
whose denominators can be cleared simultaneously.
\end{proof}

\subsection{Excluding other algebraic carriers}
\label{sec:quartic-other-carriers}

\begin{theorem}\label{thm:quartic-other-carriers}
In Theorem~\ref{thm:four-positive-quartic} both fields can be chosen
so that \(F=0\) is the only invariant irreducible complex affine
algebraic curve. In particular both additional attracting cycles are
nonalgebraic. This holds also with integer rates for rational input.
\end{theorem}

\begin{proof}
Fix the potential and compression. After obtaining the four hyperbolic
cycles, vary the constant \(A\), the quadratic \(G\) and the affine
\(\Delta\) freely in a small real coefficient ball, retaining
\[
 Z=F(A,G)+\Omega J\nabla F,\qquad
 4\Omega=\Delta-uG,\qquad F=8V_*+4v^2.
\]
All these fields are quartic. Persistence and the strict graph tests
preserve the four cycles, the positive realizations and both minima.
Also \(\Omega>0\) on the real curve \(F=0\). We prove the assertion
on an open dense subset of this ball. Write \(g_4,g_5\) for the
coefficients of \(uv,v^2\) in \(G\), and \(d_1,d_2\) for the linear
coefficients of \(\Delta\). We may require
\[
 g_5(5A-d_2+\tau^2g_4)\ne0,\qquad N\not\equiv0 .
\]

\emph{The restriction of the speed.}
On the smooth affine curve \(F=0\) reduce every polynomial modulo
\(v^2=-2V_*\). With weights \(1,2\) on \(u,v\), respectively, the
restrictions of weight at most \(k\) form the space
\[
 \mathcal L_k=\{p(u)+v q(u):\ \deg p\le k,\ \deg q\le k-2\},
 \qquad \dim\mathcal L_k=2k\quad(k\ge1).
\]
At infinity put \(s=1/u,\ w=v/u^2\). The two points over \(s=0\)
have \(w=\pm i/\sqrt2+O(s^2)\). Thus \(\mathcal L_k\) is exactly the
space of rational functions regular on the affine curve with poles
of order at most \(k\) at both ends. Indeed the even part and the
odd part divided by \(v\) are rational in \(u\) without finite poles,
including at the simple branch points where \(v\) is a local coordinate.
The two expansions then give the degree bounds.

The restriction of \(\Omega\) ranges over the entire eight-dimensional
subspace \(\mathcal W\subset\mathcal L_5\) given by
\[
 [u^4]p=[u^3]q=0 .
\]
This follows by expanding \((\Delta-uG)/4\), since \(u v^2\)
reduces to a quintic without quartic term. Generically the ten zeros
are simple with distinct nonreal abscissae and \(v\ne0\).
Indeed \(p^2+2V_*q^2\) has degree ten and is generically squarefree
and coprime to \(V_*\), as seen by taking \(p=u^5+\text{constant}\)
with simple roots away from the branch points and \(q\) a small
nonzero constant. A real abscissa at a nonreal point would also
give the conjugate point and a multiple root, and real zeros are
excluded by positivity.

At each zero the tangent and normal eigenvalues are respectively
\[
 \lambda=-8v\,\frac{\mathrm d}{\mathrm du}(\Omega|_{F=0}),
 \qquad \mu=8(AV_*'+vG).
\]
We may require \(\mu/\lambda\) nonreal at all ten points. To see
density, locally label the simple zeros. At any one abscissa \(z\),
vary \(\Omega\) by \((u-z)(u-\bar z)(a+bu)\) with real \(a,b\).
Such cubics are available by varying \(G,\Delta\). This fixes the
point while varying the derivative freely in \(\mathbb C\).
Since \(V_*'\) has only real zeros, we may ensure
\(V_*'(z)/\lambda\) nonreal, then vary \(A\) independently. Each
condition is open and dense, so they hold simultaneously.

\emph{Intersection with a second curve.}
Suppose \(D\) is an irreducible invariant polynomial distinct from
\(F\), of weighted degree \(m>0\). The function \(D|_{F=0}\) has
pole order exactly \(m\) at both ends. Indeed \(s^5 Z\) in
\((s,w)\) extends regularly across \(s=0\), with
\(\dot s=-2g_5w^3\) there. In the other component the singular terms
cancel because the highest weighted terms of \(P,Q\) are
\(2g_5uv^3,4g_5v^4\). Both ends are therefore regular transverse
points for this field. If \(s^m D(1/s,w/s^2)\) vanished at either,
its zero set would contain the same local leaf as \(F=0\), impossible
for distinct irreducible curves. Here the transformed polynomial
has no factor \(s\), so invariance extends from \(s\ne0\) by
continuity along each branch.

At finite points uniqueness likewise restricts intersections to
the ten zeros of \(\Omega\). Each intersection is simple. Indeed
choose local coordinates \(x,y=F\) centered at the intersection
with diagonal linear part \((\lambda x,\mu y)\). On any branch
other than \(y=0\), parametrize by \(y=t^j\). In
\[
 (\mu+O(x,y))\,t x'(t)=j(\lambda x(t)+O((x,y)^2))
\]
each successive coefficient is uniquely determined since
\(k\mu-j\lambda\ne0\) for \(k\ge1\). Only powers of \(t^j\)
occur by induction, and the graph \(x=x(y)\) is unique. Thus the
reduced curve has just one branch there, transverse to \(F\).

Consequently \(\Omega/D\) on the curve is regular at all finite
points and has order \(m-5\) at both ends. Hence \(m\le5\).
For \(m<5\) this would factor \(\Omega|_{F=0}\) into nonzero
members of \(\mathcal L_j,\mathcal L_{5-j}\) with \(j=1\) or \(2\),
each having full pole order at both ends. Such products lie in a
proper algebraic subset of \(\mathcal W\). Indeed, fix the smaller
factor up to scale, giving at most \(2j-1\) parameters. Multiplication
by it imposes two independent linear conditions on the larger factor
for the product to lie in \(\mathcal W\). To see this, the coefficients
of the two highest pole orders at both ends can be prescribed freely
in \(\mathcal L_{5-j}\), since \(5-j\ge3\). Multiplication is invertible
on these four coefficients, by full pole order of the smaller factor.
Membership in \(\mathcal W\) requires equality of the two leading
coefficients and zero sum of the next two. Thus the products depend
on at most \(2j-1+2(5-j)-2=7\) parameters. More explicitly, on
each of finitely many normalization and nonzero-minor charts the
eight coefficients are rational functions of seven variables and
hence algebraically dependent. This excludes the products on an open
dense subset of the real coefficient ball as well.

\emph{The remaining weight.}
For \(m=5\) the quotient is constant, so after scaling
\(D=\Omega+F R\), \(R=a u+b\). Its cofactor is necessarily
\[
 K=J\nabla F\cdot\nabla\Omega+F G_v
   =2d_2V_*'-2v(d_1-G-uG_u)+(8V_*-2uV_*'+4v^2)G_v .
\]
Indeed this has degree at most three and gives the required cofactor
on \(F=0\), where \(D=\Omega\). Two such cubics agreeing on the
irreducible quartic coincide. Using \(B=AV_*'+vG\), the identity
\(ZD=KD\) now reduces to
\[
 -N/4+(8B-K)R+aP=0,
 \qquad N=4\Omega^2\operatorname{div}((A,G)/\Omega).
\]
The coefficient of \(u^4\) is \(2a(5A-d_2+\tau^2g_4)\),
forcing \(a=0\). That of \(v^3\) then gives \(-2b g_5=0\),
contradicting \(N\not\equiv0\).

An algebraic periodic orbit would lie on an invariant irreducible
factor by tangency along an arc. Thus every cycle off \(F=0\)
is nonalgebraic. All the choices above hold on a nonempty open
set, so rational coefficients \(A,G,\Delta\) suffice. For rational
input the positive rates can again be cleared to integers.
\end{proof}

\section{Three attracting algebraic cycles on a smooth quartic}
\label{sec:three-positive-quartic}

A potential curve at molecularity four can carry at most two
positive limit cycles (Theorem~\ref{thm:chemical-many-ovals}).
This bound depends on the shape of the curve. We now construct
a smooth quartic with four real ovals and place three of them
in the positive quadrant.

\begin{theorem}\label{thm:three-positive-quartic}
The complete reversible graph on the fifteen two-species complexes
of molecularity at most four admits positive integer rates with
exactly three nonconstant periodic orbits in the open quadrant.
They are hyperbolic attractors on a single smooth projective
quartic. In particular \(W^a(4)\ge3\).
No polynomial field of degree at most three has even one of these
ovals as a limit cycle, in any affine placement.
\end{theorem}

\begin{proof}
\textit{The four ovals.} The idea is to separate three negative regions with two straight
lines. Large changes of scale in opposite directions then allow
strict coefficient signs on all three chemical facets.
Put \(x=100u,\ y=10^{-6}v\) and define
\[
\begin{aligned}
 G(u,v)&=u+v+u^2v^2-4uv-\tfrac1{10}(u^2v+uv^2),\\
 F(x,y)&=100G(u,v)+1+10^{-8}x^2+10^{-14}x^3+10^{-20}x^4\\
       &\qquad +10^8(y^2+y^3)+y^4+1000xy^3 .
\end{aligned}
\]
The leading form is positive definite, since
\[
 F_4=10^{-20}x^4+y^2(10^{10}x^2+1000xy+y^2).
\]
The projective quartic is smooth. Here is a small determinant
check over the integers. Homogenize \(10^{20}F\) to \(\Phi(x,y,z)\).
Index the rows and columns of a matrix \(M\) by the same ordered
list of the 36 monomials of degree seven. In row \(m\) place
the coefficient vector of \((m/t^3)\Phi_t\), where \(t\) is the
first variable in the order \(x,y,z\) whose exponent in \(m\)
is at least three. Direct reduction gives
\(\det M\equiv5\pmod7\).
Thus the partials generate every form of degree seven and have
no common projective zero. In particular \(F\) is irreducible
over \(\mathbb C\) by B\'ezout.

On the positive axes \(F>0\). The same holds for the two cuts
\(u=10\) and \(v=10\) in the quadrant, since
\[
 G(10,v)=10-49v+99v^2>0,\qquad G(u,10)=G(10,u).
\]
Test the four points
\[
 (u,v)=(1,1),\quad (1000,1/20),\quad (1/20,1000),\quad (-1,-1).
\]
The first two points give \(G=-6/5\) and \(G=-8501/5\).
At the third and fourth we find \(-8501/5\) and \(-24/5\).
The corresponding upper bounds for \(F-100G\) are
\(2,113,102,2\).
Hence \(F<0\) has at least three distinct components in the
open quadrant and a fourth outside it. All are bounded and
the outer boundary of each is a different smooth oval.
Harnack's inequality allows only four ovals, so these exhaust the
real locus and each bounds a disk with \(F<0\) in its interior.

\textit{Attraction and the global count.} Use the field
\[
 H=1+y,\qquad
 (P,Q)=F(-12/5,4)+H(F_y,-F_x).
\]
The three positive ovals are regular periodic orbits since \(H>0\)
there. On every trajectory off the curve in the open quadrant,
\[
 \mathrm d\log|F|=\omega,\qquad
 \omega=\frac{4\,\mathrm dx+(12/5)\,\mathrm dy}{1+y},
 \qquad
 \mathrm d\omega=\frac{4}{(1+y)^2}\,\mathrm dx\wedge\mathrm dy.
\]
Green's theorem excludes every further periodic orbit there.
On the curve the same one-form evaluated on the field equals
the cofactor \(-12F_x/5+4F_y\). Each oval is traversed clockwise,
so its log multiplier is
\(-\iint_D4(1+y)^{-2}\,\mathrm dx\,\mathrm dy<0\) for its disk \(D\).

\textit{The chemical signs.} Take concentrations \(X=x,\ Y=y/100\). On the axes we need
positive coefficients of \(P(0,y)\) and \(Q(x,0)\). For
\(f_i=[y^i]F(0,y)\), \(g_i=[x^i]F(x,0)\) the two lists are
\[
 (i-12/5)f_i+(i+1)f_{i+1},\qquad
 4g_i-(i+1)g_{i+1},\qquad 0\le i\le4 ,
\]
with missing indices zero. Both are strictly positive since
\[
 (f_i)=(1,10^8,10^8,10^8,1),\qquad
 (g_i)=(1,1,10^{-8},10^{-14},10^{-20}).
\]
For the total velocity multiply by \(100\) and set
\(w_i=[x^{4-i}y^i]F_4\). Then
\[
 (w_i)=(10^{-20},0,10^{10},1000,1),\qquad
 [x^{4-i}y^i](100P+Q)=(-236+100i)w_i-(5-i)w_{i-1}<0 .
\]
Positive rescaling of \(y\) preserves the signs. At every source
the coefficient vector therefore lies in the interior of the cone
generated by the differences to the other complexes. Assign
sufficiently small positive rational rates to all outgoing arrows,
then express the remaining vector as a nonnegative rational
combination of differences to the vertices. A common time scaling
clears denominators.

\textit{The lower bound.} A field of degree at most three tangent to an oval
preserves \(F\) by irreducibility. Homogenize its two components
to cubics, append a zero component, and subtract one fourth of
the homogenized cofactor times the Euler field. The resulting
syzygy is a constant cross product with \(\nabla\Phi\), since
the three cubic partials form a regular sequence. Its third
component vanishes at \(z=0\), so the first two entries of the
constant vector vanish. Indeed, no nonzero constant directional
derivative of \(F_4\) vanishes identically, by positive definiteness.
The third component is therefore zero everywhere and the cofactor
vanishes. Hence the field is a constant multiple of \((F_y,-F_x)\).
Its regular ovals lie in period annuli. An invertible affine
change preserves the degree and isolation of a periodic orbit.
\end{proof}

The construction holds on an open set of real quartics with real rates. The
strict facet inequalities, definite leading form, smoothness and
four negative tests persist. On each cut the restriction has
positive leading coefficient and is strictly positive on the
closed half-line, a condition open in degree four. The same
argument applies on both axes. The nearby rational quartics
therefore give further integer-rate examples.

\section{Nine hyperbolic cycles at molecularity four}
\label{sec:nine-quartic}

We now allow the orbits to move off the prescribed curve. The two
wells of a quartic Hamiltonian give three return maps, one in each
well and one surrounding both. We arrange eight sign changes among
these maps. The chemical boundary inequalities then provide a ninth
cycle farther out.

\begin{theorem}\label{thm:nine-quartic}
A reversible tetramolecular system on two species with positive
integer rates has at least nine hyperbolic positive limit cycles.
Three surround the left well and three the right, with a further
three surrounding both. In each well the selected cycles repel,
attract and repel in order from inside out. The surrounding cycles
attract, repel and attract in that order. We make no assertion about
algebraicity.

The same field admits the complete reversible graph on \(\Delta_4\),
a connected graph of seventeen reversible pairs and a strongly
connected graph of thirty directed arrows. The last two counts are
minimal among reversible and directed realizations, respectively,
of this field in the displayed coordinates.
\end{theorem}

\begin{proof}
Put \(J(p,q)=(-q,p)\) and take
\[
 H=\frac{y^2}{2}+\frac{(x^2-1)^2}{4},\qquad
 (u,v)=(\tau x,\tau^2 y),\qquad
 (X,Y)=(4-2u+v,3-u+2v),
\]
where \(\tau>0\) is small and \(X,Y\) are concentrations.
Write \(F=8\tau^4H=2(u^2-\tau^2)^2+4v^2\). In \(u,v\) define
\[
\begin{aligned}
 A&=12,\qquad \Delta=50+3u+20v,\qquad
 4\Omega=\Delta-uG,\qquad \Omega_*=\Omega(0,0),\\
 G&=690-\tfrac{1331}{4}u+\tfrac{2778}{25}v
      -\tfrac{92}{25}u^2+\tfrac{24941}{1250}uv-\tfrac{49}{4}v^2,\\
 Z_\tau&=F(A,G)+\Omega J\nabla F\\
 &\quad+\left((-154+70u-393v/10)v^3,\
 8\Omega_*(a\tau^6v+b\tau^4u^2v+c\tau^2v^3)\right).
\end{aligned}
\]
The constants \(a,b,c\) will control the return displacements.
The field has degree at most four since \(F-uF_u/4\) is quadratic.

\emph{The chemical constraints.}
At \(\tau=0\) the field is
\[
 P=24u^4+48v^2-2v(\Delta-uG)+(-154+70u-393v/10)v^3,
 \qquad Q=4v^2G+2u^3\Delta.
\]
Let \(p=Q-2P,\ q=2Q-P\), with
\(u=(5-2X+Y)/3,\ v=(-2-X+2Y)/3\).
For \(0\le j\le4\) the minima of the three lists
\[
 [Y^j]p(0,Y),\qquad [X^j]q(X,0),\qquad
 -[X^{4-j}Y^j](p+q)
\]
are respectively \(28654/50625\), \(91699/101250\) and \(1202/1875\),
by expansion. These strict inward signs put every coefficient vector
in the interior of its source cone. Thus a small common positive
rate on every arrow leaves a realizable residual at each source.
They also give a fixed trapping polygon
\[
              X,Y\ge\delta,\qquad X+Y\le B .
\]
Indeed the quartic part of the total velocity is strictly negative
on the unit simplex, so take \(B\) large. Then the positive inflows
on the compact axis segments permit a small \(\delta>0\). The polygon
contains \((4,3)\) in its interior and remains strictly inward for
all sufficiently small coefficient perturbations.

For the sparse realizations use the following two targets per
source, writing \(ij=iX+jY\).
\[
\begin{array}{c|rrrrrrrr}
 z&00&01&02&03&04&10&11&12\\\hline
 z_1&04&03&04&04&03&02&00&13\\
 z_2&11&22&10&21&30&30&21&20
\end{array}
\qquad
\begin{array}{c|rrrrrrr}
 z&13&20&21&22&30&31&40\\\hline
 z_1&12&12&11&01&04&20&21\\
 z_2&22&31&40&13&10&40&31
\end{array}
\]
The bidirectional arrows form the paths
\(00,11,21,40,31,20,12,13,22,01\) and \(02,10,30,04,03\),
with the remaining arrows joining the paths in both directions
or staying on one path. For coefficient vector \(w_z\) at \(z\),
put \(d_i=z_i-z\) and denote determinants by brackets. Substitution
at \(\tau=0\) gives
\[
 \min_{z\ne z'\in\Delta_4}|[w_z,z'-z]|=3704/50625,\quad
 \min_z\min\left(\frac{[w_z,d_2]}{[d_1,d_2]},
                   \frac{[d_1,w_z]}{[d_1,d_2]}\right)=1202/5625.
\]
Thus every source requires two arrows and the table supplies them.
Give the four missing reverses small positive rates and compensate
using the two independent directions at each affected source.

At \(0j,\ j<4\), direct expansion gives
\((w_{0j})_2>(3-j)(w_{0j})_1\) and \((w_{0j})_1>0\).
Every direction leaving this column has slope at most \(3-j\).
Each of the four sources therefore needs an upward vertical arrow
as well as one leaving the column. The source \(04\) must also
leave the column. In a reversible graph these five degrees sum to
at least \(2\cdot4+5=13\), and the other ten to at least twenty.
Hence at least seventeen pairs are necessary. All these strict
tests persist under small perturbations.

\emph{The order-five displacement.}
On each fixed compact set in \(x,y\), divide the transformed field
by \(8\tau\Omega>0\). The result is
\[
 W+\frac1{8\Omega}\left(
   \tau^4(-154+70\tau x-393\tau^2y/10)y^3,\
   8\tau^5\Omega_*y(a+bx^2+cy^2)\right),
\quad W=J\nabla H+HR,
\]
where \(R=(\tau^2 A,\tau G)/\Omega\) at \(u=\tau x,\ v=\tau^2y\).
The choice of \(G\) cancels two terms in the divergence. Indeed
\[
 D=\operatorname{div}R
 =\tau^3\frac{\Delta G_v-G\Delta_v+A(G+uG_u-\Delta_u)}
                 {4\Omega^2}
 =\tau^5(Lx^2+L_1 y)+O(\tau^6),
\]
where the numerator in the fraction has zero constant and linear
\(u\) coefficients, \(L=(1223/1250)/(4\Omega_*^2)>0\) and \(L_1\)
is constant. Set
\[
 m=\exp\left(\int_0^x R_2(s,0)\,\dd s
                -\int_0^y R_1(x,z)\,\dd z\right).
\]
Since \(\nabla\log m=(R_2-\int_0^y D(x,z)\,\dd z,-R_1)\),
\[
 \operatorname{div}(mW)
  =m\left(HD-W_1\int_0^y D(x,z)\,\dd z\right).
\]
Also \(m/\Omega=\Omega_*^{-1}+c_1\tau x+O(\tau^2)\) for a constant
\(c_1\), so the first added component contributes only an odd
multiple of \(y^3\) at order five. Thus the divergence of the full
scaled field times \(m\) starts at order five, with even part in
\(y\) at that order equal to
\[
             Lx^2(H+y^2)+a+bx^2+3cy^2 .
\]
All expansions hold with derivatives by analyticity.

For \(0<h<1/4\) let \(D_h\) be either disk of \(H<h\), and for
\(h>1/4\) take the whole sublevel set. Write \(S(h)\) for its area,
\(\langle\cdot\rangle\) for area mean and \(M(h)=\langle x^2\rangle\).
Take the section \(x=\pm1,\ y>0\) in the corresponding well, or
\(x=0,\ y>0\) outside. On any compact regular energy band in one
of these annuli the one-turn return in energy \(R_\tau(h)\)
exists for small \(\tau\) by continuous dependence and transversality.

Close the counterclockwise returning arc along the section.
Only the segment from return to start contributes to the outward
flux. Since the weighted horizontal velocity there is \(-y+O(\tau)\)
with \(y\) bounded away from zero, the flux is
\((R_\tau(h)-h)(1+O(\tau))\). The enclosed disk differs from \(D_h\)
by area \(O(\tau)\), so we can integrate the order-five coefficient
over \(D_h\). The odd terms vanish. Integrating the derivatives
in \(y\) of \(y(h-H)\) and \(x^2y(h-H)\), and in \(x\) of \(x(h-H)\),
gives
\[
 \langle x^2(H+y^2)\rangle=hM(h),\qquad
 \langle h-H\rangle=\langle y^2\rangle
   =\langle x^4-x^2\rangle=\frac{4h+M(h)-1}{7}.
\]
Green's theorem now gives
\[
 R_\tau(h)-h=\tau^5 L S(h) f(h)+O(\tau^6),\qquad
 f(h)=hM(h)+a_0+a_1h+a_2M(h),
\]
where \(L(a_0,a_1,a_2)=(a-3c/7,12c/7,b+3c/7)\). We can therefore
prescribe all three coefficients.

\emph{Eight sign changes.}
In either well substitute \(x^2=1+2\sqrt h\,z\) in the vertical
slices. With expectation under the density proportional to
\(\sqrt{1-z^2}\) on \([-1,1]\), this gives
\[
 M(h)=\frac{\mathbb E\sqrt{1+2\sqrt h\,z}}
             {\mathbb E(1+2\sqrt h\,z)^{-1/2}}
 =1-\tfrac12 h-\tfrac7{16}h^2-\tfrac{203}{256}h^3+O(h^4).
\]
The moments of orders two, four and six are \(1/4,1/8,5/64\).
Thus \(f_0(h)=hM(h)+(8-11h-8M(h))/7\) starts with \(15h^3/32\).
The Taylor polynomials of \(1,h,M(h)\) through degree two are
independent. Choose \(a_0,a_1,a_2\) so that \(f\) agrees through
degree two with \((15/32)(h-\eta)(h-2\eta)(h-3\eta)\). These
coefficients tend to those of \(f_0\) as \(\eta\downarrow0\).
Consequently \(\eta^{-3}f(\eta z)\) converges uniformly on compact
intervals to \((15/32)(z-1)(z-2)(z-3)\), giving signs \(-,+,-,+\)
at \(z=1/2,3/2,5/2,7/2\) for small positive \(\eta\).

On the exterior annulus \(M(1/4+)=4/5\), since the right lobe at
the saddle level has vertical lengths proportional to
\(x\sqrt{2-x^2}\) for \(0<x<\sqrt2\). Hence \(f_0(1/4+)=1/28\),
whereas \(f_0(1)=(-3-M(1))/7<0\). Rescaling \(x=h^{1/4}\xi\),
\(y=h^{1/2}\zeta\) gives limiting disk
\(\xi^4/4+\zeta^2/2<1\), so \(M(h)\) grows as a positive constant
times \(\sqrt h\). Fix three regular exterior samples with signs
\(+,-,+\), then fix \(\eta>0\) small enough to preserve these
signs for \(f\) and give the inner signs above. For sufficiently
small \(\tau>0\) all three compact bands lie in the trapping polygon
and the actual return displacements have these same signs.

\emph{Localizing the equilibria.}
At \(\tau=0\) the only positive equilibrium is \((4,3)\).
For a direct check form
\[
 U(T)=\frac{\operatorname{Res}_{s}
          (p(X(T,s),Y(T,s)),q(X(T,s),Y(T,s)))}{(T-T_0)^3}.
\]
Each quotient has degree thirteen. The final column gives the
sign variations of its Sturm sequence at \(0,l,r,+\infty\),
respectively. None of the finite test points is a root.
\[
 \begin{array}{c|c|c|c}
 (X,Y)&T_0&(l,r)&\text{variations}\\ \hline
 (T,s)&4&(4,5)&6,6,5,5\\
 (s,T)&3&(13,14)&6,6,5,5\\
 (T-s,s)&7&(11,12)&6,6,5,5
 \end{array}
\]
Hence \(4\le X<5\), either \(Y=3\) or \(13<Y<14\), and either
\(X+Y=7\) or \(11<X+Y<12\), forcing the asserted point.

By compactness all equilibria in the polygon tend to \(u=v=0\).
For \(r=\max(\tau,|u|)\) the first equation gives
\(8\Omega v=O(r^4+v^2)\), so \(v=O(r^4)\). The second gives
\(8\Omega(u^3-\tau^2u)=O(r^4)\), whence \(u=O(\tau)\) by division
by \(u^3\) if \(|u|/\tau\) were unbounded. Thus every scaled limit
is one of \((0,0),(\pm1,0)\). Every exterior Hamiltonian loop in
the chosen band surrounds all three with uniform clearance. So do
the nearby closed turns by continuity of winding number.

\emph{Hyperbolicity and trapping.}
Fix such a small \(\tau\). In \(u,v\) rotate by replacing \(Z_\tau\)
with \(Z_{\tau,\varepsilon}=Z_\tau+\varepsilon JZ_\tau\).
This preserves all equilibria and, for small \(\varepsilon\), the
strict graph tests, the polygon, the return bands and the sample
signs. We may choose \(\varepsilon\) so every periodic orbit in the
polygon is hyperbolic. Indeed
\(\det(Z_{\tau,\varepsilon},\partial_\varepsilon Z_{\tau,\varepsilon})
=|Z_\tau|^2>0\) off the equilibria. The variational equation for
the determinant of the field and the parameter variation has
this positive forcing and linear coefficient
\(\operatorname{div}Z_{\tau,\varepsilon}\). Thus the return
displacement at a closed orbit has nonzero parameter derivative,
since varying the return time adds only a tangent vector. Its
zeros locally express \(\varepsilon\) as an analytic function of the
section coordinate. Nonhyperbolic orbits give critical values,
a countable set even for constant functions. Countably many such
charts suffice by second countability of the space of initial
point, period and parameter, flowing nearby points to a common
section.

The sign changes give the indicated six cycles in the wells and
two surrounding them, with the outer selected cycle repelling.
Indeed a crossing from negative to positive displacement is
repelling and the opposite crossing attracting. The return maps
are increasing and all fixed points simple. Take an exterior
collar of the last repeller with transverse boundary pointing
away from the cycle, possible by hyperbolicity. Between this
boundary and the polygon is a trapping annulus without equilibria.
A trajectory starting at the collar boundary cannot return there
and tends to a periodic orbit by the Poincar\'e--Bendixson theorem.
This ninth orbit attracts by hyperbolicity. It surrounds the collar
by the index theorem, since its disk contains an equilibrium and all
equilibria in the polygon lie inside the repeller.

The nine orbits persist under small coefficient changes. Choose
nearby rational coefficients. The strict graph tests permit
rational rates on all three graphs by solving in the two listed
directions at each source after assigning small positive rational
rates to the additional arrows. A common time scaling clears all
denominators.
\end{proof}

\section{Fifteen nested cycles near a quartic center}
\label{sec:higher-rank-centers}

The two-well construction distributes cycles among several regions.
For a single nest we start with a center and multiply the field
by a positive affine function. This changes the speed on each
orbit. More importantly, it changes which return coefficients
we can prescribe by a perturbation. We use this freedom to obtain
one more cycle than the direct rank calculation gives in degree four.
The exact determinant and circuit calculations at the quartic
crossing use SageMath 10.9 and can be replayed with
\path{verify_quartic_center.py}.

\begin{theorem}\label{thm:quartic-fifteen}
For \(d=4,5,6,7,8\) the complete reversible two-species graph
of molecularity \(d\) admits positive integer rates giving at least
\(15,23,34,47,62\) nested hyperbolic limit cycles, respectively.
They can be chosen arbitrarily close to \((1,1)\).
\end{theorem}

\begin{proof}
Put \(x=X-1,y=Y-1,R=x^2+y^2\), and use \(d-1\) affine forms
\(L_i=1+A_ix+B_iy\). The first two triples
\((A_i,B_i,c_i)\) are
\((43/40,-1/20,3/100)\) and \((-9/80,-11/80,-6)\).
Write \(D=\prod L_i\) and define
\[
 H=R\prod_i L_i^{2c_i},\qquad
 Z=D(-y,x)+R\sum_i c_i(D/L_i)J\nabla L_i,\quad J(u,v)=(-v,u).
\]
Locally \(Z=\frac12D\prod_i L_i^{-2c_i}J\nabla H\).
With only the first two forms, expansion in \(X,Y\) gives
minimum \(1285/320000\) among the twelve margins
in \eqref{eq:chemical-signs}, with signs taken inwards.
Take the additional forms with \(A_i,B_i>0,\ A_i+B_i<1\).
At zero additional exponents each new factor multiplies the original
field by a polynomial with strictly positive constant and both
linear coefficients in concentrations. On each axis and on the
top degree this is convolution with a strictly positive two-term
list. Hence the three strict facet tests persist, and continue to
hold for all sufficiently small additional exponents.

\paragraph{From a perturbation to its return coefficients.}
Set \(\phi=\prod_i L_i^{c_i}\) and perturb \(Z\) by \(\epsilon U\).
On \(H=h\) we have \(\nabla H\,\dd t=2(\phi^2/D)(\dd y,-\dd x)\).
The first derivative at zero of the return displacement in \(H\),
divided by \(2\pi\), is therefore
\[
 \mathcal M_U(h)=\frac{1}{\pi}\iint_{H\le h}
       \operatorname{div}((\phi^2/D)U)\,\dd x\,\dd y
   =\sum_{j\ge0} N_j(U) h^{j+1},
\]
where the integral is over the small disk at the origin.
This follows by integrating \(\dot H=\epsilon U\cdot\nabla H\)
around the unperturbed turn and applying Green's theorem.
On a ray of radius \(r\), set \(\rho=r\phi=\sqrt H\).
For \(g=\operatorname{div}((\phi^2/D)U)\) we have
\[
 [\rho^{2j+1}](rg\,\dd r/\dd\rho)=[r^{2j}]g\phi^{-2j-2}
\]
by changing variable in the residue at zero. The radial inverse
is analytic uniformly in angle and nearby parameters. Odd
homogeneous degrees vanish on averaging. Radial integration
therefore gives a convergent expansion. With \(T_j=\prod_i
L_i^{-1-2jc_i}\) we obtain
\[
 N_j(U)=\frac{1}{j+1}\left\langle
 \left[T_j\operatorname{div}U+
       \sum_i(2c_i-1)(T_j/L_i)\nabla L_i\cdot U\right]_{2j}
 \right\rangle .
\]
Here the subscript selects the homogeneous part of degree \(2j\).
The unit-circle average kills monomials odd in either variable and
\[
 \langle x^{2i}y^{2k}\rangle=
 \frac{(2i)!(2k)!}{4^{i+k}i!k!(i+k)!}.
\]

\paragraph{Independent coefficients.}
Order the monomials \(x^iy^{k-i}e_w\) lexicographically by
\((k,i,w)\) with \(1\le k\le d,\ 0\le i\le k,\ w=1,2\).
Use the first \(d^2-2\) columns and append \(y^d e_1\).

First take the first \(d-3\) additional triples from
\[
 (1/4,1/2,z),\quad (1/2,1/5,3z),\quad (1/4,1/3,7z),\quad
 (1/7,1/5,2z),\quad(3/7,1/6,11z).
\]
At \(z=10^{-6}\) the determinants on rows \(0,\ldots,d^2-2\)
are respectively \(137,67,136,74,152\) modulo \(257\).
All factorials in the averages and binomial expansions have
arguments below the prime. The determinants are polynomials in
\(z\), so each remains nonzero for all sufficiently small
positive \(z\), where the chemical signs hold. In particular
this argument does not require the chemical inequalities at
the test value \(10^{-6}\).

For each such rank test put \(m=d^2-2\). Write
\(\prod_{i=1}^m(t-i)=\sum p_j t^j\).
Prescribe \(N_j(U)=p_j\eta^{m-j}\) for \(0\le j\le m\).
This gives a bounded analytic direction as \(\eta\to0\).
The energy variation at \(\eta t\) divided by \(\eta^{m+1}\)
converges in \(C^1\) on compact positive intervals to
\(t\prod_{i=1}^m(t-i)\), since the higher terms are uniformly \(O(\eta)\) after scaling.

\paragraph{The extra quartic cycle.}
To gain one more quartic cycle take the third triple
\((s,2s,0)\), \(s=(2241408+v)/10^7,\ 0\le v\le1\).
Let \(f,g\) be the determinants with rows \(0,\ldots,13\)
followed by row \(14,15\), respectively. They have degrees
\(115,117\) in \(v\), and rational expansion gives
\[
\begin{gathered}
 10^{39}f(0)>1,\quad 10^{39}f(1)<-1,\quad
 10^{39}f'(0)<-2,\quad
 10^{43}\sum_{j>0}|[v^j]f'|<1,\\
 10^{35}g(0)<-1,\qquad
 10^{36}\sum_{j>0}|[v^j]g|<1.
\end{gathered}
\]
Thus \(f/g\) has a simple zero in the open interval.
Now set \(m=15\) and use the prescription above omitting row 14.
The retained system is invertible because \(g\ne0\).
At \(\eta=0\) its right side is the last unit vector. Replacing
the last row by row 14 shows that the omitted value is \(f/g\).
Thus the implicit
function theorem gives \(v(\eta)\) such that it equals
\(p_{14}\eta\). This gives the same limit for \(m=15\).

In each construction choose \(\eta>0\) small and then perturb
by \(\epsilon U\) with \(\epsilon>0\) sufficiently small.
On the resulting compact band of regular energies the return
displacement divided by \(2\pi\epsilon\) converges in \(C^1\)
to \(\mathcal M_U\). Each simple positive zero thus gives a
hyperbolic cycle. Strict facets and
hyperbolicity permit rational approximation and a common time
scaling.
\end{proof}

\begin{corollary}\label{cor:quartic-exact-fifteen}
At the quartic crossing the local cyclicity under arbitrary quartic
perturbations is exactly fifteen. Here local cyclicity counts the
largest number of isolated periodic orbits that can shrink to the
center simultaneously as the fields approach the given field.
\end{corollary}
\begin{proof}
Write \(Z_0\) for the field using only the first two forms.
Replace \(R\) by a quadratic \(A\) with \([x^2]A=1\) and replace
\((-y,x)\) by \(J\nabla A/2\). Vary \(A\), the two normalized
forms, the two exponents and a constant time factor \(\lambda\).
These give twelve parameters. Also allow the two slopes
of \(N=L_3\) and its exponent \(q=c_3\)
to vary independently. This gives a family of centers, since
the energy minimum persists. At the base field \(NZ_0\) with
\(q=0\), a zero variation restricted to \(N=0\) gives
\[
  \delta N\,Z_0+\delta q\,R L_1 L_2 J\nabla N=0.
\]
At the real intersection of \(N=0\) and \(L_1=0\), we have
\(L_2\ne0\) since the common point of the first two forms
has \(x+2y>0\). Thus \(Z_0\cdot\nabla N\ne0\) there by
the independence of \(\nabla L_1,\nabla N\). Taking the scalar
product with \(\nabla N\) shows \(N\mid\delta N\), so the fixed
constant term gives \(\delta N=0\), and then \(\delta q=0\).
It remains to show that \(\delta Z_0=0\) forces the twelve
variations to vanish. Differentiate the cofactor identity
\(Z_0 A=K A\), where \(K=-2\sum_{i=1}^2 c_i Z_0 L_i/L_i\)
along the cubic family. On each complex line \(y=\pm ix\) we
obtain \(Z_0(\delta A)=K\delta A\). Thus
\(\delta A\, L_1^{2c_1}L_2^{2c_2}\) is constant there as a
germ, since \(Z_0\) is nonzero on the punctured line near zero.
A nonzero restriction of \(\delta A\) would have logarithmic
derivative of residue \(-2c_1\) at the root of \(L_1\), impossible
since this is nonintegral and the two restricted roots differ.
So \(R\mid\delta A\) and normalization gives \(\delta A=0\).
Now \(\delta(\lambda L_1L_2)\) vanishes on \(R=0\), hence is
a constant multiple of \(R\). It vanishes also at the real
intersection of the two lines, so is zero. Coprimality and the
normalizations give zero variations of the forms and time factor.
Independence of the two gradients then gives \(\delta c_1=\delta c_2=0\).

The fifteen directions have independent return variations through
row fifteen because \(g\ne0\). Together with the fifteen center
parameters they give local coordinates on all thirty coefficients.
After recentering at the moving equilibrium, divide the signed
radius displacement by radius and by the norm of the transverse
parameter vector. The angular speed stays positive, so the return
after one turn is analytic in signed radius. Both divisions extend
analytically since the equilibrium is fixed after recentering and
the zero transverse vector gives a center. At norm zero, in each unit direction the first
nonzero energy row \(j\le15\) gives order \(2j\) in signed radius,
since \(h=r^2+O(r^3)\) and all perturbation directions vanish
at the origin. Analyticity, compactness of the unit sphere and Rolle's theorem
therefore allow at most thirty signed zeros near the origin.
Indeed for each unit direction the corresponding derivative stays
nonzero on a neighborhood, and finitely many neighborhoods suffice.
Each cycle intersects both halves of the section since it winds
once around the equilibrium. This proves the bound.
\end{proof}

\begin{corollary}\label{cor:fifteen-circuit}
Fifteen nested hyperbolic cycles can be realized with integer
rates on a single circuit of fifteen reversible pairs. These
fields require at least thirty arrows in the displayed placement.
\end{corollary}
\begin{proof}
Write \(ij\) for the complex \((i,j)\) and use the cyclic order
\[
 03,04,13,01,11,10,00,02,12,20,30,31,22,21,40 .
\]
Express each coefficient vector in the basis of differences
to the two neighbors. For the quartic crossing change placement to
\[
  x=16X/15-1,\qquad y=Y-2X/15-17/16 .
\]
This sends the center to concentrations \((15/16,19/16)\).
Writing \(Z_0=(P,Q)\) for the two-form cubic field, the
unperturbed velocities become \(N(15P/16,Q+P/8)\).
At both endpoints of the crossing interval all thirty coordinates
exceed \(1/2500\) and each of the 210 determinants with differences to other complexes has absolute
value above \(1/100000\) with the same sign at both ends.
These functions are affine in \(s\), so the tests hold throughout.

The strict signs persist under small perturbations and rational
approximation, giving the claimed circuit after time rescaling.
The determinants preclude a single outgoing arrow at any source.
\end{proof}

\section{A degree cutoff for polynomial potentials}
\label{sec:potential-degree-cutoff}

\begin{theorem}[Degree and root bounds]\label{thm:potential-degree-cutoff}
Suppose a real field of degree at most \(m\) has \(k\ge1\) distinct
limit cycles on an affine image of \(y^2+V(x)=0\), with \(V\)
a real polynomial of degree \(n\ge1\) having \(h\) distinct complex
roots. Then \(n\le2m-1\) and \(n-h+k\le m\).
If \(n=2m-1\), necessarily \(k=1\) and \(h=m\).
In particular a cubic field requires \(n\le5\). At degree five
there is only one possible cycle and \(h=3\).
\end{theorem}

\begin{proof}
Pull the field back by the affine map, which preserves its degree bound
and isolation. Write \(f=y^2+V(x)\). If \(f\) is reducible over
\(\mathbb C\), then \(-V\) is a polynomial square. The factors define
graphs over the \(x\)-axis. A periodic trajectory is real analytic,
so if their product vanishes along it, one factor vanishes identically
there. A graph cannot contain a Jordan curve.

Otherwise a nonconstant periodic trajectory in \(f=0\) forces
\(f\mid V'P+2yQ\) by B\'ezout, where \((P,Q)\) is the field.
Every point of the trajectory is smooth on \(f=0\). Indeed, writing
\(\dot f=Kf\) and differentiating in space gives the homogeneous
linear equation
\[
 \frac{\dd}{\dd t}\nabla f
   =\bigl(K\,\mathrm{Id}-D(P,Q)^{\mathsf T}\bigr)\nabla f
\]
along the trajectory. A singular point would thus give a whole arc
of singularities, whereas \(y=V=V'=0\) is finite. At the two
extremes of the \(x\)-projection, \(P=0\) and \(Q\ne0\), so
tangency forces \(y=0\). Hence \(V\) has at least two distinct
simple real roots. The orbit crosses \(y=0\) transversely at both
extremes.

Let \(S(x,y)=(x,-y)\) and form the determinant
\[
 W=-P(x,y)Q(x,-y)-P(x,-y)Q(x,y)
\]
of the field and its reflection. It vanishes on the oval because
both fields are tangent there. Hence \(f\mid W\).
If \(W\equiv0\), the fields are proportional by a nonvanishing
scalar near the oval. At an endpoint they point oppositely, so
reflection reverses the local trajectories up to a change of time.
Nearby initial points on the axis at the first crossing reach the
axis near the second crossing by transversality. Reflecting the
segments closes them into nearby periodic trajectories, contradicting
isolation. Thus \(W\ne0\).

Put \(A=P(x,0)\) and \(E=Q(x,0)\). For the polynomial cofactor
\(K\) of \(f\), the constant and linear terms in \(y\) give
\[
 AV'=K(x,0)V,\qquad P_y(x,0)V'+2E=K_y(x,0)V .
\]
Thus \(\gcd(V,V')\mid E\). Each oval corresponds to a separate
interval on which \(V<0\), with simple endpoints. The vertical
velocities \(E\) at its two crossings have opposite nonzero signs,
so \(E\) has at least \(k\) further zeros off \(V=0\). This proves
\(n-h+k\le m\).

The quotient \(W/f\) has degree at most \(2m-n\) and is even in
\(y\). It vanishes at each of those extra zeros on the axis because
\(W(x,0)=-2AE\). It is therefore nonconstant, giving \(n\le2m-1\).
In case of equality the quotient is affine in \(x\) alone, so
\(k=1\) and \(A\ne0\). Now \(V\mid AV'\) forces all \(h\) distinct
roots into \(A\), hence \(h\le m\). The other inequality gives
\(h\ge m\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Theorems~\ref{thm:sparse-obstruction},
\ref{thm:quartic-sharp-molecularity} and \ref{thm:quartic-count}
give the minimum and the positive count for the normalized quartics. The affine normalization in Section~2 transfers it to every
quartic with positive leading coefficient and four simple real roots.

For a polynomial of arbitrary degree, any two such periodic ovals
must have four distinct simple endpoints. Indeed, each projects to
an interval whose ends lie on \(y=0\) by the tangency argument above.
A repeated root there would be a singular point, and distinct orbits
cannot share an endpoint. Constant potentials give only horizontal
lines or the empty set. Thus the degree is at least four, and
Theorem~\ref{thm:potential-degree-cutoff} excludes all degrees above
four, including degree five with four distinct roots. In degree four
the leading coefficient must be positive for the negative set to
have two bounded components. Applying the quartic obstruction to
\(y^2/2+V(x)/2\) concludes the proof.
\end{proof}

\section{A common affine reflection bounds isolated periodic orbits}
\label{sec:common-affine-reflection}

The determinant in the proof of Theorem~\ref{thm:potential-degree-cutoff}
also controls cycles on different curves. In fact one can dispense
with any algebraicity hypothesis. An affine reflection is an affine
involution whose fixed set is a line. Each selected orbit must be
preserved individually, but the field need have no symmetry.

\begin{theorem}[Common affine reflection]
\label{thm:common-affine-reflection}
Let \(X\) be a real planar polynomial field of degree at most \(d\),
where \(d\ge1\).
For a fixed affine reflection \(S\), at most \(d-1\) distinct isolated
periodic orbits satisfy \(S(\Gamma)=\Gamma\). Every such orbit is algebraic.
The bound is attained for every \(d\ge2\) by hyperbolic ovals on one
irreducible polynomial potential curve. For \(d\ge3\), equality forces
all the selected orbits to be hyperbolic and their reduced carrier union
to have degree \(2d-2\).
\end{theorem}

\begin{proof}
Choose affine coordinates in which \(S(x,y)=(x,-y)\) and write
\(X=(P,Q)\). Each selected Jordan curve has points in both half-planes and
meets the axis in at least two points. Its tangent there is invariant under reflection.
A horizontal tangent would give a local graph \(y=h(x)=-h(x)\), so
\(Q(x,0)\) would vanish on an interval and hence on the entire axis.
Uniqueness would confine the orbit to the axis. Thus every crossing
is vertical and transverse.

The reflected field \(Y=S_*X\) is tangent to every selected orbit, so
the even polynomial
\[
 W=\det(X,Y)=-P(x,y)Q(x,-y)-P(x,-y)Q(x,y)
\]
vanishes on all of them. If \(W\equiv0\), then \(Y=\lambda X\)
near any selected orbit with \(\lambda\) smooth and nonzero.
It equals \(-1\) at a crossing, so is negative on a connected
reflection-invariant neighborhood. Follow an orbit arc between
consecutive crossings. Nearby initial points on the axis still
reach the axis near the second crossing. Their reflected arcs
traversed backwards complete the trajectories after a positive
time change. The limiting pair of arcs traces the original orbit
by uniqueness. This contradicts isolation.

Consequently every selected orbit lies on an irreducible factor of
\(W\), by analyticity. Such a factor is real up to scale and invariant
by B\'ezout, applied first to its conjugate and then to its derivative
along \(X\). It is regular along the orbit, since the gradient of
a defining polynomial \(F\) with \(XF=KF\) satisfies a homogeneous
linear differential equation there and the singular locus is finite.
The orbit is therefore an oval.

Select a finite family of \(k\) such orbits and let \(U\) be the product of their
distinct irreducible carriers, each taken once. If \(2k>d\), the crossings force
\(P(x,0)\equiv0\), hence \(y^2\mid W\). The polynomial \(U\) divides
\(W/y^2\) and its restriction to the axis is nonzero. Thus
\[
 2k\le\deg U(x,0)\le\deg U\le2d-2 .
\]
This excludes \(k\ge d\). When \(k=d-1\) and \(d\ge3\), equality
holds throughout. Thus \(W=c y^2 U\) with \(c\ne0\), each oval
crosses the axis exactly twice and all the roots of \(U(x,0)\)
are simple and real.

For this last case take tubular coordinates \((t,n)\) about a selected
oval, with \(t\) periodic and increasing along \(X\), and \(n=U\).
Indeed \(U\) is regular there, since distinct invariant irreducible
curves cannot meet on a nonstationary orbit. The field \(Z=-Y\)
also has positive \(t\)-component there by its orientation at a
crossing and continuity.
Writing subscripts for components, the difference
\[
 \frac{Z_n}{Z_t}-\frac{X_n}{X_t}
 =-\frac{\det D(t,n)}{X_t Z_t}\,W
\]
has normal derivative at \(n=0\) of constant strict sign except at
the axis crossings. Integration in \(t\) gives the difference of
the two log multipliers by the scalar variational equation. This
difference is \(-2\log\mu_X\) by reflection and time reversal, hence
\(\mu_X\ne1\). More precisely, since
\(\det D(t,U)=-X_t U_x/Q\) at a crossing \(r\), we have
\begin{equation}
 \operatorname{sgn}\log\mu_X
 =-\operatorname{sgn}\bigl(c\,U_x(r,0)Q(r,0)\bigr).
 \label{eq:reflection-stability}
\end{equation}
The construction below proves sharpness.
\end{proof}

\begin{corollary}[Polynomial potentials of arbitrary degree]
\label{cor:arbitrary-degree-potentials}
In fixed affine coordinates, a polynomial field of degree at most \(d\),
\(d\ge1\), has at most \(d-1\) limit cycles each contained in some curve
\(y^2+V(x)=0\), even allowing different real polynomials \(V\).
\end{corollary}
\begin{proof}
At the two extreme abscissae of any such orbit, \(P=0\) and \(Q\ne0\)
force \(y=0\) by tangency. The extreme points are unique. Each of the
two arcs joining them meets each intermediate vertical line, and the
equation permits only two points, with opposite ordinates. Thus every
orbit is preserved by the same reflection.
\end{proof}

\subsection{Sharpness and stability}

\begin{proposition}
For \(d\ge3\), suppose \(d-1\) limit cycles fixed by one reflection
are pairwise nonnested. In their order along the fixed line, the
stabilities alternate except possibly at one adjacent pair. Every
such pattern occurs on one irreducible polynomial potential curve.
For \(d=2\) either stability is possible for a single oval.
\end{proposition}
\begin{proof}
List the \(2d-2\) crossings in order on the axis. For \(d\ge3\)
the signs of \(U_x\) alternate, so by \eqref{eq:reflection-stability}
any consecutive crossings with the same stability label force a
zero of \(Q(x,0)\) between them. The two crossings of each oval are
consecutive because the interiors are disjoint. They account for
\(d-1\) zeros, leaving room for at most one more.

For the construction let \(p=\prod_{j=1}^{d-1}(x-j)\). Choose
\(\deg s\le d-2\) with \(s p'\equiv1\bmod p\) and put
\(\ell=(s p'-1)/p\), of degree at most \(d-3\) or zero.
Choose an affine \(a(x)\) nonzero at all \(j\). Set
\[
 \begin{gathered}
 f=y^2+p^2-\varepsilon,\qquad R=(a+y)s+p,\qquad H=(a+y)\ell+p',\\
 X=\bigl(yR,H(y^2-\varepsilon)-(a+y)p\bigr).
 \end{gathered}
\]
Its degree is at most \(d\). Since \(Rp'-pH=a+y\),
\(Q=Hf-Rpp'\) and \(Xf=2yHf\). For all sufficiently small
\(\varepsilon>0\), \(p^2-\varepsilon\) has \(2d-2\) simple real
roots, so \(f\) is absolutely irreducible. Each of the \(d-1\)
ovals is nonstationary, since \(R\) near \((j,0)\) has the sign
\(\sigma_j=\operatorname{sgn}(a(j)/p'(j))\).
Writing \(y_+>0\) for the upper ordinate and using subscripts
\(\pm\) for the two sheets, the cofactor integral is
\[
 \log\mu_j=2\sigma_j\int_{\alpha_j}^{\beta_j}
 \left(\frac{H_+}{R_+}-\frac{H_-}{R_-}\right)\dd x
 =-4\sigma_j\int_{\alpha_j}^{\beta_j}
 \frac{y_+}{R_+R_-}\dd x .
\]
Here \(\alpha_j,\beta_j\) are the endpoints of the projection.
The signs alternate because \(p'(j)\) alternates, with a single
optional break where \(a\) changes sign.
\end{proof}

The four-dimensional space of cubic fields in Section~2 has an
analogue at every even degree bound.

\begin{proposition}\label{prop:orthogonal-potential-family}
Let \(d\ge3\) and suppose \(V\) has degree \(2d-2\) with distinct real
roots \(r_i\). Write \(\pi_j\) for the monic orthogonal polynomials
for the inner product \(\sum_i u(r_i)v(r_i)\) through degree \(d-1\).
The degree-at-most-\(d\) fields preserving \(f=y^2+V\) form a
four-dimensional space. In the representation
\[
 P=yR,\qquad 2Q=Lf-RV',
\]
one has \(R=R_0+yR_1\) with \(R_0\) in the span of
\(\pi_{d-3},\pi_{d-2},\pi_{d-1}\) and \(R_1\) a multiple of
\(\pi_{d-2}\). The polynomial \(L\) is the polynomial part of
\(RV'/V\) at \(x=\infty\).
\end{proposition}
\begin{proof}
The equation on the axis gives \(V\mid P(x,0)\), so \(P=yR\)
and the cofactor is \(yL\). Then \(\deg R\le d-1,\deg L\le d-2\).
Writing \(R_j,L_j\) for the respective coefficients of \(y^j\),
the only restriction beyond
these degree bounds is \(\deg(L_j V-R_jV')\le d-j\), as \(y^2L\)
already has degree at most \(d\). Since \(V'/V=\sum_i1/(x-r_i)\),
division by \(V\) forces \(L_j\) to be the polynomial part and
\[
 \sum_i r_i^h R_j(r_i)=0 \qquad(0\le h<d+j-3).
\]
For \(j\ge2\) this includes orthogonality to \(R_j\) itself, forcing
\(R_j=0\). For \(j=0,1\) the stated spaces follow. All steps are
reversible.
\end{proof}

\subsection{Classification of cubic pairs sharing a reflection}

\begin{theorem}\label{thm:reflected-cubic}
Suppose two limit cycles of a field of degree at most three are
fixed individually by one affine reflection. They are the only
periodic orbits in the plane. They are either two ellipses, two
ovals of one quartic potential, or two nested ovals of an irreducible
curve of one of the forms
\[
             (y^2+q(x))^2=x^k,\qquad k=1,3,
\]
in affine coordinates, with \(q\) quadratic of positive leading
coefficient.
\end{theorem}
\begin{proof}
Use the coordinates and determinant of
Theorem~\ref{thm:common-affine-reflection}. Since each carrier has
degree at least two, the degree-four equality leaves only two conics
or an irreducible quartic \(f\). In the latter case \(W=cy^2f\) makes \(f\) even
in \(y\), and \(f(x,0)\) has four simple real roots.
Write \(t=y^2\) and split the field by parity as
\[
 X=X_0+yZ,\quad X_0=(yA(x,t),B(x,t)),\quad
 Z=(yL(x),M(x)+b t).
\]
Here \(L\) is affine and \(b\) constant. This uses \(P(x,0)=0\).
Since \(X_0=(X-Y)/2\) and \(yZ=(X+Y)/2\), both \(X_0\) and
\(Z\) are tangent to \(f=0\). Moreover
\(\det(X_0,Z)=c' y f\) with \(c'\ne0\). In particular \(L\ne0\),
as a nonzero vertical field of degree at most two cannot be tangent
to the irreducible quartic. In \((x,t)\) the derivation
\(L\partial_x+2(M+bt)\partial_t\) preserves the equation.

First suppose \(f=V(x)+a(x)t\), with \(a\ne0\). Tangency gives
\[
 L(aV'-Va')+2a^2M-2abV=0.
\]
Thus \(a\mid La'\) by coprimality. If \(a\) is nonconstant then
after translation and scaling the auxiliary field,
\(a=a_0x^j,\ L=x,\ j=1,2\). The identity at its lowest order
forces \(2b=-j\) since \(V(0)\ne0\). But the determinant identity
at zero requires
\(A(0,t)(M(0)+bt)=c' V(0)\), impossible. Constant \(a\) gives
a potential.

Otherwise normalize \(f=(t+q(x))^2-D(x)\).
Comparing coefficients under the auxiliary derivation gives
\(LD'=4bD\). Absolute irreducibility forces \(D\) nonsquare.
Thus \(D\) is nonconstant and \(b\ne0\). Every root of \(D\)
must be a root of \(L\), so \(D\) is a constant times a power of
one real linear factor. Its exponent is odd and \(\deg D\le4\).
An affine change of \(x\) gives \(D=x^k\) for \(k=1,3\). The four axis crossings force
\(\deg q=2\), since \(q^2-x^k\) has four distinct roots.

Parametrize the real curve by \(x=u^2,\ y^2=T(u)=u^k-q(u^2)\).
This parametrization is one-to-one, with continuous inverse. For
\(k=3\) any points with \(u=0\) are singular and avoided by the
ovals. The two ovals require two bounded positive intervals of \(T\),
so its four roots are simple and the leading coefficient of \(q\)
is positive. For \(k=3\) also \(T(0)<0\).
There is only one positive interval meeting \(u>0\). Indeed for
\(k=1\) the derivative \(1-2q_1u-4q_2u^3\) has one positive root,
where \(q=q_0+q_1x+q_2x^2\). For \(k=3\), \(T'/u\) is quadratic
and \(T(0)<0\), so two positive intervals to the right of zero
would require three positive critical points. At least one interval
meets \(u>0\) since \(T(-u)>T(u)\) for \(u<0\). The other has
both endpoints strictly negative, since for \(k=1\) we have
\(T'(0)=1\).
For each \(u\) in the wholly negative interval, \(-u\) lies in
the other interval and \(T(-u)>T(u)\). The vertical line at
\(x=u^2\) therefore crosses the other oval exactly twice, above
and below the first. The same holds at the endpoints by strictness.
This proves nesting.

In each case the real locus of \(U=0\) consists precisely of the
two selected ovals. Thus every equilibrium lies on the axis by
\(W=cy^2U\). Any further periodic orbit \(\Gamma\) would enclose an
equilibrium by index, and hence cross the axis. It misses \(U=0\)
by uniqueness. The determinant \(W\) has one strict sign on
\(\Gamma\) except at the axis crossings, which are isolated since
\(P(x,0)=0\) and \(Q\ne0\) there.

The reflected orbit \(S(\Gamma)\) is a closed trajectory of \(Y\)
and meets \(\Gamma\) at these crossings. At each intersection
\(Y\) crosses \(\Gamma\) in the same direction, even when tangent.
Indeed, take signed normal distance \(n\), positive outside
\(\Gamma\), and a coordinate \(t\) along the orbit. Then
\(\dot n=b(t)+n\,a(t,n)\) for the field \(Y\), with \(b\) of
one sign and vanishing only at axis crossings, by the determinant
sign. At a zero of \(b\) on \(\Gamma\), \(Y\) is nonzero and
tangent, so \(t\) varies strictly near that point along the
trajectory. An integrating factor for the normal equation now
gives the claimed crossing direction. A closed trajectory cannot
cross a Jordan curve repeatedly in just one direction.
\end{proof}

\begin{corollary}
Two positive limit cycles of a directed trimolecular two-species
system fixed individually by one affine reflection must be nested
and of the last type in Theorem~\ref{thm:reflected-cubic}.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:threshold} excludes the quartic potential.
The \href{https://doi.org/10.5281/zenodo.25818589}{ellipse bound
in the companion paper} excludes the pair of ellipses.
\end{proof}

\section{Molecularity for several wells}
\label{sec:chemical-many-ovals}

For a single potential curve the chemical inequalities improve the
reflection bound, and weak reversibility gives a further restriction.
Here \(m\)-molecular means that both ends of each arrow belong to
\(\Delta_m=\{(i,j)\in\mathbb Z_{\ge0}^2:i+j\le m\}\).
In a weakly reversible network every arrow belongs to a directed
cycle. We write \((X,Y)\) for concentrations and \((P,Q)\) for the
velocity in potential coordinates \((x,y)\).

\subsection{The directed bound}

\begin{theorem}\label{thm:chemical-many-ovals}
Let \(m\ge3\). On any one invertible affine image of a polynomial
potential curve \(y^2+V(x)=0\), an \(m\)-molecular two-species
mass-action field has at most \(m-2\) distinct positive limit cycles.
The reactions may be directed. The bound is attained for \(m=3,4\).
\end{theorem}

\begin{proof}
For \(m=3\) this is Theorem~\ref{thm:threshold}. For sharpness see the reversible trimolecular ellipse
of \cite[Theorem~5.2]{PlesaEtAl2026} and
Theorem~\ref{thm:quartic-sharp-molecularity}. Assume \(m\ge4\) and suppose there are
\(m-1\) such cycles, the maximum permitted by
Theorem~\ref{thm:common-affine-reflection}. By the argument of
Theorem~\ref{thm:potential-degree-cutoff} their potential curve
is irreducible. Equality in the reflection bound forces its degree
to be \(n=2m-2\). The polynomial \(V\) therefore has \(n\)
distinct real roots \(r_1<\cdots<r_n\), all endpoints of the ovals.
The leading coefficient of \(V\) is positive since all the negative
intervals must be bounded.

By Proposition~\ref{prop:orthogonal-potential-family} write
\[
 P=yR,\qquad 2Q=L(y^2+V)-RV',\qquad
 R=A(x)+yB(x),\qquad L=C(x)+yD(x),
\]
where \(B=b\pi_p,\ p=m-2\), and \(\pi_p\) is monic orthogonal for
the inner product \(\sum_i u(r_i)v(r_i)\). Also \(D\) is the polynomial
part of \(BV'/V\), so its leading term for \(b\ne0\) is
\(nb x^{p-1}\). The reflection determinant is
\[
 W=y^2(y^2+V)(AD-BC).
\]
Thus \(AD-BC\) is a nonzero constant by equality in the reflection
bound. In particular \(b\ne0\). The roots
\(\xi_1<\cdots<\xi_p\) of \(\pi_p\) are simple and lie strictly
between \(r_1,r_n\). Indeed, otherwise multiplication by the product
of the linear factors at its interior sign changes contradicts
orthogonality. At each root
\[
 D(\xi_i)= b\sum_j \frac{\pi_p(r_j)}{r_j-\xi_i}
         = b\pi_p'(\xi_i)\sum_j e_i(r_j)^2,\qquad
 e_i(x)=\frac{\pi_p(x)}{(x-\xi_i)\pi_p'(\xi_i)} .
\]
The quotients use their polynomial values at any removable singularity.
For the first equality use the polynomial part
\(\sum_j (B(x)-B(r_j))/(x-r_j)\).
For the second, \(e_i^2-e_i\) is divisible by \(\pi_p\) with
quotient of degree at most \(p-2\). Consequently \(D(\xi_i)\)
alternates in sign, so \(A(\xi_i)\) does too.

View the chemical quadrant in \((x,y)\) as a translated open cone.
Both degree-\(m\) velocity components vanish in the vertical direction:
the \(y\)-degrees of \(P,Q\) are at most two and three, respectively.
These top parts are independent since \(P_m\) has nonzero
\(x^{m-2}y^2\) coefficient and \(Q_m\) has nonzero
\(x^{m-3}y^3\) coefficient. The degree-\(m\) part of the total
concentration velocity is a nonzero linear combination of them and
has only nonpositive coefficients in the concentrations. It cannot
vanish in an interior direction of the cone. Thus neither vertical
direction lies in the open cone. Reflect \(x\) if necessary so its
interior opens to the right, and use the same notation after reflection.
The vertex abscissa \(a\) then satisfies \(a<r_1\).

Any nonvertical side is a graph \(y=u(x)\) for \(x\ge a\), with
\(u\) affine. At every \(x\in[r_1,r_n]\) we have
\(u(x)^2+V(x)>0\), since every oval lies strictly within the cone.
The missing-species inequality gives \(Q-u'P\ge0\) on a lower side
and \(Q-u'P\le0\) on an upper side. For each gap
\((\xi_i,\xi_{i+1})\), the alternating signs of \(A(\xi_i)\) force
a zero of \(R(x,u(x))\) in the gap. There
\[
 2(Q-u'P)=L(x,u(x))(u(x)^2+V(x)),\qquad
 L(x,u(x))=-\frac{AD-BC}{B(x)}.
\]
Thus the normal velocity has a strict sign determined by the gap
alone. Two finite sides are impossible since they require opposite
signs in the same gap. For \(p\ge3\) even one finite side is
impossible since consecutive gaps require opposite signs on it.

Only \(m=4\) with a vertical side remains. Reflect \(y\) if necessary
to point the vertical ray upward. Ordering the concentrations \(X,Y\)
accordingly, the inverse placement has the form
\[
 x=a+\alpha X,\qquad y=k+\gamma X+\beta Y,\qquad \alpha,\beta>0 .
\]
The coefficient of \(Y^2\) in \(\dot X\) is
\(\beta^2 B(a)/\alpha\ge0\). Since \(a<r_1\) and \(p=2\), this
forces \(b>0\). But the coefficient of \(XY^3\) in
\(\dot X+\dot Y\) is \(nb\alpha\beta^2/2>0\) by the leading
term of \(D\), contrary to the total molecularity constraint.
\end{proof}

\subsection{The cost of weak reversibility}

\begin{theorem}\label{thm:weak-reversible-simultaneous-potential}
If \(k\ge2\) distinct positive limit cycles of a weakly reversible
two-species network lie on one affine image of \(y^2+V(x)=0\), its
molecularity is at least \(2k-1\). There is no reality or simplicity
assumption on the other roots of \(V\).
If \(V\ge0\) outside the span of the \(2k\) selected endpoints,
the lower bound improves to \(2k\).
\end{theorem}
\begin{proof}
The case \(k=2\) follows from Theorem~\ref{thm:threshold}.
For \(k\ge3\) take a counterexample of minimal molecularity \(m\).
Thus \(m\le 2k-1\), and in case of equality the exterior
nonnegativity hypothesis holds.

\paragraph{Interpolation at the endpoints.}
List the \(2k\) selected endpoints in increasing
order as \(r_i\) and put \(S=\prod_i(x-r_i)\). Then
\(V'(r_i)/S'(r_i)>0\) for each \(i\). In potential coordinates
\(P(x,0)=0\) since it vanishes at all \(2k>m\) endpoints.
Hence the cofactor vanishes on \(y=0\). As in
Proposition~\ref{prop:orthogonal-potential-family} we obtain
\[
 P=yR,\qquad 2Q=y^2 L+E,\qquad E=LV-RV',\qquad
 \deg R\le m-1,\quad \deg L\le m-2,\quad \deg E\le m .
\]
Subscripts denote coefficients of powers of \(y\). Nonzero \(R_j\)
satisfies
\[
 \deg R_j+\deg E_j\ge2k-1 .
\]
Indeed the sum
\(\sum_i R_j(r_i)E_j(r_i)/S'(r_i)=
 -\sum_i R_j(r_i)^2V'(r_i)/S'(r_i)\)
is strictly negative since \(\deg R_j<2k\). It would vanish if the
degree were smaller, by taking the leading coefficient in Lagrange
interpolation at the \(2k\) endpoints. If \(R_j=0\) then \(L_j=E_j=0\) by \(\deg V>m\).
If \(R_j\ne0\), then \(L_j\) is the polynomial part of
\(R_jV'/V\), so \(\deg L_j=\deg R_j-1\) for nonconstant \(R_j\)
and \(L_j=0\) otherwise. Moreover,
\[
 2k-1-m+j\le\deg R_j\le m-1-j .
\]
Henceforth let \(j\) be the largest index with \(R_j\ne0\).
It satisfies \(1\le j\le m-k\), since for \(j=0\) reflection
reverses time and rules out isolation. In particular
\(\deg R_j\ge j\), so \(L_j\ne0\).

\paragraph{A restriction on the cone.}
For a linear functional \(\lambda\) of concentrations,
give the monomial \(X^pY^q\) weight \(\lambda(p,q)\).
If the velocity of \(\lambda\) is nonzero, its monomials of largest
weight all have negative coefficients. Indeed, within a strongly
connected component of the graph on which the weight is nonconstant,
some complex of maximal weight emits a descending arrow and hence
has strictly negative coefficient. Taking the largest such weight
over these components proves the assertion.

Consider the translated cone of chemical concentrations. A vertical
direction cannot lie in its interior. Otherwise the total concentration
velocity \(M=l P+h Q\) has \(h\ne0\) and has degree at least \(k\)
because \(M(x,0)=h Q(x,0)\) changes sign across each of the \(k\)
oval intervals. Indeed \(h\) is nonzero since the total concentration increases
along any interior direction, and the crossing signs follow from
Theorem~\ref{thm:potential-degree-cutoff} and its proof.
The leading part of \(M\) cannot vanish on that
direction by the preceding observation for total molecularity.
Thus \(\deg M=\deg_y M=j+2\), with nonzero constant
coefficient \(h L_j/2\) at \(y^{j+2}\).
It follows that \(\deg R_j=1\), forcing \(j=1,\ m=2k-1\).
Since \(k\le\deg M=3\), necessarily \(k=3\). Now the coefficient
of \(y^2\) is \(lR_1+hL_0/2\), giving \(\deg L_0\le1\)
and \(\deg R_0\le2\). But the coefficient of \(y\) is
\(lR_0+hE_1/2\) of degree at least four by interpolation,
a contradiction.

After reflecting \(x\) if necessary, all nonvertical sides open
to the right, with vertex \((a,b)\), \(a<r_1\).
At least one side ray meets \(y=0\) before \(r_1\), since the
intersection of the cone with that axis contains all the endpoints.

\paragraph{A nonvertical side meeting the axis.}
Suppose such a side exists. Reflect \(y\) if necessary so the side
is upper, with equation \(y=u(x)=s(x-v)\), \(s>0,\ a\le v<r_1\).
Along this side put
\[
 \begin{gathered}
 \phi=V+u^2,\quad R_*=R(x,u(x)),\quad
 L_*=L(x,u(x)),\quad E_*=E(x,u(x)),\\
 F=2(Q-sP)(x,u(x))=L_*\phi-R_*\phi'.
 \end{gathered}
\]
Here \(F\) has nonpositive coefficients in \(x-a\) by the
missing-species inequalities, since \(x-a\) is a positive
multiple of the concentration present on this ray. Also
\[
 F=E_*+s^2(x-v)^2L_*-2s^2(x-v)R_* .
\]
Choose a negative minimum of \(V/u^2\) on each selected interval
and a positive maximum in each intervening gap. The latter exist
because \(V\) changes sign at each endpoint. At each of these
\(2k-1\) extrema we have \(\phi>0\), since on the selected
intervals the side lies strictly above the oval. Using
\(uV'=2sV\) gives
\[
                 E_*=F V/\phi .
\]

If \(F\equiv0\), then \(E_*\) vanishes at all \(2k-1\) extrema
and at \(v\), hence identically by degree. Evaluating at the
\(r_i\) forces \(R_*=0\) by degree, hence \(L_*=0\). The entire
field vanishes on this side. No reaction from the side can produce
the absent species, by nonnegativity and the vanishing normal
coefficients. Weak reversibility excludes reactions into the side
from outside it. Delete the reactions confined to the side, whose
net field vanishes. Subtract one copy of the absent species from
both complexes of every remaining reaction. This preserves weak
reversibility and divides the field by a positive concentration
in the open quadrant. It retains all the selected limit cycles
at lower molecularity, contrary to minimality.

Otherwise \(F\) is strictly negative for \(x>a\) and nonincreasing
on \(x\ge a\), by the missing-species coefficients.
The alternating signs and \(E_*(v)=F(v)\le0\) now force exactly
\(2k-1\) simple roots of \(E_*\), all in \([v,r_{2k})\).
Thus \(m=2k-1\), so \(V\ge0\) outside the span of the endpoints.
The leading coefficient of \(E_*\) is positive since the last
extremum gives a positive value. Differentiating the factorization
into \(2k-1\) linear factors gives \(E_*'(x)>0\) on \(x\le v\).
In particular
\[
              2s^2R_*(v)=E_*'(v)-F'(v)>0.
\]
If \(a<v\), then \(F(x)>E_*(x)\) on \([a,v)\). No zero of \(R_*\)
is possible there. At a zero one would have
\(E_*=L_*V<0\), so \(L_*<0\) since \(V\ge0\) on this interval, whence \(F-E_*=L_*u^2<0\).
Thus \(R_*(a)>0\), and \(P(a,b)=bR_*(a)<0\), impossible since
the vertex velocity must belong to the rightward cone.

If \(a=v\), then \(R(a,0)>0\). A finite lower side gives the
opposite strict inequality by the same argument after reflection,
since \(R(x,y)\) becomes \(-R(x,-y)\) when \(y\) is reflected.
A vertical lower side instead gives \(P(a,y)\ge0\) for \(y<0\),
equally impossible near zero.

\paragraph{A vertical side meeting the axis.}
The only placements left have one vertical side
crossing the axis in its relative interior. Reflect \(y\) to point
the vertical ray upward, so \(b<0\). Then \(P(a,y)\) has
nonnegative coefficients in \(y-b\) and vanishes at zero, forcing
\(R(a,y)\equiv0\). Order concentrations so \(x=a+\alpha X,\ y=b+\gamma X+\beta Y\)
with \(\alpha,\beta>0\). The coefficient of the highest power
\(Y^{j+2}\) in \(\dot Y\) is \(\beta^{j+1}L_j(x)/2\).
The weight observation with \(\lambda(X,Y)=Y\) gives
\(L_j(x)<0\) for \(x>a\). Choose \(2k-1\) alternating extrema
as before, now of \(V\) itself. There \(E_j=L_jV\) alternates
in sign beginning with a positive value.
Since \(\deg E_j\le2k-1-j\), this forces \(m=2k-1,\ j=1\)
and exactly
\(2k-2\) simple roots between the extrema. Consequently
\(E_j(a)>0\). But \(E_j(a)=L_j(a)V(a)\le0\), a contradiction.
\end{proof}

\subsection{Realizing every well}

\begin{theorem}[Sharp molecularity for simple wells]
\label{thm:all-wells-sharp}
Let \(k\ge2\) and let \(V\) have degree \(2k\), positive leading
coefficient and \(2k\) distinct real roots. The minimum molecularity
of a weakly reversible two-species network realizing all \(k\) ovals
of \(y^2+V(x)=0\) as positive limit cycles in one invertible affine
placement is exactly \(2k\). The complete reversible graph suffices.
All \(k\) cycles can be made hyperbolic and attracting.
For monic \(V\) with all roots in \([-1,1]\), a single placement
and a common positive lower bound on the rates work at fixed \(k\).
For rational monic \(V\), integer rates are possible after
a common time change.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:weak-reversible-simultaneous-potential} gives
the lower bound. We construct the field for the upper bound.
Write \(n=2k\ge4\). By positive rescaling of \(y\) take \(V\)
monic. A further rescaling of \(x,y\) by factors \(r,r^k\)
with \(r>0\) brings all roots into \([-1,1]\), preserving monicity
after multiplying the equation by \(r^{2k}\).
Compress the resulting potential by
\[
 V_\tau(x)=\tau^n V(x/\tau),\qquad f=y^2+V_\tau(x),
\]
corresponding to \((x,y)\mapsto(\tau x,\tau^k y)\). We first
construct a field with strict chemical signs at the collapsed
potential \(V_0=x^n\). The compressed disks lie in
\(|x|\le\tau,\ |y|\le(2\tau)^k\) by the product formula for \(V_\tau\).

Set \(l=-1,\ u=11/10,\ d=9/10\). Choose chemical coordinates
\[
 T=1+x,\qquad
 X=(1+dl)\frac{uT-y}{u-l},\qquad
 Y=(1+du)\frac{y-lT}{u-l}.
\]
Thus \(X+Y=T+dy\), and \((0,0)\) in potential coordinates lies
in the open quadrant. We seek a polynomial \(H(x,y)\) of total
degree at most \(n-2\), affine in \(y\). Put
\[
 R=100+xH,\qquad
 L_\tau=\left[R \frac{V_\tau'}{V_\tau}\right]_+-100n,\qquad
 P=f+yR,\quad 2Q=L_\tau f-RV_\tau',
\]
with polynomial part in \(x\) at infinity. These are polynomial
fields of degree at most \(n\), since \(\deg L_\tau\le n-2\)
and the remainder in the division of \(RV_\tau'\) by \(V_\tau\)
has \(x\)-degree at most \(n-1\) and is affine in \(y\).
Their coefficients depend polynomially on \(\tau\) and the monic
coefficients of \(V\). They satisfy
\[
               \dot f=(V_\tau'+yL_\tau) f .
\]

\emph{The two chemical sides.}
At \(\tau=0\) we have \(L_0=nH-100n\). On the side \(y=sT\)
with \(s=l,u\), write \(H_s(T)=H(T-1,sT)\) and set
\(F_s(T)=2(Q-sP)(T-1,sT)\). Direct substitution gives
\[
\begin{aligned}
 F_s={}&(-100n-2s)(T-1)^n-100n(T-1)^{n-1}\\
       &+s^2\bigl((-100n-2s)T^2-200T\bigr)
          +s^2 T\bigl((n-2)T+2\bigr)H_s(T).
\end{aligned}
\]
We prescribe the constant and highest coefficients
\[
 H_l(0)=H_u(0)=100-45n,\qquad
 [T^{n-2}]H_l=h=\frac{100n-1}{n-2},\qquad [T^{n-2}]H_u=0 .
\]
This gives \(F_s(0)=-2s,\ F_s'(0)=n(100+2s-90s^2)\),
with leading coefficients \(1,-100n-2u\), respectively.
These three coefficients are strictly positive for \(l\) and
strictly negative for \(u\). We can impose these same strict signs
on every remaining coefficient. Indeed the only further condition
on the polynomial \(F_s\) is its value at \(T_*=-2/(n-2)\),
fixed by the displayed formula. First give coefficients of degrees
\(2,\ldots,n-1\) the desired sign and absolute value one. Then
increase the magnitude of the coefficient at degree two or three to
correct the value at \(T_*\), since the two increments have opposite
effects. Division by \(s^2 T((n-2)T+2)\) recovers \(H_s\) with the
prescribed data. Interpolate those two polynomials by
\[
 H(x,y)=H_l(T)+\frac{y-lT}{u-l}\frac{H_u(T)-H_l(T)}T .
\]
This is polynomial by equality of the constants. The side signs
give strict missing-species inequalities for every source on each
chemical axis since \(T\) is a positive multiple of the nonzero
concentration there.

\emph{The highest molecularity.}
The homogeneous part of \(H\) of degree \(n-2\) is
\(h x^{n-3}(ux-y)/(u-l)\). Consequently twice the top velocity
of \(X+Y\), divided by \(x^n\), has slope polynomial
\[
 B(t)=2-100nd+(2t+nd t^2)h\frac{u-t}{u-l},\qquad t=y/x .
\]
In the Bernstein basis of degree three on \([l,u]\), the four
coefficients are
\[
 \begin{aligned}
 b_0&=2-90n+h(-2+9n/10),&
 b_1&=2-90n+h(1/15-33n/50),\\
 b_2&=2-90n+h(11/15+363n/1000),&
 b_3&=2-90n .
 \end{aligned}
\]
The first equals \(11/10-h/5<0\). The second and last are negative.
For \(n\ge6\), \(h<150\) makes the third negative as well.
At \(n=4\) the third is less than \(80\), while the second and
last are at most \(-358\). Elevating to degree four makes all
coefficients strictly negative, since the affected inner coefficients
are the average of the second and third and the weighted average of
the third and fourth with weights \(3/4,1/4\). Further elevation
preserves strict negativity. These are precisely the signs of the
degree-\(n\) coefficients in chemical coordinates, since the
homogeneous linear parts of \((ux-y)/(u-l)\) and \((y-lx)/(u-l)\)
are positive multiples of \(X,Y\). This proves strict chemical
feasibility and hence realization on the complete reversible graph.
Indeed every source coefficient is in the interior of its allowable
cone. The directions to all other complexes generate the tangent
cone of the triangle at that source, since the vertices of the
triangle are available. Thus we can reserve a common small positive
rate on every arrow and still represent the residual by nonnegative
rates.

\emph{Attraction.}
At \(T=1\) the side tests give
\[
 F_s(1)=s^2\bigl(nH_s(1)-100n-2s-200\bigr).
\]
Since \(F_l(1)\ge 2+8n\) and \(F_u(1)\le-2u-67n/10\),
we obtain \(H_l(1)\ge108+200/n\) and
\(H_u(1)<100+(200+2u)/n<H_l(1)\).
Thus \(H_y(0,0)<0\) and \(H(0,0)=H_l(1)+H_y(0,0)\).
The field on each oval is \(R(y,-V_\tau'/2)\), with \(R>0\)
near the origin, hence traverses the oval clockwise. Integrating
the cofactor and applying Green's theorem to its disk \(D\) gives
\[
 \log\mu=\oint_{\partial D}^{\rm clockwise}
          \frac{L_\tau\,\mathrm dx-2\,\mathrm dy}{R}
  =\iint_D \left(\partial_y\frac{L_\tau}R
                   +2\partial_x\frac1R\right)\,\mathrm dx\,\mathrm dy .
\]
At \(\tau=0,\ x=y=0\) the integrand multiplied by \(R^2\) is
\[
 100n H_y(0,0)-2H(0,0)
 =(100n-2)H_y(0,0)-2H_l(1)<0 .
\]
The closure of our normalized set of monic polynomials is compact.
By continuity, uniformly for these polynomials and all sufficiently
small \(\tau>0\), the integrand is negative, \(R>0\) and both
concentrations are positive throughout the shrinking rectangle.
The strict coefficient signs persist, even after reserving the
fixed small rates. This gives the common placement and rate bound
and proves hyperbolic attraction for all \(k\) ovals.

For rational monic \(V\) the initial rescaling, the compression,
the construction of \(H\) and the reserved rates can all be rational.
Each residual vector is a nonnegative combination of at most two
independent integer directions, so the remaining rates can be rational.
A common rescaling of time clears all denominators.
\end{proof}

\section{How much can one-way reactions save?}
\label{sec:directed-well-cost}

For a weakly reversible network the minimum \(2k\) is independent
of the spacing of the roots. With directed reactions the spacing
matters. We first find the least molecularity when we may choose
the wells. We then fix the potential, give a test for equality in
the case of an even number of wells, and bound the cost for arbitrary
root configurations.

\subsection{The minimum over potentials}

\begin{theorem}\label{thm:directed-well-parity}
For each \(k\ge3\), minimize over the choice of a degree-\(2k\) real
potential with positive leading coefficient and \(2k\) simple real
roots, the invertible affine placement, and all directed two-species
networks realizing all \(k\) ovals as positive limit cycles.
The minimum molecularity is
\[
             k+2\quad(k=3\text{ or }k\text{ even}),\qquad
             k+3\quad(k\ge5\text{ odd}).
\]
A nonempty open set of potentials attains this minimum.
The rational examples admit integer rates and all their selected ovals are
hyperbolic. Thus the weakly reversible minimum \(2k\) for those same
curves exceeds the directed minimum by an unbounded amount.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:chemical-many-ovals} gives \(m\ge k+2\).

\paragraph{Why equality forces even parity for four or more wells.}
Suppose \(k\ge4\) and \(m=k+2\le 2k-2\). Write \(n=2k\), \(f=y^2+V(x)\), with
roots \(r_1<\dots<r_n\). In potential coordinates write the field
as
\[
 P=yR,\qquad 2Q=Lf-RV',\qquad E=LV-RV',\qquad
 \deg E\le m,\quad \deg R\le m-1.
\]
Indeed, \(P(x,0)\) vanishes at all endpoints, and the cofactor of
the irreducible invariant curve vanishes on the axis. Writing
the cofactor as \(yL\) gives \(\deg L\le m-2\), whence
\(\deg E\le m\). Division in \(x\) gives \(L=[RV'/V]_+\),
the polynomial part at infinity.

In these coordinates the quadrant is a translated cone with vertex
\((a,b)\). For a nonvertical side \(y=u(x)\), write \(s=u'\), use
a star for evaluation at \((x,u(x))\), and set
\[
 \phi=V+u^2,\qquad F=2(Q-sP)_*=L_*\phi-R_*\phi'.
\]
The missing-species constraint gives coefficients of one weak sign
in the ray parameter. Either \(F\) vanishes identically or it has
constant strict sign in the relative interior. Suppose the side
projects over \([r_1,r_n]\) in its relative interior.
Then \(u\) has no zero there and \(\phi>0\), by strict containment.
At the successive negative minima and positive maxima of \(V/u^2\),
one in each interval between consecutive roots,
\[
                    E_*=F V/\phi .
\]
If \(F\ne0\), the \(n-1\) values alternate, with first and last
opposite to the sign of \(F\). Consequently \(E_*\) has at least
\(n-2\) distinct roots between these extrema. If the side also
meets \(y=0\) on its ray, at \(x=v\) say, then \(E_*(v)=F(v)\).
Since \(v\) is outside the root interval, this gives an additional
root, contradicting \(\deg E_*\le n-2\). The same contradiction
holds if \(E_*(a)\) is zero or has the sign of \(F\).
If \(F\equiv0\), the \(n-1\) extrema force \(E_*\equiv0\).
Its endpoint values then imply \(R_*\equiv0\), and hence
\(L_*\equiv0\). The field is divisible by the side equation.

If a vertical direction is interior to the cone, neither side
need project over the entire root interval. In this case use
the following top-degree argument.
The degree-\(m\) component of the total concentration velocity
\(lP+hQ\), \(h\ne0\), vanishes vertically.
To see this, for each nonzero coefficient \(R_i=[y^i]R\) the
endpoint interpolation in Section~\ref{sec:chemical-many-ovals} gives
\[
 n-1-m+i\le\deg R_i\le m-1-i,
\]
so \(i\le2\). Hence \(\deg_y Q\le4<m\).
All top total coefficients are nonpositive, so they all vanish.
If \(R_2\ne0\), then \(\deg R_2=k-1\) and the top term
\(x^{k-2}y^4\) in \(Q\) cannot cancel. Thus \(R_2=0\).
Similarly the \(y^3\) coefficient forces \(\deg R_1\le k-1\)
and then the \(y^2\) coefficient forces \(\deg R_0\le k\).
It follows that \(P_m=Q_m=0\).
The common-reflection theorem now forces degree \(k+1\).
For that degree Proposition~\ref{prop:orthogonal-potential-family} gives
\(R=A(x)+yB(x)\), with \(B\) a nonzero multiple of the monic
orthogonal polynomial of degree \(k-1\) for unit weights at
the roots. It is nonzero because otherwise reflection reverses
time and precludes isolation.

Reflect \(y\) to point the cone upwards. The lower boundary is now
the graph of a continuous piecewise affine function \(u\) on all of
\([r_1,r_n]\). Let \(C,D\) be the coefficients of \(1,y\) in \(L\).
As in the proof of Theorem~\ref{thm:chemical-many-ovals}, \(AD-BC\) is a
nonzero constant and \(A\) alternates in sign at the consecutive
\(k-1\) simple zeros of \(B\) in \((r_1,r_n)\). In each gap
\(R(x,u(x))\) has a zero where
\[
  P=0,\qquad 2Q=-\frac{AD-BC}{B}(u^2+V).
\]
The signs alternate, contradicting \(Q\ge0\) at every such
zero, including a possible vertex. Here \(k\ge4\) ensures at
least two gaps.

Thus after possibly reflecting \(x\), every nonvertical side
opens rightward and \(a<r_1\). If both sides are nonvertical,
at least one meets the horizontal axis before \(r_1\), so the field
vanishes on that side. At the vertex \(R=L=0\), giving
\(E_*(a)=0\) for the other side. Thus the field vanishes also on
the other side. Dividing by the product of the concentrations
would give a field of degree at most \(k\) with the same \(k\)
limit cycles, contradicting the common-reflection theorem.

There is therefore one vertical ray, which we can point upward by
reflecting \(y\). If \(b\ge0\), the finite ray meets the axis.
If \(b<0\), then \(P(a,y)\) has only nonnegative coefficients in
\(y-b\) and vanishes at \(y=0\), hence \(R(a,y)\equiv0\).
Thus \(E_*(a)=L(a,b)V(a)\) has the weak sign of
\(F(a)=L(a,b)(V(a)+b^2)\) on the finite side. In either case
the finite side divides the field. Write
\[
 x=a+\alpha X,\qquad y=b+s\alpha X+\beta Y,\qquad
 \alpha,\beta>0 .
\]
Divide by \(Y\), obtaining again a field of degree \(k+1\) with
\(R=A+yB\) and \(B=\gamma\pi_{k-1}\), \(\gamma\ne0\), in the
notation above. In the original field the coefficient of \(Y^3\)
in \(\dot X(0,Y)\) is \(\beta^2 B(a)/\alpha\ge0\).
The coefficient of \(X^{k-2}Y^4\) in \(\dot X+\dot Y\) is
\(k\gamma\alpha^{k-2}\beta^2\le0\). Since all roots of
\(\pi_{k-1}\) exceed \(a\), these signs force \(k\) even.

\paragraph{A common construction.}
Take \(V\) of leading coefficient \(\lambda>0\) with roots \(r_i\) in pairs
\(j-\delta,j+\delta\), \(1\le j\le k\), for small rational
\(\delta>0\). For a polynomial \(U\) write
\[
 C_U=[UV'/V]_+,\qquad
 E_U=C_U V-UV'=-V\sum_i\frac{U(r_i)}{x-r_i}.
\]
If \(\sum_i r_i^h U(r_i)=0\) for \(0\le h<t\), then
\(\deg E_U\le n-1-t\) and its coefficient at that bound is
\(-\lambda\sum_i r_i^t U(r_i)\). Use the field
\[
 R=A+yB,\quad L=C_A+y C_B,\quad P=yR,\qquad
 2Q=y^2 L+E_A+y E_B .
\]
It has cofactor \(yL\) for \(f\). If \(R\) is nonzero on each oval
and \(J=A C_B-B C_A\) has one strict sign there, the ovals are
hyperbolic. Indeed, integrating \(L/R\) with respect to \(x\)
around an oval gives, up to orientation,
\[
 \int_{r_{2j-1}}^{r_{2j}}
   \frac{2\sqrt{-V}\,J}{(A+\sqrt{-V}B)(A-\sqrt{-V}B)}\,\mathrm dx
 \ne0 .
\]
This is the logarithmic multiplier by the cofactor equation.

In each case multiply the field after placement by \(Y\)
(by \(X\) for \(k=3\)).
This leaves the returns unchanged and kills the missing-species
constraint on the corresponding axis. On the other axis we check
the velocity of the absent species, and in highest degree the coefficients of
\(\dot X+\dot Y\). These three facet tests suffice for a directed
realization. At a source of \(\Delta_m\) the nonnegative span
of the differences to its three vertices is exactly the tangent
cone given by the active facets. The rates can be chosen rational
for rational data, and a common time change clears denominators.

\paragraph{Three wells.}
Take \(\lambda=1/100\) and
\[
 A=5250(x^2-14/3-\delta^2),\qquad
 B=-(x-2)^2+2/3+\delta^2.
\]
Then \(C_A=5250(6x+12)\), \(C_B=12-6x\),
\(J=-126000(2/3+\delta^2)\). The sums of \(A,B,xB\) over
the six roots all vanish, so the field has degree at most four.
Set
\[
 X=\frac{7x-y-1}{130},\qquad Y=\frac{41(y+1+6x)}{260},
 \qquad X+Y=x+3(y+1)/20 .
\]
The three limiting points \((j,0)\) lie strictly inside the
quadrant with \(A(j)\ne0\). At \(\delta=0\) the coefficients
in ascending order of \(150(Q+6P)(x,-1-6x)\) are
\[
     (26046606,193020625,192152640,57171785,1794).
\]
Here \(x\) on \(Y=0\) is a positive multiple of \(X\).
For the total velocity write \(H\) for the degree-four part of
\(-1000(P+3Q/20)\). Direct expansion gives the coefficients
of \(H(1+t,-6+7t)\) in ascending order as
\[
     (1806,483011,238297,23435,266343).
\]
Indeed \((1,-6),(1,7)\) are positive multiples of the two
concentration directions. Both strict coefficient tests persist
for sufficiently small rational \(\delta>0\), as do positivity
and nonvanishing of \(R\) on the ovals. Multiplication by \(X\)
therefore gives molecularity five.

\paragraph{Even \(k\).}
Use \(\lambda=1\) for all remaining examples.
Take the monic orthogonal polynomials \(\pi_j\) with unit weights
at the roots, and \(H_j=\sum_i\pi_j(r_i)^2\). Put
\[
 B=-\pi_{k-1},\qquad
 A=-M\pi_k-N\pi_{k-1}+\pi_{k-2}.
\]
The field before multiplication has degree at most \(k+1\).
From \(VJ=A E_B-B E_A\) we see by the preceding leading
coefficients that \(J=-M H_{k-1}-H_{k-2}<0\) for \(M>0\).
The polynomials through degree \(k\) extend continuously to
\(\delta=0\), since the limiting moment matrix for degrees
below \(k\) is positive definite. At that limit \(\pi_k\)
is the product of \(x-j\), and \(\pi_{k-1}\) vanishes at none
of the nodes. Otherwise its values supported on at most
\(k-1\) nodes would be orthogonal to every function on that
support. Also \(\pi_{k-1}(0)<0\) by even parity of \(k\) and
the usual interior sign-change argument.

Use \(x=X,\ y=sX+Y\), with \(s<0\) small. The leading part of
\((1-s)P+Q\) evaluated at \((x,y)=(1,z)\) equals
\[
 q_s(z)=-kz^3-(kM+1-s)z^2
       +\bigl(H_{k-1}/2-(1-s)M\bigr)z-H_{k-2}/2 .
\]
Choose rational \(M>H_{k-1}(0)/2\), using the limiting squared
norm. All coefficients of \(q_s(s+Y)\) are strictly negative
at \(s=\delta=0\), so remain so for fixed small negative rational
\(s\) and sufficiently small \(\delta\). Choose \(N\) a large
positive integer so that at the limit \(A(0)>0\) and \(A(j)\ne0\)
for every node. The same strict signs persist for small \(\delta\).
Thus \(P(0,Y)=Y(A(0)+YB(0))\) has nonnegative coefficients.
The ovals converge to \((j,0)\), hence enter the positive quadrant
and have \(R\ne0\) throughout. Multiplication by \(Y\) gives
molecularity \(k+2\).

\paragraph{Odd \(k\ge5\).}
Now let \(\pi_i\) be monic orthogonal for the positive weights
\(r_j\) at the nodes \(r_j\), and \(H_i=\sum_j r_j\pi_i(r_j)^2\).
With \(p=k-3\), set
\[
 A=x(\pi_p+c\pi_{p+1}),\qquad B=x\pi_{p+1}.
\]
Use \(X=x,\ Y=y+1\). Both \(P\) and \(y^2L\) have degree
at most \(k+1\), and \(P(0,y)=0\). The degree-\((k+2)\)
part of \(2Q\) is
\[
              -H_p X^{k+2}-H_{p+1} X^{k+1}Y .
\]
In \(VJ=A E_B-B E_A\) the terms with \(c\) cancel. The result
has degree \(n+1\), leading coefficient \(H_p\), and is divisible
by \(x\). Since \(V(0)\ne0\), we obtain \(J=H_p x\).
At the limiting nodes choose rational \(c\) avoiding the finitely
many values at which \(A(j)=0\). This is possible since \(J(j)>0\)
also at the limit by continuity. Again for small rational
\(\delta\) every oval is positive with \(R\ne0\). Multiplication
by \(Y\) gives molecularity \(k+3\).
\paragraph{Varying the potential.}
Fix one sufficiently small positive \(\delta\) in each example.
For three wells take \(A=5250(\pi_2+4\pi_1)\) and \(B=-\pi_2\)
for unit weights. These give exactly the displayed polynomials at
our six roots. Perturb all the roots, keeping their strict order.
In every case orthogonality preserves the degree bounds and the
structural zeros on the facets. The remaining strict coefficient
signs persist by continuity of the moment matrices, as do the
nonzero speeds and signs of \(J\) on the compact ovals.
Rescaling \(y\) accommodates a neighborhood of the leading
coefficient as well.
\end{proof}

\subsection{Which fixed potentials attain the even minimum?}
\label{sec:fixed-even-wells}

Fix even \(k\ge4\). By rescaling \(y\) we may take \(V\) monic.
Write \(r_1<\cdots<r_{2k}\) for its simple real roots and
\(I=\{x:V(x)\le0\}\) for the union of the well intervals. Use
the monic orthogonal polynomials \(\pi_j\) with unit weights at
the roots and their squared norms \(H_j\) as above. Put
\[
       \rho(u)=\max_{x\in I}\frac{\sqrt{-V(x)}}{x-u}
       \qquad(u<r_1).
\]
This is the least downward slope magnitude of a line through
\((u,0)\) passing weakly below all the ovals.

\begin{theorem}\label{thm:fixed-even-wells}
The minimum directed molecularity for all \(k\) ovals of this
fixed potential in one affine placement is \(k+2\) if and only if,
possibly after reflecting \(x\), there exist \(u<r_1\) and
\(t,w\in\mathbb R\) such that
\[
 \begin{gathered}
   A_*=-\pi_k+t\pi_{k-1}+w\pi_{k-2},\qquad A_*(u)>0,\\
   A_*(x)\ne0\quad(x\in I),\qquad
   w H_{k-2}>2k\rho(u)^2 .
 \end{gathered}
\]
Whenever the test succeeds, all \(k\) cycles can be made hyperbolic.
\end{theorem}

\begin{proof}
Suppose the minimum is attained at \(k+2\). Use the necessary
placement from Theorem~\ref{thm:directed-well-parity} and divide
by \(Y\). The resulting field has \(R=A+yB\). The sign of the
highest total coefficient used in the parity test permits a
positive change of time to normalize \(B=-\pi_{k-1}\). Write
\[
  A=-M\pi_k+T\pi_{k-1}+W\pi_{k-2}.
\]
At \(x=a<r_1\) we have \(B(a)>0\). Thus the vertex ordinate
\(b\) is nonnegative, since for \(b<0\) the original velocity
of the absent species on the vertical side would vanish identically,
as in the parity proof. The other ray must pass strictly below all
the ovals. Write the placement and two constants as
\[
 x=a+\alpha X,\qquad y=b-h\alpha X+\beta Y,\qquad
 d=h+\beta/\alpha,\qquad u=a+b/h .
\]
Here \(h>0,\ u<r_1\) and \(h>\rho(u)\). On \(X=0\) the
original first component is
\(Y(b+\beta Y)(A(a)+(b+\beta Y)B(a))/\alpha\).
Its lowest possible coefficient, of \(Y\) if \(b>0\) and of
\(Y^2\) otherwise, gives \(A(a)/B(a)\ge-b\).

Before multiplication by \(Y\), the total velocity is
\((Q+dP)/\beta\). Evaluate the homogeneous part of degree \(k+1\)
of \(Q+dP\) at \((1,Z-h)\). Its coefficients must be
nonpositive since substitution of \((\alpha X,\beta Y-h\alpha X)\)
and multiplication by \(Y/\beta\) only rescales and shifts their
indices. By the moment formulas above this polynomial is
\[
 -k(Z-h)^3-(kM+d)(Z-h)^2+
 (H_{k-1}/2-dM)(Z-h)-W H_{k-2}/2 .
\]
Put \(H=H_{k-1}\). The quadratic and linear coefficients give
\[
 d\ge k(3h-M),\qquad
 -3kh^2+2khM+H/2+d(2h-M)\le0 .
\]
For \(M\le2h\) the left side of the latter inequality is at
least \(k(M^2-3Mh+3h^2)+H/2>0\). Hence \(M>2h\) and
\[
 d\ge 2kh+\frac{kh^2+H/2}{M-2h}.
\]
The constant coefficient now gives
\[
 \frac{W H_{k-2}}2
 \ge h(M-h)(d-kh)-hH/2
 \ge kMh^2+\frac{h^2(kh^2+H/2)}{M-2h}>kMh^2 .
\]

For \(x\le r_1\) the derivative of \(A/B\) is at least \(M\).
Indeed, the three-term recurrence gives
\[
 \frac{A}{B}=M(x-\xi)-T-
 (W+M H_{k-1}/H_{k-2})\frac{\pi_{k-2}}{\pi_{k-1}}
\]
for some real \(\xi\). The quotient on the right has simple poles
strictly between the extreme nodes and positive residues by
interlacing. For completeness, expanding \(x\pi_j\) in the monic
orthogonal basis leaves only indices \(j+1,j,j-1\) by symmetry
of multiplication by \(x\), with last coefficient \(H_j/H_{j-1}>0\).
Evaluation at the zeros of \(\pi_j\) gives interlacing by induction,
and orthogonality forces \(j\) sign changes in the open node span
by testing against the product of the sign-change factors.
Consequently \(A(u)/B(u)\ge-b+Mb/h\ge0\). Increasing \(u\)
slightly if needed gives strict positivity while retaining
\(\rho(u)<h\) by continuity. The speed factor \(A+yB\) never
vanishes on an oval and has constant sign there, so \(A\)
is nonzero throughout \(I\) by averaging the two sheet values.
Taking \(A_*=A/M\) proves necessity.

Conversely choose \(h>\rho(u)\) with \(kh^2<w H_{k-2}/2\)
and then choose \(d>2kh\) so close to \(2kh\) that
\(h(d-kh)<w H_{k-2}/2\). Take
\[
 x=u+X,\qquad y=-hX+(d-h)Y,\qquad A=M A_*,\qquad B=-\pi_{k-1}.
\]
Since \(d>h\), the placement preserves orientation and the ovals
are strictly positive. In the displayed top polynomial
the cubic coefficient is \(-k\). Dividing the remaining coefficients,
in descending order, by \(M\) and letting \(M\to+\infty\) gives
\[
 -k,\qquad 2kh-d,\qquad h(d-kh)-wH_{k-2}/2 ,
\]
all strictly negative. Also \(A(u),B(u)>0\). Thus multiplication
by \(Y\) gives all three directed facet tests for large \(M\).
On the compact ovals \(M A_*\) dominates \(yB\), and
\(J=-M(H_{k-1}+wH_{k-2})<0\), so the return integral proves
hyperbolicity.
\end{proof}

\begin{corollary}\label{cor:fixed-even-obstruction}
For every even \(k\ge4\) there is a nonempty open set of
degree-\(2k\) simple-real-root potentials for which the directed
minimum is at least \(k+3\).
\end{corollary}

\begin{proof}
Shrink the gaps instead of the wells. Take \(k+1\) distinct nodes
\(z_0<\cdots<z_k\) and let the two extreme roots tend to \(z_0,z_k\),
while \(r_{2i},r_{2i+1}\) both tend to \(z_i\) for \(1\le i<k\).
For \(k=4\) use the nodes \(-2,-1,0,1,2\).
If successful potentials approached these limits, pass to a
subsequence of fixed reflection choice, reflecting and relabelling
the limiting nodes if necessary. Normalize the test polynomials
\(A_*\) by positive scalars to coefficient norm one and pass to a
nonzero limit \(A_0\) of degree at most \(k\).

At the ordered roots each polynomial has at least \(k-2\) sign
changes by orthogonality through degree \(k-3\). All occur across
gaps since the polynomials are nonzero on the wells. Fixing the
sign pattern along a subsequence shows that \(A_0\) vanishes
at at least \(k-2\) internal nodes. The limiting orthogonality
relations have unit weights at the two ends and weight two at
each internal node. Thus at most three nodes support nonzero
values. For \(k\ge6\) the moments of orders zero through two
force even those values to vanish by interpolation. This gives
\(k+1\) zeros, a contradiction.

For \(k=4\) the two available moments force exactly three nonzero
values, with alternating signs, at the two ends and one internal
node. The first well has positive sign by the derivative argument
in Theorem~\ref{thm:fixed-even-wells}, applied to the test polynomial
with \(M=1\). Hence the signs at the three nodes are \(+,-,+\).
The internal node cannot be \(-1\) or \(1\), since each lies in
the limit of an end well. Thus \(A_0\) vanishes at \(\pm1\).
The two moments give \(A_0(-2)=A_0(2)=-A_0(0)>0\).
Factoring out \(x^2-1\) gives
\[
              A_0=-M_0(x^2-1)(x^2-6),\qquad M_0>0 .
\]
The original test polynomials with leading coefficient \(-1\)
therefore converge to \(A_0/M_0\). Their coefficients are bounded,
so \(A_*(u)>0\) bounds \(u\) from below. Passing to a limit gives
\(-\sqrt6\le\lim u\le-2\). Moreover
\[
        w H_2=\sum_i r_i^2 A_*(r_i)\longrightarrow48 .
\]
The slope test then gives \(\limsup\rho(u)^2\le6\).
But at \(x=-9/5\) in the first well the limiting ratio is at least
\[
       \frac{\sqrt{4-x^2}\,|x(x^2-1)|}{x+\sqrt6}>3 .
\]
This contradiction excludes a whole neighborhood of the
limiting roots in the strictly ordered root domain.
\end{proof}

\subsection{A uniform saving for every prescribed potential}
\label{sec:universal-directed-wells}

\begin{theorem}\label{thm:universal-directed-wells}
For every \(k\ge4\) and every real degree-\(2k\) potential with
positive leading coefficient and \(2k\) distinct real roots, the
minimum directed molecularity for all its ovals satisfies
\[
           m_{\min}(V)\le 2k-\left\lfloor\frac{k-1}{3}\right\rfloor .
\]
There is a realization within this bound with all \(k\) cycles
hyperbolic. In particular every four-well potential costs either
six or seven, as decided by Theorem~\ref{thm:fixed-even-wells}.
Both costs occur on nonempty open sets.
\end{theorem}

\begin{proof}
Normalize \(V\) to be monic and translate all roots \(r_i\) to
positive values. Use the weighted inner product
\[
 \langle U,W\rangle=\sum_i r_i U(r_i)W(r_i)
\]
with monic orthogonal polynomials \(\pi_j\) and squared norms \(H_j\).
Let \(n=2k,\ t=\lfloor(k-1)/3\rfloor,\ m=n-t\).
We first construct a polynomial in the space
\[
 \mathcal U=\{U:\deg U\le m-3,\quad
      \langle U,v\rangle=0\text{ for }\deg v<t\}
\]
that has no zeros on the union \(I\) of the closed wells.

\paragraph{Placing sign changes in gaps.}
Let \(I_j=[r_{2j-1},r_{2j}]\) and prescribe signs
\(\sigma_j=(-1)^{j-1}\). For every nonzero \(v\) of degree
less than \(t\), we construct a polynomial \(D\) of degree at
most \(m-3\) with
\[
  \sigma_j D\ge0\quad\text{on }I_j,\qquad
  \langle D,v\rangle<0 .
\]
Call an endpoint of \(I_j\) bad if \(\sigma_j v>0\) there.
At each bad exterior endpoint \(r_1\) or \(r_n\) put a simple
zero of \(D\). In each gap \([r_{2j},r_{2j+1}]\) put a simple
zero at the bad endpoint if there is just one, or at either
endpoint if neither is bad. If both are bad, put a simple zero
at one and a double zero at the other. Take \(D\) to be the
product of the indicated factors with sign chosen on the first
well. Every gap contributes an odd number of factors, giving
the prescribed weak signs on all wells.

There are at most \(t-1\) gaps with two bad endpoints, since each
contains a sign change of \(v\). In the other gaps at least
\(k-t\) endpoints in total are left untouched. Since \(k-t>t-1\),
some untouched endpoint has \(v\ne0\), giving strict negativity
of the inner product. The degree is at most
\[
         k-1+2(t-1)+2=k+2t-1 .
\]
This suffices if \(k\ge3t+2\). If \(k=3t+1\), we need to save
one factor. This is automatic unless there are \(t-1\) gaps with
two bad endpoints. In that case all zeros of \(v\) have been
accounted for by simple roots in those gaps. The two exterior
signed values \(\sigma_1 v(r_1),\sigma_k v(r_n)\) have opposite
signs because \(k-1+t-1\) is odd. At most one exterior factor
is needed, so again \(\deg D\le m-3\).

Normalize the finitely many possible products \(D\) to have
leading coefficient \(1\) or \(-1\). The functionals
\(v\mapsto\langle D,v\rangle\) positively span the dual of the
polynomials of degree less than \(t\), since a separating
hyperplane would contradict the strict negativity just proved.
Start with a polynomial of degree \(k-1\) having one simple zero
strictly inside each gap and the prescribed strict signs on the
wells. Add a nonnegative combination of the products \(D\) to
cancel its moments through order \(t-1\). This gives \(U\in\mathcal U\)
with all the prescribed signs strict.

\paragraph{Ensuring hyperbolicity.}
Use \(A=MxU,\ B=x\pi_{t+1}\) in the construction of
Theorem~\ref{thm:directed-well-parity}. Put
\[
 J_U=(xU)C_B-B C_{xU}.
\]
For \(U=\pi_t\) one has \(J_U=H_t x\). Indeed,
\(VJ_U=(x\pi_t)E_B-B E_{x\pi_t}\) has degree \(n+1\)
and leading coefficient \(H_t\) by the moment formulas. Also
\(x\mid J_U\). Adding a multiple of \(\pi_{t+1}\) leaves this
identity unchanged.

For each closed well \(I_j\), some combination
\(\pi_t+c\pi_{t+1}\) is nonzero throughout \(I_j\).
The map to the real projective line given by
\([\pi_t:\pi_{t+1}]\) is defined by interlacing. It is injective
on the well, since otherwise a nontrivial combination \(D\) would
have two distinct zeros \(\alpha,\beta\) there. Testing \(D\)
against \(D/((x-\alpha)(x-\beta))\) contradicts orthogonality
through degree \(t-1\), as no root \(r_i\) lies strictly between
\(\alpha,\beta\). The image of the closed interval is therefore
a proper closed arc, which misses some \([-c:1]\).

On either convex open subset of \(\mathcal U\) defined by a
fixed strict sign on \(I_j\), the function
\[
 U\longmapsto
 \int_{I_j}\frac{2\sqrt{-V(x)}\,J_U(x)}{x^2U(x)^2}\,\mathrm dx
\]
is real analytic by locally uniform expansion of the denominator.
It does not vanish identically, by using the preceding combination
or its negative. Its nonzero set is therefore open and dense
in that subset. We can perturb the constructed \(U\) within
\(\mathcal U\) to make all \(k\) integrals nonzero, keeping all
the well signs strict. Now \(A\)
dominates \(yB\) on the ovals for large \(M\), and the displayed
integrals are the limits, up to orientation, of \(M\) times the
logarithmic multipliers by the return formula. Thus all selected
ovals are hyperbolic for sufficiently large \(M\).

\paragraph{The chemical facets.}
Having fixed \(M\), replace \(B\) by
\[
               x(\pi_{t+1}-\varepsilon\pi_{m-4})
\]
with \(\varepsilon>0\) small. Here \(m-4>t+1\), and the strict
speed and multiplier tests persist by continuity. The moment
formulas give \(\deg E_A\le m-1,\ \deg E_B\le m-2\). Since
\(\deg A\le m-2,\ \deg B=m-3\), both components of the field
have degree at most \(m-1\). The top homogeneous part of \(2Q\)
has the form
\[
       x^{m-4}(-n\varepsilon y^3+a_2xy^2+a_1x^2y+a_0x^3)
\]
for real \(a_i\), the cubic term in \(y\) coming from \(y^3 C_B\).
Use \(X=x,\ Y=(y+c_0)/s-x\) with \(s>0\) large. Then
\(\dot X+\dot Y=Q/s\). Substituting \(y=s(X+Y)-c_0\) makes
all four coefficients of the cubic factor in the top homogeneous
part strictly negative, since after division by \(s^3\) that
factor tends to \(-n\varepsilon(X+Y)^3\). Choose \(c_0\)
large enough for strict positivity on all ovals. Multiplying
by \(Y\) preserves the top signs and gives the two missing-species
tests since \(P(0,y)=0\) and the multiplied field vanishes on
\(Y=0\). This gives molecularity at most \(m\). The four-well
assertion follows by combining this bound with
Theorem~\ref{thm:directed-well-parity} and
Corollary~\ref{cor:fixed-even-obstruction}.
\end{proof}

\subsection{A lower bound for geometrically spaced roots}
\label{sec:geometric-wells}

The signs of the speeds at the two ends of each well constrain two
different lists of moments. For widely separated roots these lists
together give a stronger obstruction than counting the wells.

\begin{theorem}\label{thm:geometric-wells}
Let \(n=2k\), \(k\ge3\), and take
\[
 V(x)=\lambda S(x),\qquad S(x)=\prod_{i=1}^n(x-r_i),\qquad
 r_i=M^i,\quad \lambda>0,\quad M>2^n+2n^2.
\]
If all \(k\) ovals of \(y^2+V(x)=0\) are limit cycles of a polynomial
field, its degree is at least \(\lceil(4k-1)/3\rceil\).
If they are positive limit cycles in one invertible affine placement
of a directed two-species mass-action system, its molecularity is at
least \(\lceil(4k+1)/3\rceil\). Both conclusions persist under small
perturbations of all the roots.
\end{theorem}

\begin{proof}
Write \(m\) for the degree bound in the first case and the
molecularity in the second. Theorem~\ref{thm:common-affine-reflection} gives \(m\ge k+1\). We may suppose \(m\le n-2\).

\paragraph{Two moment conditions.}
In potential coordinates we use the field itself or, in one chemical
case below, its quotient by a linear factor positive on all the
ovals. Denote the field so obtained by \((P,Q)\). As in
Theorem~\ref{thm:directed-well-parity},
\[
 P=yR,\qquad 2Q=y^2 L+E,\qquad E=LV-RV',\qquad
 \deg R\le m-1,\quad \deg E\le m.
\]
We claim that in the chemical case we can arrange
\(\deg E(x,0)\le m-1\).

Indeed, first suppose a vertical direction lies in the interior
of the cone of concentrations. For \(R_j=[y^j]R\ne0\) the endpoint
interpolation inequality in Section~\ref{sec:chemical-many-ovals} gives
\(n-1-m+j\le\deg R_j\le m-1-j\). Thus \(j\le m-k\), and
\(\deg_y P,\deg_y Q\le m-k+2<m\), since \(L\) is the polynomial
part of \(RV'/V\) in \(x\). The degree-\(m\) homogeneous part of
the total concentration velocity \(lP+hQ\) therefore vanishes
vertically. Its coefficients in concentrations are nonpositive,
so vanishing in an interior direction makes it identically zero.
Here \(h\ne0\) because the total concentration increases along the
interior vertical ray. Setting \(y=0\) proves the claim.

Otherwise reflect \(x\) temporarily so the nonvertical sides open
rightward. The side argument using the extrema of \(V/u^2\) in
the proof of Theorem~\ref{thm:directed-well-parity} uses only
\(m\le n-2\) up to the conclusion that one side divides the field.
Indeed, a finite side meeting the axis forces the extra root of
\(E_*\) there. If only the vertical ray meets the axis, the
missing-species constraint forces \(R(a,y)=0\) at the vertex
abscissa \(a\), giving the extra root or sign change at the
vertex on the finite side. In either case the field vanishes on
the finite side. Divide by the corresponding concentration and
return to the original coordinates. The degree is now at most
\(m-1\), proving the claim in this case too.

Put \(A(x)=R(x,0)\), \(v_i=A(r_i)\), and let
\[
 b=n-m,\qquad t=\begin{cases}
 b-1&\text{for an unrestricted field},\\
 b&\text{for a chemical field}.
 \end{cases}
\]
On an oval \((P,Q)=R(x,y)\cdot(y,-V'(x)/2)\). Thus \(v_i\ne0\)
and \(v_{2j-1},v_{2j}\) have the same sign. The two moment
conditions are
\[
 \sum_i\frac{v_i r_i^h}{S'(r_i)}=0\quad(0\le h<b),
 \qquad
 \sum_i v_i r_i^h=0\quad(0\le h<t).
\]
The first follows by interpolating \(x^h A\), of degree at most
\(n-2\). For the second expand
\(E(x,0)/V(x)=-\sum_i v_i/(x-r_i)\) at infinity.

\paragraph{Signs of the maximal minors.}
Use the displayed row order for the \((b+t)\)-by-\(n\) moment
matrix. In a minor with columns in increasing order multiply each
selected column \(i\) by \(S'(r_i)\). In the Laplace expansion
along the first \(b\) rows choose their columns \(B\), leaving
\(T\) for the last \(t\) rows. Up to the permutation sign the
summand is
\[
 \prod_{\substack{i<j\\i,j\in B}}(r_j-r_i)
 \prod_{\substack{i<j\\i,j\in T}}(r_j-r_i)
 \prod_{i\in T}S'(r_i).
\]
The degree in \(M\) of \(S'(r_i)\) is
\(D_i=n(n+1)/2+i(i-3)/2\).
For adjacent selected columns \(i<j\) assigned to \(T,B\),
respectively, let \(p,q\) count earlier columns in \(T,B\).
Moving \(i\) to \(B\) and \(j\) to \(T\) increases the exponent
of the leading power by
\[
 D_j-D_i-(q-p)(j-i)\ge0,
 \qquad D_{i+1}-D_i=i-1\ge p+q.
\]
Equality requires \(j=i+1\), \(p=0\) and \(q=i-1\). Then both
the permutation sign and the sign of the derivative factor flip,
leaving the sign of the summand unchanged. Sorting by these swaps
shows that the initial \(b\) columns maximize the exponent and
that all maximizing summands have the same sign.

For the stated finite \(M\), after removing its leading power each
summand has absolute value between \(1-2n^2/M\) and \(1\), by
factoring out the larger power in each of fewer than \(2n^2\)
differences. The smaller exponents together contribute at most
\(2^n/M\) times the maximal power. Undoing the column scalings,
the original minor is therefore nonzero and its sign is
\(\prod_{i\in B_0}\operatorname{sgn}S'(r_i)\), where \(B_0\)
consists of its first \(b\) columns.

\paragraph{Counting pairs.}
Choose a nonzero kernel vector of smallest support among vectors
whose nonzero entries have the signs of \(v\). On that support
the kernel is one-dimensional, since otherwise one could move
along an independent vector until the first entry vanished.
Every maximal minor is nonzero, so there are exactly \(b+t+1\)
selected columns, and the entries are proportional to the
alternately signed minors obtained by deleting one column.
Deleting any of the last \(t+1\) columns leaves the same first
\(b\). Thus the last \(t+1\) entries alternate in sign.
They must occupy distinct endpoint pairs. At most one of these
pairs meets the preceding \(b\) selected columns. Consequently
\[
                    n\ge b+2(t+1)-1.
\]
Substituting \(b,t\) gives the two asserted bounds. The finitely
many strict signs of minors persist when the roots are perturbed.
\end{proof}

Compared with Theorem~\ref{thm:directed-well-parity}, the extra
cost of prescribing the potential is unbounded. In particular
the minimum over potentials fails to be universal for every
even \(k\ge6\) and every odd \(k\ge9\).

\section{Which quintic ovals admit multiplier one?}
\label{sec:quintic-multiplier-transition}

We now drop all chemical restrictions. At the cubic degree cutoff
of Theorem~\ref{thm:potential-degree-cutoff}, a quintic potential
must have two simple endpoints and a triple root outside their
interval. By reflection, translation and scaling, the triple root
can be placed at zero and the nearer endpoint at one. Thus write
\[
 q=(x-1)(x-r),\qquad V=x^3q,\qquad
 T=V'/x^2=5x^2-4(1+r)x+3r,\qquad r>1 .
\]
Let \(\Gamma\) be the oval of \(y^2+V=0\) over \([1,r]\).
Define \(\alpha\) as the unique root greater than one of
\[
 p(r)=16r^4-48r^3+37r^2-48r+16 .
\]
Indeed \(p(r)/r^2=16(r+1/r)^2-48(r+1/r)+5\), and
\(12/5<\alpha<8/3\).

\begin{theorem}[Quintic multiplier transition]
\label{thm:quintic-multiplier-transition}
The set of transverse multipliers of \(\Gamma\) as a limit cycle
of real polynomial fields of degree at most three is
\[
 \begin{cases}
 (0,\infty)\setminus\{1\},&1<r\le\alpha,\\
 (0,\infty),&r>\alpha .
 \end{cases}
\]
\end{theorem}

The proof has two distinct sign arguments. Near the limiting
parameter for periodicity the orbit spends most of its time near
the minima of a rational function. Moving these minima gives the
existence part of the theorem and explains the polynomial \(p\).
For the converse we sign every coefficient in a power series for
the log multiplier. A separate isolation argument is needed when
that series sums to zero.

\subsection{The complete cubic family}

If the oval is periodic, tangency gives
\(Px^2T+2yQ=K(y^2+V)\), with \(\deg K\le2\). At \(y=0\)
we obtain \(P(x,0)=dxq\) and \(K(x,0)=dT\), since \(T\)
does not vanish at \(0,1,r\). Write \(C=[y^2]P\) and
\(k=[y^2]K\). The equation
\[
 CV'+2Q_y(x,0)=dT+kV
\]
forces \(k=0\), since the coefficient of \(x^3\) in the remainder
of \(V\) modulo \(V'\) is \(-(4r^2-2r+4)/25\). Hence \(C=0\).
The terms of degrees three and four in \(y\) then give
\([y^3]P=[y^3]Q=0\) and \(K_y(x,0)=2[y^2]Q\). Thus
\begin{equation}\label{eq:quintic-normal}
 \begin{aligned}
 P&=dxq+By,& Q&=-x^2J/2+dTy/2+Hy^2,\\
 K&=dT+2Hy,& J&=BT-2Hxq ,
 \end{aligned}
\end{equation}
where \(\deg B\le2\) and \(H,J\) are affine.

The horizontal velocities on the two open sheets are nonzero and
opposite, and \(J=BT\ne0\) at either endpoint. Thus \(B\) has strict
constant sign on \([1,r]\). Reflecting \(y\) if needed and rescaling
time positively, take \(B(1)=1\) and write \(B(r)=z>0\).
The endpoint values determine \(J\). Then \(B(0)=J(0)/T(0)\)
determines \(B\), giving
\[
 \begin{aligned}
 J&=(1+rz)x-r(1+z),\\
 B&=1+\frac{z-1}{r-1}(x-1)
 -\frac{(r-4)z+4r-1}{3r(r-1)}q .
 \end{aligned}
\]
Conversely \(2H=(BT-J)/(xq)\) is polynomial for every \(z>0\).
With \(\xi=(x-1)/(r-x)\),
\[
 B=\frac{1+c\xi/(3r)+z\xi^2}{(1+\xi)^2},\qquad
 c=4r^2-2r+1+(r^2-2r+4)z ,
\]
so \(B>0\). Comparing \(B\sqrt{-V}\) with \(|dxq|\) shows that the
oval is periodic precisely when
\[
 d^2<m(z)=\min_{1<x<r}D(x),\qquad D=\frac{xB^2}{-q}.
\]
The minimum is positive and depends continuously on \(z>0\)
by uniform divergence at the endpoints on compact \(z\)-intervals.
Subtracting the time derivative of a primitive of \(2H/B\) from
\(K\) leaves \(dJ/B\). Pairing the travel times on the two sheets
gives
\begin{equation}\label{eq:quintic-log}
 \log\mu=2d\int_1^r
 \frac{J(x)\,\dd x}{\sqrt{x}(-q)^{3/2}(D(x)-d^2)}.
\end{equation}
The integral is continuous in the periodic range, with at worst
inverse square-root singularities at the endpoints.

\subsection{Isolation at a zero of the log multiplier}
\label{sec:exceptional-quintic-isolation}

We give the argument in a form that also applies to the higher
degrees below. The extra polynomial \(W\) is one in the cubic case.

\begin{lemma}\label{thm:exceptional-quintic-isolation}
Let \(W\) be a polynomial positive on \([1,r]\), and set
\[
 R=xqW,\qquad S=x^2W,\qquad V=RS,\qquad T=V'/S .
\]
Take polynomials \(B,H\) with \(B>0\) on \([1,r]\),
\(n=\deg B\ge1\) and \(J=BT-2HR\) affine.
Suppose \(\gcd(2n+1,n+1+\deg W)=1\). If the oval of \(y^2+V=0\)
over \([1,r]\) is periodic for
\[
 P=dR+By,\qquad Q=-SJ/2+dTy/2+Hy^2 ,
\]
it is isolated precisely when \(d\ne0\).
\end{lemma}

\begin{proof}
At \(d=0\) reflection reverses the field, giving a period annulus
by the two transverse crossings. Suppose \(d\ne0\).
Set \(g=d\sqrt{-q/x}/B\). The opposite sheet velocities give
\(|g|<1\). Put \(v=\operatorname{arctanh}(y/\sqrt{-V})\) in the open disk
bounded by the oval. The cofactor of \(y^2+V\) is \(dT+2Hy\).
Differentiation and division of the field by \(B\sqrt{-V}>0\)
give
\[
 x'=\tanh v-g(x),\qquad v'=-\phi(x),\qquad
 \phi(x)=-\frac{J(x)}{2B(x)R(x)}.
\]
At both endpoints \(J=BT\), with negative sign at
\(1\) and positive at \(r\). Hence \(J\) has a unique simple zero
\(x_*\in(1,r)\). The only interior equilibrium is
\((x_*,v_*)\), where \(\tanh v_*=g(x_*)\). Its determinant is
\(\phi'(x_*)\operatorname{sech}^2v_*>0\).

\paragraph{A center would require an even function.}
Let \(\Phi(x)=\int_{x_*}^x\phi(\xi)\,\mathrm d\xi\). Near \(x_*\)
the coordinate
\[
 t=\operatorname{sgn}(x-x_*)\sqrt{2\Phi(x)}
\]
is analytic with derivative \(\sqrt{\phi'(x_*)}>0\) at \(x_*\).
Dividing the field by \(\mathrm dt/\mathrm dx\) gives
\[
 t'=\tanh v-h(t),\qquad v'=-t,\qquad h(t)=g(x(t)).
\]
Write \(h(t)=h_e(t^2/2)+h_o(t)\), with \(h_e\) analytic and
\(h_o\) odd. If \(h_o\) is nonzero as a germ, it has a strict
sign for all sufficiently small \(t>0\).

On a small periodic orbit surrounding the equilibrium, the crossings
of \(t=0\) above and below \(v_*\) have opposite directions, each
fixed along its half-line. The Jordan curve therefore crosses each
half-line exactly once. On \(t>0\) and \(t<0\), respectively,
\(w=t^2/2\) is a graph \(w_+(v)\) or \(w_-(v)\) over the same
interval. Both graphs vanish at both ends and satisfy
\[
 \frac{\mathrm dw_\pm}{\mathrm dv}
 =h_e(w_\pm)\pm h_o(\sqrt{2w_\pm})-\tanh v.
\]
Their difference solves a linear equation with bounded coefficient
given by the divided difference of \(h_e\). Its forcing term
\(h_o(\sqrt{2w_+})+h_o(\sqrt{2w_-})\) has strict constant sign
in the open interval. A positive integrating factor precludes
zero difference at both ends. Thus a center requires \(h_o=0\).

\paragraph{The rational obstruction.}
Suppose \(h\) is even. Consider the rational functions
\[
 U=g^2=\frac{-d^2q}{xB^2},\qquad
 Y=\frac{\phi U}{\mathrm dU/\mathrm dx}.
\]
As germs in \(t\), both are even. For \(Y\) this follows from
\(Y=tU/(\mathrm dU/\mathrm dt)\), since \(\mathrm d\Phi=t\,\mathrm dt\).
The claim concerns meromorphic germs and allows a pole at zero.
Consequently \(\mathbb C(U,Y)\) is a proper subfield of
\(\mathbb C(x)\), since \(x(t)\) has nonzero first derivative.

But \(U\) has degree \(2n+1\), since \(B(1)B(r)\ne0\), and
\[
 Y=-\frac{J}{2W D_*},\qquad
 D_*=xq'B-qB-2xqB'.
\]
Here \(D_*\) has degree \(n+2\) with leading coefficient
\((1-2n)\operatorname{lc}(B)\). Since \(U'(x_*)=0\) by evenness,
\(D_*(x_*)=0\). Cancelling \(J\) leaves \(\deg Y=n+1+\deg W\).
The index of the subfield must divide both degrees. Indeed a
nonconstant rational function \(N/M\) in lowest terms generates
a subfield of index \(\max(\deg N,\deg M)\), by irreducibility of
\(N(X)-uM(X)\) over \(\mathbb C(u)\) from coprimality and linearity
in \(u\). Coprimality of the two indices thus excludes a center.

\paragraph{From the equilibrium to the oval.}
The equilibrium is a sink or a source for nonzero trace. At zero
trace its linearization is a rotation in suitable linear coordinates.
The local return map on a ray is analytic at radius zero by using
the angle as independent variable. Since a center is excluded, its
displacement has strict constant sign for small positive radii.
Thus the equilibrium is a weak focus in this case. Reversing time
if necessary, we may assume that it repels.

The closed disk is compact and invariant. Every other interior
point has a periodic omega-limit by the Poincar\'e--Bendixson
theorem, since the repeller is the only equilibrium. Each such
periodic orbit encloses the equilibrium by index and intersects
the segment
\[
 x=x_*,\qquad \sqrt{-V(x_*)}\tanh v_*<y\le\sqrt{-V(x_*)}
\]
exactly once. Indeed \(P=B(x_*)(y-\sqrt{-V(x_*)}\tanh v_*)\)
there before any final reversal of time. All crossings are
transverse with the same orientation. The first return is therefore
defined on the entire segment, analytic in its interior and
analytically extendible across the endpoint on the oval.
If the oval were nonisolated, nearby periodic orbits would give
fixed points accumulating at that endpoint. The identity theorem
would make the return the identity on the whole segment, contrary
to repulsion near the equilibrium.
\end{proof}

In the cubic family \(B\) cannot be constant, since then
\(BT-2Hxq\) could never be affine. Thus \(W=1\) satisfies the
lemma's coprimality condition.

\subsection{Moving the slow points}

If all minimizers of \(D\) have the same strict sign of \(J\),
then \(\log\mu\) tends to the corresponding signed infinity as
\(d\uparrow\sqrt{m(z)}\). Indeed, near any one minimizer \(x_*\),
\(D(x)-d^2\le m(z)-d^2+C(x-x_*)^2\). The numerator in
\eqref{eq:quintic-log} is bounded away from zero there, while
the integral on the region of opposite sign stays bounded.
The same reasoning applies to Lemma~\ref{thm:exceptional-quintic-isolation}
with a general \(W\), since the paired integral then has just
one extra factor \(1/W\) in its integrand.

To locate these minima in the cubic case, recall
\(\xi=(x-1)/(r-x)\). Since \(J=(r-1)(rz\xi-1)/(1+\xi)\),
we have to compare their coordinates with \(1/(rz)\). Put
\[
 F(\xi)=(r-1)^2D(x)=
 \frac{(1+r\xi)(1+c\xi/(3r)+z\xi^2)^2}{\xi(1+\xi)^3},\qquad
 L(\xi)=\frac{\xi^2(1+\xi)^4F'(\xi)}{1+c\xi/(3r)+z\xi^2}.
\]
The quartic \(L\) has constant term \(-1\), leading coefficient \(rz\),
and depends affinely on \(z\). For \(0\le a\le1\) and fixed \(r\),
\[
 L(a/(rz))=-1+\frac{r^2-2r+4}{3r^2}a+O_r(z^{-1}).
\]
The error is uniform by the polynomial formula. The fraction is
strictly below one. Thus for large \(z\) every minimizer has \(J>0\).
Varying \(d\) up from zero and using the oddness of \(\log\mu\)
in \(d\) gives every positive multiplier except possibly one.

To attain one with \(d>0\), it suffices to find a second value of
\(z\) for which all minimizers have \(J<0\). Fix
\(d=\rho\sqrt{m(z)}\) with \(0<\rho<1\) sufficiently close to one.
The two log multipliers then have opposite signs. Continuity in
\(z\) gives a zero between them, with isolation by
Lemma~\ref{thm:exceptional-quintic-isolation}.

Put \(\Pi(z)=r(r+2)z^2-(4r^2-5r+4)z+2r+1\).
Its discriminant is \(p(r)\), and
\[
 L(1/(rz))=-\frac{2(r-1)(z+1)}{3r^3z^3}\Pi(z).
\]
First let \(\alpha<r\le8/3\) and choose
\(z=(4r^2-5r+4)/(2r(r+2))\). Then \(L(1/(rz))>0\).
Moreover \(L''\) is a quadratic with positive leading coefficient
and negative discriminant. To check the sign, substitute
\(r=(12/5+8b/3)/(1+b)\) in
\(-r^2(r+2)^2\operatorname{disc}_{\xi}(L'')\).
Multiplication by \((1+b)^8\) gives a polynomial with all nine
coefficients strictly positive. Hence \(L\) crosses zero exactly
once for positive \(\xi\), before \(1/(rz)\). Its corresponding
minimizer has \(J<0\).

For \(r\ge8/3\) choose \(z=1\). For \(\xi>1\),
\(F(\xi)/F(1/\xi)=(1+r\xi)/(r+\xi)>1\).
On \(1/r\le\xi\le1\) the derivative of \(F\) is positive. Indeed
\[
 3r^3(1+b)^4 L\left(\frac{1/r+b}{1+b}\right)
\]
has nonnegative coefficients in \(r-8/3,b\), with strictly positive
constant term and coefficient of \(b^4\) at \(r=8/3\).
Every minimizer again has \(J<0\). This proves attainability for
\(r>\alpha\).

\subsection{The obstruction through the threshold}
\label{sec:quintic-hyperbolic-threshold}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:quintic-multiplier-transition}]
Suppose \(1<r\le\alpha\). We claim that for every fixed \(z>0\) the log multiplier
is strictly increasing on \(-\sqrt{m(z)}<d<\sqrt{m(z)}\).
To prove this, expand \eqref{eq:quintic-log} in powers of \(d\).
The ratio \(d^2/D\) is bounded by \(d^2/m(z)<1\). The first term
of the geometric expansion is absolutely integrable, having at
worst inverse square-root singularities at the endpoints. Hence, for \(d\ne0\),
\[
 \frac{\log\mu}{2d}
 =\sum_{n\ge0}d^{2n}\int_1^r w_n J\,\dd x,\qquad
 w_n=\frac{(-q)^{n-1/2}}{x^{n+3/2}B^{2n+2}}.
\]
To determine the signs of all moments at once set
\[
 L_0=(r-x^2)B+2xqB',\qquad U=\frac{J+L_0}{-q}.
\]
The two endpoint values show that \(U\) is a polynomial in \(x\).
Put \(t=1/(n+1/2)\). The identities
\[
 D^{-1/t}=x(-q)B w_n,\qquad t(D^{-1/t})'=L_0 w_n
\]
show that adding the integral of
\(t[(1-kq/(1+t))D^{-1/t}]'\) to the moment gives
\[
 \int_1^r w_n J\,\dd x
 =\int_1^r w_n(-q)\left[U+k\frac{L_0-tq'xB}{1+t}\right]\,\dd x,
\]
for every real \(k\) independent of \(x\). The added primitive
vanishes at both ends. Since \(0<t\le2\), the bracket interpolates
between \(U+kF_0\) and \(U+kF_2\), where
\[
 F_0=L_0,\qquad F_2=(L_0-2q'xB)/3 .
\]
The weight of \(U+kF_2\) is \(3t/(2(1+t))>0\). We will show that
the first expression is nonnegative and the second strictly positive.

\paragraph{An exact polynomial sign check.}
Use \(k=g/h\) with
\[
 \begin{split}
 c_*&=-4\alpha^3/5+4\alpha^2/5+67\alpha/20-2,\\
 g&=r^2z+4r^2-6rz+6r-4z-1+c_*(r-1),\\
 h&=3r(r-1)(rz+1).
 \end{split}
\]
Set \(x=1+(r-1)v\) after differentiation in \(x\).
For \(i=0,2\), form the polynomials
\[
 \frac{3r}{r-1}(hU+gF_i)=A_i z^2+B_i z+C_i,\qquad
 E_i=4A_iC_i-B_i^2 .
\]
They have no remaining denominators in \(r,v,z\). In particular
\(A_i\) has bidegree \((5,4)\) in \(r,v\), and \(E_i\) has
bidegree \((8,8)\). We check \(A_0,A_2,E_2>0\), \(E_0\ge0\)
on \(1\le r\le\alpha,\ 0\le v\le1\). The only special case is
the last Bernstein row in \(r\) of \(E_0\), namely \(E_0(\alpha,v)\).
It has the exact factorization
\[
 E_0(\alpha,v)=(v-v_*)^2 Z(v),\qquad
 v_*=-4\alpha^3/45-4\alpha^2/45+139\alpha/180+16/45 .
\]

The following are lower bounds on the indicated Bernstein coefficients.
Use the full \(r\)-interval in every bivariate row.
\[
\begin{array}{lccc}
 \text{Polynomial}&v\text{-interval}&
 \text{Number of coefficients}&\text{Lower bound}\\
 A_0 &[0,1]&30&18\\
 A_2 &[0,1]&30&6\\
 E_0\text{, rows }0,\ldots,7 &[0,1]&72&972\\
 Z &[0,1]&7&291114\\
 E_2 &[0,1/2]&81&324\\
 E_2 &[1/2,1]&81&324
\end{array}
\]
Here is a rational procedure for verifying every entry. Substitute
\(r=1+(\alpha-1)s\), \(v=l+(b-l)u\) for the indicated interval
\([l,b]\). For monomial coefficients \(a_{ij}\) in \(s,u\) and
the indicated bidegree \((m,n)\), the entry in row \(k\), column
\(j'\) is
\[
 \sum_{i=0}^k\sum_{j=0}^{j'}
 a_{ij}\frac{\binom{k}{i}\binom{j'}{j}}
 {\binom{m}{i}\binom{n}{j}}.
\]
Use the entire bidegree even when an individual row has smaller degree.
For the last row of \(E_0\), divide by \((v-v_*)^2\) before the
univariate conversion of degree six. Both remainder coefficients
reduce to zero modulo \(p(\alpha)\). Reduce each Bernstein coefficient
to a polynomial of degree at most three in \(\alpha\) modulo the
same relation. In each positive term replace \(\alpha\) by
\(249039901012796/10^{14}\), and in each negative term use
\(249039901012798/10^{14}\). These rational numbers bracket \(\alpha\)
by the signs of \(p\). Taking the minimum of these rational lower
bounds gives the displayed inequalities.

Nonnegativity and partition of unity of the Bernstein basis give the
claimed signs. Completing the square in \(z\) proves the two required
inequalities for the common correction. Every moment is therefore
positive, even at the threshold. Hence the odd power series for
\(\log\mu\) has strictly positive coefficients at every odd degree,
giving the claimed monotonicity. Its only zero is \(d=0\),
which gives a period annulus by
Lemma~\ref{thm:exceptional-quintic-isolation}.
\end{proof}

\subsection{Multiplicity and unfolding near \texorpdfstring{\(r=4\)}{r=4}}
\label{sec:quintic-cyclicity}

A zero of the log multiplier leaves open the order of the return
displacement. We use its second variational equation to determine
the order in a concrete subfamily.

\begin{theorem}\label{thm:quintic-cyclicity}
For every real \(r\) in some open interval containing \(4\), the compact
oval of \(y^2+x^3(x-1)(x-r)=0\) is a limit cycle of multiplicity exactly
two for a real cubic field. Its local cyclicity under cubic perturbations
is two. Arbitrarily small perturbations preserving the quintic give two
hyperbolic cycles of opposite stability, one of them the original oval.
\end{theorem}

\begin{proof}
Take \(z=1\) in \eqref{eq:quintic-normal}. Then
\[
 B=1-\frac{5q}{3r},\qquad H=-\frac{5(5x-4-4r)}{6r},\qquad
 J=(1+r)x-2r .
\]
Restrict \(d\) to \(a=1\le d\le b=5/4\). Set
\[
 h=(r-1)/2,\quad u=x-(r+1)/2,\quad U=u/h,\quad R=-xq,\quad
 G_d=xB^2+d^2q .
\]
We first take \(r=4\). The polynomial \(G_b\) is strictly positive on
\([1,4]\) by the root counts below. Thus \(G_d\ge G_b>0\),
so \(d^2<m(1)\) and the oval is periodic.

\paragraph{The linear return coefficient.}
Formula~\eqref{eq:quintic-log} becomes
\[
 \log\mu(d)=2d\int_1^4\frac{J}{\sqrt R\,G_d}\,\dd x .
\]
To detect its sign at \(d=a,b\), use respectively
\(\sigma_a=1,\ \sigma_b=-1\) and polynomials
\(p_d=10^{-3}\sum_{j=0}^7 c_{dj}U^j\) with rows
\[
\begin{array}{c|rrrrrrrr}
 d & 0&1&2&3&4&5&6&7\\ \hline
 a&4117&843&-3174&-639&498&159&555&-371\\
 b&-3681&-1208&3200&640&-709&152&-804&404
\end{array}
\]
In this table the numbered columns index the coefficients.
Adding \((\sqrt R\,p_d/G_d)'\) to the signed integrand gives numerator
\[
 N_d=\sigma_d J G_d+(R'p_d/2+Rp_d')G_d-Rp_dG_d'
\]
over the positive denominator \(\sqrt R\,G_d^2\), where primes denote
\(x\)-derivatives. The added primitive vanishes at both ends.
The checks below give \(N_a,N_b>0\), hence
\(\mu(a)>1>\mu(b)\).

\paragraph{The quadratic return coefficient.}
Write \(v=y/x^{3/2}\), \(S=u^2+v^2-h^2\),
\(F=xH-3B/2,\ f=F/(xB),\ g=d/(\sqrt x B)\).
Dividing the field by \(x^{3/2}B>0\) gives
\[
 \dot u=(1-gv)v+gS,\qquad \dot v=-(1-gv)u+fS .
\]
In the coordinates \((u,v)=\sqrt{h^2+S}(-\cos\theta,\sin\theta)\),
the angular speed on the oval is \(1-gv>0\) since \(G_d>0\).
In a neighborhood of the oval,
\[
 \frac{\dd S}{\dd\theta}
 =S\,\frac{2(gu+fv)}{1-gv+(gv-fu)S/(h^2+S)}
 =A(\theta) S+E(\theta) S^2+O(S^3).
\]
For \(Y(\theta)=\exp\int_0^\theta A(t)\,\dd t\), variation of constants
gives the return map
\[
 \Pi_d(s)=Y(2\pi)\left(s+s^2\int_0^{2\pi}E Y\,\dd\theta\right)+O(s^3).
\]
At \(\mu(d)=Y(2\pi)=1\) we may replace \(E\) by
\(E+AC+\dd C/\dd\theta\) for any periodic \(C\), since the change in
the integral is \([CY]_0^{2\pi}=0\).

On \(S=0\) set \(w=\sqrt x\,v\), so \(w^2=R\), and put
\[
 \begin{aligned}
 T_*&=xB-dw>0,& M&=dxu+Fw, & A&=\frac{2M}{\sqrt x\,T_*},\\
 L&=\frac{44-56U+76U^2}{1000},&
 K&=\frac{129-49U+75U^2}{1000},& C&=L+Kw .
 \end{aligned}
\]
Differentiating the angular equation at fixed \(\theta\), with
\(\partial_S(u,v)|_{S=0}=(u,v)/(2h^2)\), gives
\[
\begin{aligned}
 Z_d&=h^2\sqrt x\,T_*^2(E+AC+\dd C/\dd\theta)\\
 &=M(T_*-dw+2Fu)
 +u\left[-(B/2+xB')M+F'wT_*-F(Bw+dq)/2\right]\\
 &\quad +h^2\left[2MT_*C+T_*^2(wL'+RK'+R'K/2)\right].
\end{aligned}
\]
This expression has degree at most two in \(d\). Reduce each of
\[
 Z_a,\qquad 2Z_{(a+b)/2}-(Z_a+Z_b)/2,\qquad Z_b
\]
modulo \(w^2-R\) to \(P_i+wQ_i\), with \(i=0,1,2\) in that order.
Put \(D_i=P_i^2-RQ_i^2\). Positivity of \(P_i,D_i\) gives positivity
on both sheets. These three expressions combine to \(Z_d\) with
weights \((1-t)^2,2t(1-t),t^2\), where \(t=(d-a)/(b-a)\).
Consequently \(Z_d>0\) throughout the parameter interval.

\paragraph{Exact univariate checks.}
For each displayed polynomial \(p\), let \(V_p(x)\) count sign variations
after zeros are omitted in the sequence starting with \(p,p'\) and
continuing by negative Euclidean remainders over \(\mathbb Q\) until
the next remainder is zero. Direct substitution and division give
\[
\begin{array}{c|r|r|rr}
 p&\deg p&p(1)&V_p(1)&V_p(4)\\ \hline
 G_b&5&1&2&2\\
 N_a&14&3/500&5&5\\
 N_b&14&27/1000&6&6\\
 P_0&10&12327/8000&5&5\\
 P_1&10&6507/4000&5&5\\
 P_2&10&13701/8000&5&5\\
 D_i\ (i=0,1,2)&20&P_i(1)^2&9&9
\end{array}
\]
All nine endpoint values at \(4\) are also strictly positive by
substitution. Thus Sturm's theorem gives the nine strict signs used above.

\paragraph{Multiplicity and unfolding.}
The analytic multiplier crosses one at some \(d_*\in(a,b)\).
At every such value, \(Y>0\) and \(Z_d>0\) give a strictly positive
quadratic coefficient \(\beta\) in the return map. Hence
\[
 \Pi_d(s)-s=s\left(\mu(d)-1+\beta s+
 O(|d-d_*||s|+s^2)\right).
\]
The implicit function theorem supplies a second simple fixed point
near zero whenever \(d\) is close to \(d_*\) and \(\mu(d)\ne1\).
The double cycle attracts from the inside and repels from the outside
since \(S<0\) inside. The new cycle lies inside when \(\mu(d)>1\)
and outside when \(\mu(d)<1\).
The displacement derivatives at the two fixed points have opposite
signs, so both cycles are hyperbolic and their stabilities are opposite.
For arbitrary sufficiently small cubic perturbations the second
derivative of the displacement stays positive on a short fixed
section by smooth dependence. There can therefore be at most two
nearby cycles, as claimed.

Finally the strict bounds for \(G_b,N_a,N_b,P_i,D_i\) persist for all
\(r\) sufficiently close to \(4\) by continuity on the compact
normalized interval \(-1\le U\le1\). The same proof applies with the
right endpoint \(4\) replaced by \(r\).
\end{proof}

\section{The exceptional quintic is impossible at molecularity three}
\label{sec:quintic-chemical-obstruction}

\begin{theorem}\label{thm:quintic-chemical-obstruction}
No invertible affine placement of a smooth compact oval of
\(y^2+V(x)=0\), with \(V\) quintic, is a positive limit cycle of a
planar trimolecular mass-action field. Weak reversibility is unnecessary.
Consequently a polynomial potential carrying even one such limit cycle
has degree at most four.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:potential-degree-cutoff} and the normal form
\eqref{eq:quintic-normal} reduce the problem to
\[
 q=(x-1)(x-r),\quad V=x^3q,\quad T=5x^2-4(r+1)x+3r,\qquad r>1,
\]
\[
 P=dxq+By,\qquad 2Q=-x^2J+dTy+2Hy^2,\qquad J=BT-2Hxq,
\]
with \(d\ne0\) by Lemma~\ref{thm:exceptional-quintic-isolation}, \(\deg B\le2\), \(\deg H\le1\) and \(J\) affine.
Reflecting \(y\) if necessary makes \(B>0\) on \([1,r]\).
Since \(J(1)<0<J(r)\), a positive constant time scaling gives
\(J=x-u\), \(1<u<r\). In particular
\[
 B(0)=-\frac{u}{3r},\qquad B(1)=\frac{u-1}{r-1},\qquad
 B(r)=\frac{r-u}{r(r-1)} .
\]
The quadratic coefficient of \(B\) is therefore
\[
 A=\frac{3r(r+1)-(4r^2-2r+4)u}{3r^2(r-1)^2}.
\]
When \(A\ge0\), we have \(r<4\) and
\(u\le 3r(r+1)/(4r^2-2r+4)<(r+1)/2\).

\paragraph{The cone at infinity.}
In the original plane the open chemical quadrant is a translated cone.
The sum of the two concentrations has linear part \(L=l x+k y\),
strictly positive on every nonzero direction of the closed cone.
The homogeneous cubic part of its velocity is nonpositive on this cone,
with all monomial coefficients nonpositive in the chemical variables.
At slope \(t=y/x\) the leading field is
\[
 (P_3,Q_3)=x^3\bigl(p(t),(-1+5tp(t))/2\bigr),
 \qquad p(t)=d+At .
\]
It vanishes on the vertical direction, whereas \(lP_3+kQ_3\) cannot
vanish identically, by the coefficients of \(t^2,t,1\) and \(d\ne0\).
Thus no vertical direction is interior to the cone, since a polynomial
with nonpositive coefficients vanishing at a strictly positive point
would be zero. All interior directions have the same sign of \(x\).
Let the vertex have abscissa \(v\). In the rightward case \(v<1\)
and in the leftward case \(v>r\).

Write \([a,b]\) for the slope interval, with infinite endpoints allowed
for vertical sides. A finite side \(y=y_t(x)\) of slope \(t\) has
normal velocity \(R_t(x)=Q(x,y_t(x))-tP(x,y_t(x))\).
On a lower side this is nonnegative, and on an upper side nonpositive.
In fact its coefficients in the distance from the vertex along the ray
have the same weak sign, by the missing-species inequalities.
The smaller slope is lower on a rightward cone and upper on a leftward
one. In both cases the leading coefficients imply
\[
 f(a)\ge0,\qquad f(b)\le0,\qquad f(t)=3tp(t)-1
\]
whenever the respective endpoint is finite. At any finite zero of \(f\)
in the interval the leading field is radial with factor \(x^2p(t)\).
The sign of the total velocity forces \(p(t)<0\), hence \(t<0\).
In particular \(a<0\) for two finite slopes.

If \(b=+\infty\), the vertical ray points up for a rightward cone and
down for a leftward one. The sign of \(lP_3+kQ_3\) as \(t\to+\infty\)
forces \(A\le0\), and \(d<0\) if \(A=0\). Thus \(f\to-\infty\)
and again \(a<0\). At the negative root just found, \(p(t)<0\)
implies \(d<0\) also for \(A<0\).
If \(a=-\infty\), the vertical ray points the other way and the same
leading comparison gives \(A\ge0\).

\paragraph{Two tests for the upper side.}
If a finite upper side is positive over \(0<x<1\), contains that
whole interval in its projection and \(y_t/\sqrt V\) diverges to
\(+\infty\) at both ends, it is impossible. At an interior minimum
we have \(t=y_t T/(2xq)\), and hence
\[
 2R_t=-\frac{J}{xq}(V+y_t^2)>0 .
\]
This rules out a leftward cone with finite \(a\), since the upper
side has negative slope and is positive at \(x=1\). For a leftward
cone with \(a=-\infty\) the upward vertical side forces \(B(v)\le0\)
from \(P(v,y)\le0\) for large positive \(y\). This contradicts
convexity of \(B\) with \(B(0)<0<B(1)\) and \(v>r\).

It remains to consider rightward cones. At \(x=u\) the lower and
upper ordinates lie strictly below and above the two sheets,
respectively. The horizontal velocity is negative on the lower sheet
and positive on the upper one, by periodicity and \(B>0\), and the
signs persist farther out. Since \(J(u)=0\),
\[
 R_t(u)=(C y_t(u)-t)P(u,y_t(u)),\qquad C=\frac{T(u)}{2u q(u)} .
\]
Thus \(C y_t(u)\le t\) on either finite side.
When \(a\) is finite, \(a<0\) gives \(C>0\). When \(a=-\infty\)
we also have \(C>0\), since \(A\ge0\) implies \(u<(r+1)/2\)
and \(T=3q+xq'<0\) there.

Suppose \(b\) is finite. Then \(b>0\), so write the upper side
as \(y_b=b(x-\xi)\), where \(\xi<1\). If the lower side is finite,
write \(y_a=a(x-\eta)\). The last two inequalities give
\(\eta\le u-1/C\le\xi\), hence \(v\le\xi\).
If \(v\le\xi\), we must have \(\xi>0\), since otherwise the first
upper-side test applies, including at \(\xi=0\).
At \(x=\xi\), the upper-side inequality consequently gives
\[
 bd\ \ge\ \frac{\xi(u-\xi)}{2(1-\xi)(r-\xi)}
 \ >\ \frac{\xi}{2(r-\xi)} .
\]

\paragraph{Two finite sides.}
Here \(d>0\) and, writing \(\alpha=-a\), we have
\(A\alpha^2\ge 1/3+d\alpha\). In particular \(A>0\).
Normalize \(l=1\), possible since the horizontal direction is interior.
The top sign at slope zero gives \(k\ge2d>0\), while \(k<1/\alpha\).
At slope \(b\) the same sign gives
\((2\alpha+5b)(d+Ab)<1\).
Writing \(w=b/\alpha\), these bounds imply
\[
 bd<\frac{w(3-5w)}{3(2+5w)}<\frac1{18}
\]
by \(30w^2-13w+2>0\). Hence \(\xi<r/10<2/5\).
The chord joining \(B(0)\) and \(B(1)\) has its zero at
\[
 \frac{(r-1)u}{(r-1)u+3r(u-1)}\ge\frac{r+1}{5},
\]
using the upper bound on \(u\) for \(A\ge0\). Convexity yields
\(B(\xi)<0\). But the upper-side coefficients require
\[
 2R_b'(\xi)=\xi(2u-3\xi)+bd(r-\xi^2)-2b^2B(\xi)\le0,
\]
and every term is positive.

\paragraph{Downward vertical side.}
Here \(a=-\infty\), \(b>0\), \(k<0\) and \(l>0\).
The top sign at slope zero forces \(d<0\), so the upper-side test
forces \(v>\xi\). The vertex ordinate \(y_v=b(v-\xi)\) is positive.
As \(P(v,y)\ge0\) on the downward ray we have \(B(v)\le0\).
Hence \(P(v,y_v)\ge0\) forces \(v\le0\). But then
\(\xi<v\le0\) and the upper-side minimum test applies, a contradiction.

\paragraph{Upward vertical side.}
Now \(b=+\infty\), \(a=-\alpha<0\), \(d=-\delta<0\),
\(A=-e\le0\), and \(\tau=\alpha\delta\ge1/3+e\alpha^2\).
The vertical side requires \(B(v)\ge0\), so \(v>0\) by concavity
and \(B(0)<0<B(1)\). Write the lower side as \(y_a=\alpha(s-x)\).
The vertex condition \(P(v,y_v)\ge0\) implies \(B(v)>0\) and
\[
 0<v<s<1,\qquad
 \alpha^2 B(v)\ge\frac{\tau v(1-v)(r-v)}{s-v}.
\]
In particular \(e v(r-v)/B(v)<(s-v)/(1-v)<1\).
The affine polynomial \(M(x)=B(x)-ex(r-x)\) has \(M(v)>0\)
and \(M(0)<0\). Interpolation at \(0,r\) yields
\[
 u<U=\frac{3rv}{r(r-1)+(4-r)v},\qquad 1<r<4v .
\]
Since \(M(s)>sM(v)/v\),
\[
 B(s)>\frac sv B(v)-es(s-v),\quad
 \alpha^2 B(s)>
 \tau s\left(\frac{(r-v)(1-v)}{s-v}-(s-v)\right)
 =\tau s\left(\frac{(r-s)(1-v)}{s-v}+1-s\right).
\]
Thus the necessary derivative inequality
\[
 0\le2R_a'(s)=s(2u-3s)+\tau(r-s^2)-2\alpha^2B(s)
\]
would imply
\[
 3s(2U-3s)>
 K=\frac{2s(r-s)(1-v)}{s-v}+2s(1-s)-(r-s^2).
\]
Indeed \(K>0\), since \(K(s-v)\) is affine in \(v\) and positive
at \(v=0,s\), and \(\tau\ge1/3\).

For completeness the reverse strict inequality follows by this small
polynomial check. Form
\[
 P_*=(K-3s(2U-3s))(s-v)\bigl(r(r-1)+(4-r)v\bigr).
\]
Put \(v=(1/4+Y)/(1+Y)\), \(s=(v+X)/(1+X)\),
\(r=(1+4vZ)/(1+Z)\), with \(X,Y,Z>0\).
Multiply by \(512(1+Y)^5(1+X)^3(1+Z)^3\).
The coefficient of \(Y^iZ^j\), as a polynomial of \(X\), has only
nonnegative coefficients except in the following rows, listed
in ascending powers of \(X\):
\[
\begin{array}{c|c|rrrr}
 i&j&1&X&X^2&X^3\\\hline
 0&0,1,2,3&108&108&-432&864\\
 1&0&972&540&-864&6048\\
 1&1&3672&3672&-1728&21600\\
 1&2&4428&5724&-864&25056\\
 4&1&6912&6912&-6912&-6912
\end{array}
\]
Multiply the first row by \(\binom3j\). In each of the first four
rows the last three terms together are positive by the negative
quadratic discriminant. For \(i=4\), the coefficients of \(X^2,X^3\)
after summing in \(j\) are respectively
\(6912(1-Z+4Z^2+12Z^3)\) and
\(3456(1-2Z+2Z^2+8Z^3)\), both positive. This proves \(P_*>0\)
and closes the last case.
\end{proof}

\section{Sharpness of the degree bound with prescribed multiplier}
\label{sec:sharp-degree-distant-roots}

\begin{theorem}\label{thm:all-degree-distant-roots}
For each integer \(m\ge3\) there is a single polynomial \(V\) of
degree \(2m-1\) with \(m\) distinct real roots and a smooth compact
oval of \(y^2+V(x)=0\) such that, for every \(\mu>0\), some unrestricted
real field of degree exactly \(m\) has this oval as an isolated
periodic orbit of multiplier \(\mu\). This includes \(\mu=1\).
\end{theorem}

\begin{proof}
We add distant double roots to the quintic with endpoints \(1,4\).
Interpolation keeps the corrected cofactor under control even at
multiplier one.

\paragraph{Interpolation.}
Put \(q=(x-1)(x-4)\), \(N=m-3\) and, for \(L>0\), set
\[
 W=\prod_{i=1}^{N}\left(1+\frac{x}{Li}\right),\qquad
 R=xqW,\quad S=x^2W,\quad V=RS,\quad
 T=V'/S=W(5x^2-20x+12)+2W'xq .
\]
The empty product is one. The compact oval above \([1,4]\) is smooth
because both endpoints are simple roots and \(W>0\) there. Write
\(f=y^2+V\). For \(1/4\le z\le1/2\), let
\[
 J=(1+4z)x-4(1+z),\qquad
 B(\lambda)=J(\lambda)/T(\lambda)\quad(R(\lambda)=0),\qquad
 2H=(BT-J)/R ,
\]
where \(B\) is the interpolating polynomial of degree at most \(m-1\).
At a root \(\lambda\) of multiplicity \(e\) in \(V\),
\(T(\lambda)=eR'(\lambda)\ne0\). Thus \(H\) is polynomial of degree at
most \(m-2\). For each \(d>0\) the field
\[
 P=dR+By,\qquad Q=-SJ/2+dTy/2+Hy^2
\]
has degree \(m\), since \(P(x,0)=dR(x)\). Direct multiplication gives
\[
 \dot f=(dT+2Hy)f,\qquad
 dT+2Hy-\frac{2H}{B}P=\frac{dJ}{B}.
\]

As \(L\to\infty\), on compact \(x\)-intervals and uniformly in \(z\),
\[
 B\longrightarrow B_0=1+(z-1)(x-1)/3-5q/12.
\]
Indeed, in the Lagrange formula the three old nodes \(0,1,4\)
give the quadratic interpolant in the limit. The additional factors
in their basis polynomials tend to one. At each new node \(-Li\),
\(T(-Li)\) has order \(L^2\), the datum is \(O(L^{-1})\), and the
basis polynomial is \(O(L^{-3})\) on compact sets because of the
three old nodes. For \(m=3\) the limiting formula is exact.
Concavity gives \(B_0\ge1/4\) on \([1,4]\), so \(B>0\) there for
large \(L\). Moreover the coefficient of \(x^{m-1}\) in \(B\), divided by
the leading coefficient of \(R\), is
\[
 \sum_{R(\lambda)=0}\frac{J(\lambda)}
 {e_\lambda R'(\lambda)^2}\longrightarrow -\frac5{12}
\]
by Lagrange interpolation, where \(e_\lambda\) denotes the
multiplicity in \(V\). The three fixed nodes give the leading
coefficient of \(B_0\) in the limit, and every other summand is
\(O(L^{-3})\). Thus \(\deg B=m-1\) for large \(L\), uniformly
in \(z\). The two integers in
Lemma~\ref{thm:exceptional-quintic-isolation} are now \(2m-1\)
and \(2m-3\), which are coprime.

\paragraph{Two opposite limits.}
Write
\[
 D=\frac{B^2(-V)}{R^2}=\frac{xB^2}{-q},\qquad
 M(z)=\min_{1<x<4}D(x).
\]
The minimum is positive and continuous in \(z\), since divergence at
both ends is uniform. If \(0<d<\sqrt{M(z)}\), the horizontal speeds
on the two sheets have opposite signs. At the endpoints \(J=BT\ne0\).
The oval is therefore periodic, and isolated by the lemma.

At \(z=1/4\) all minimizers have \(J>0\), and at \(z=1/2\) all
have \(J<0\), for all sufficiently large \(L\). To see this first
use \(D_0=xB_0^2/(-q)\). At \(z=1/4\),
\(D_0(15/4)<2\) and \(D_0>2\) on \((1,5/2]\). At \(z=1/2\),
\(D_0(3/2)<5/2\) and \(D_0>5/2\) on \([2,4)\).
For the interval comparisons substitute \(x=(l+ht)/(1+t)\) into
\((1+t)^5(xB_0^2+cq)\) with
\((l,h,c)=(1,5/2,2),(2,4,5/2)\), respectively.
All six coefficients in each polynomial are positive. These strict
comparisons persist by uniform convergence of the numerators on
the closed intervals. The dividing points \(5/2,2\) are the zeros
of \(J\) in the two cases.

Fix such an \(L\). By the divergence estimate following
Lemma~\ref{thm:exceptional-quintic-isolation}, \(\log\mu\) tends to
\(+\infty\) and \(-\infty\), respectively, as
\(d\uparrow\sqrt{M(z)}\). Its continuous image on the connected
parameter region \(1/4\le z\le1/2,\ 0<d<\sqrt{M(z)}\)
is thus the entire real line.
\end{proof}

\section{Reversible attainment in potential degree \texorpdfstring{\(2m-2\)}{2m-2}}
\label{sec:chemical-even-attainment}

\begin{theorem}\label{thm:chemical-even-attainment}
Fix \(m\ge3\) and \(\varepsilon>0\). There is a rational polynomial
potential of degree \(2m-2\), with two simple real roots and
\(m-2\) distinct real double roots, for which the same oval realizes
every transverse multiplier
\[
  \mu>0,\qquad |\log\mu|\ge\varepsilon
\]
on the complete reversible two-species graph of molecularity at
most \(m\). All rates are positive. Every multiplier in this range is a limit
of multipliers attained with integer rates. The rational affine placement is
independent of \(m,\varepsilon\).
\end{theorem}

In particular the maximum potential degree for a trimolecular
cycle is exactly four, even if one requires reversibility.

\begin{proof}
Put \(w=1-r^2\), \(q=x^2-2x+w\), and take
\[
 S=x\prod_{i=1}^{m-3}(1+\delta_i x),\qquad V=qS^2,\qquad
 R=qS,\qquad T=q'S+2qS'.
\]
Here \(0<r<1/20\) is rational and the \(\delta_i\) will be
distinct positive rationals. Irreducibility
of \(y^2+V\) follows from the simple roots of \(q\). In the
coordinates \(u=x-1,\ v=y/S\) the oval is \(f=u^2+v^2-r^2=0\).
Use chemical coordinates \(X,Y\) given by
\[
 x=-1+X+Y,\qquad y=-1/10-2X+Y/8 .
\]
When \(0<S<6/5\) on the oval interval the oval is strictly inside
the quadrant, since \(|y|\le3/50\) and the two boundary lines
have ordinates \(-1/10-2(x+1)\) and \(-1/10+(x+1)/8\).

\paragraph{Preserving fields.}
Take \(d=-23\). Choose polynomials \(B,C,H,K\) and \(J,L\) with
\[
 BT=RH+J,\qquad CT=RK+L,\qquad
 \deg B\le m-1,\quad \deg C\le m-2,\quad
 \deg J\le2,\quad \deg L\le1 .
\]
Then \(\deg H\le m-2,\ \deg K\le m-3\). Use
\[
 \dot x=P=dR+By+Cy^2,\qquad
 2\dot y=2Q=-SJ+(dT-SL)y+Hy^2+Ky^3 .
\]
This field has degree \(m\). Direct multiplication gives
\[
 (y^2+V)^{\displaystyle\cdot}=(dT+Hy+Ky^2)(y^2+V).
\]
In the coordinates \(u,v\) it takes the form
\[
 \begin{aligned}
 (\dot u,\dot v)&=SM(v,-u)+f(dS,E),\\
 M&=B+(CS-d)v,\\
 2E&=HS-2S'B+(KS^2-2S'CS)v .
 \end{aligned}
\]
If \(S>0\) and \(M\) has strict sign \(\eta=\pm1\) on the closed
disk, the oval is periodic. Its
cofactor in these coordinates is \(2(dSu+Ev)\), and its speed
on the circle is \(r\eta SM\). The divergence theorem gives
\[
 \log\mu=2\eta\iint_{f<0}\operatorname{div}\frac{(dS,E)}{SM}\,\dd u\,\dd v
 =2\eta\iint_{f<0}\frac{N}{SM^2}\,\dd u\,\dd v,
 \qquad N=-dS M_u+E_vM-EM_v .
\]
We construct a segment of fields on which \(N<0\), while \(M\)
can have either strict sign. This lets one reverse the stability of
the oval without reversing any reaction.

\paragraph{The cubic seed.}
For \(m=3\) take
\[
 S=x,\quad B=1+19x-20x^2+\alpha,\qquad C=-69(x-1/2).
\]
Use the quotients and remainders of \(BT,CT\) by \(R\).
At \(r=\alpha=0\), polynomial division gives
\[
 H=36-80x,\quad K=-276,\quad
 J=2(x-1)^2,\quad L=69(1-x).
\]
At \(u=v=0\) we have \(M=\alpha\) and, when \(\alpha=0\),
\(M_u=-21,\ M_v=-23/2,\ E=-22\), giving \(N=-736\).
We next need strict positivity of every coefficient
of the lower normal velocity \(Q+2P\) on \(Y=0\) and of the
upper normal velocity \(P/8-Q\) on \(X=0\), and strict negativity
of all degree-three coefficients of the total velocity \(P\).
At \(r=\alpha=0\), in ascending powers of the nonzero concentration on each side
the normal coefficients are
\[
 \begin{array}{c|rrrr}
 Y=0&25661/125&179/20&20871/20&448\\
 X=0&3891/8000&1/640&379/5120&5/512 .
 \end{array}
\]
In ascending powers of \(Y\) the degree-three coefficients of
\(P\) are \(-259,-233,-37/64,-1701/64\).

Choose a sufficiently small rational \(a>0\) and then a sufficiently
small rational \(r>0\). Uniformly for \(|\alpha|\le a\), the three
coefficient tests hold and on the closed disk we have
\[
 4/5<S<6/5,\qquad -1000<N<-500 .
\]
At \(\alpha=\pm a\) we have \(\pm M>a/2\) throughout the disk.
All these properties hold by continuity. Require also
\(40000r^2/a^2<\varepsilon\), so the formula above gives
\(|\log\mu|<\varepsilon\) at both ends of the segment.

\paragraph{Adding one double root.}
Suppose the preceding strict tests hold on the segment in degree
\(m\). Write \(\rho=[x^m]R=[x^{m-2}]S\), so \(\rho>0\).
For each root \(\lambda\) of \(R\) let \(e_\lambda\) be its
multiplicity in \(V\), and put \(a_\lambda=1/(e_\lambda R'(\lambda)^2)\).
Since \(T(\lambda)=e_\lambda R'(\lambda)\), interpolation gives
\[
 B=R\sum_\lambda\frac{a_\lambda J(\lambda)}{x-\lambda},\qquad
 C=R\sum_\lambda\frac{a_\lambda L(\lambda)}{x-\lambda},\qquad
 \sum_\lambda a_\lambda L(\lambda)=0 .
\]
The last equation is precisely the degree restriction on \(C\).
All weights are positive. Write
\(L=\ell(x-\bar\lambda)\) where \(\bar\lambda\) is the
\(a_\lambda\)-weighted mean of the roots.

Now replace \(S\) by \(S^+=(1+\delta x)S\), for \(\delta>0\)
sufficiently small. Recompute \(R,T\), all weights and the mean.
Keep \(J,d,\ell\) unchanged, set \(L^+=\ell(x-\bar\lambda^+)\)
and use the two interpolation formulas to define \(B^+,C^+\).
They give the required degrees and divisibilities, hence polynomial
\(H^+,K^+\). At each old root the weight acquires the factor
\((1+\delta\lambda)^{-2}\). At the new root \(-1/\delta\) the
weight is \(O(\delta^{2m-2})\) since
\((R^+)'(-1/\delta)=\delta R(-1/\delta)\).
Thus weighted moments through degree two converge to their old
values. In particular \(L^+\to L\). All polynomials converge
coefficientwise to the originals, including \(B,C\) by interpolation
and \(H,K\) by polynomial division starting at the lowest nonzero
power of \(R\), which is always \(wx\).
The convergence is uniform in \(\alpha\) since all interpolation
operations are linear in the input \(J,L\) for each fixed root
list. This preserves the disk bounds, the two endpoint signs and
all normal coefficient signs through degree \(m\).

\paragraph{The new highest degree.}
Put \(n=2m-2,\ j=[x^2]J\), and write
\[
 b=\frac{[x^{m-1}]B}{\rho}=\sum_\lambda a_\lambda J(\lambda),
 \qquad
 c=\frac{[x^{m-2}]C}{\rho}=\sum_\lambda a_\lambda\lambda L(\lambda),
 \qquad p(t)=d+bt+ct^2 .
\]
Convergence of the moments gives \(b^+\to b,\ c^+\to c\) in
the new degrees, with \(\rho^+=\delta\rho\). The homogeneous
parts before the step satisfy
\[
 P_m(1,t)=\rho p(t),\qquad
 2Q_m(1,t)=\rho\bigl(-j-\ell t+ntp(t)\bigr).
\]
After the step \(n\) increases by two. The linear part of the
placement is \((x,y)=(X+Y,-2X+Y/8)\). Thus in chemical coordinates
the degree-\((m+1)\) part of \(P^+\), divided by \(\delta\),
converges coefficientwise to \((X+Y)P_m(X+Y,-2X+Y/8)\),
whose coefficients are all strictly negative. At a side of
slope \(t\), the leading coefficient of \(Q^+-tP^+\), divided by
\(\delta\), tends to
\[
 Q_m(1,t)-tP_m(1,t)+\rho t p(t).
\]
The additional term strengthens the required sign at both
\(t=-2\) and \(t=1/8\), since \(p(t)<0\) there. This closes
the induction, uniformly over the compact segment. All choices of
small parameters can be made rational. For instance one can use
successive halving and bound the polynomials on the disk by
bounding the absolute values of their nonconstant terms on
\(|u|,|v|\le r\). Use these strict coefficient bounds already
at the cubic step, and preserve them by continuity. For a uniform
bound in \(\alpha\) also use \(|\alpha|\le a\) term by term.

\paragraph{Attaining both signs.}
Fix one of the two ends of the segment and move toward the other
until \(M\) first vanishes on the closed disk. It must do so since
the endpoints have opposite signs. At the first zero the integral
of \(1/M^2\) over the disk diverges. Indeed, the limiting polynomial
is Lipschitz, so its absolute value is bounded by a constant times
the distance to the zero, and even at a boundary point the disk
contains a sector there. By Fatou's lemma and the bounds on \(N,S\),
\(\log\mu\) tends to \(-\infty\) starting from \(+a\) and
\(+\infty\) starting from \(-a\). Before the first zero the integral
is continuous, giving the desired range. All these cycles are
hyperbolic. Rational \(\alpha\)'s give dense values on each ray by
continuity and have rational field coefficients.

\paragraph{Positive rates.}
At a source \((i,j)\) use the three counts
\(z=(m-i-j,i,j)\). Lift its chemical coefficient \((a,b)\) to
\(w=(-a-b,a,b)\). The three strict tests say \(w_i>0\)
whenever \(z_i=0\), with the index here ranging over the three
counts. Give every other target a common sufficiently small
positive rational rate, chosen by successive halving until the
residual vector \(w'\) has the same strict inequalities.
Take an integer \(T_0>0\) so large that \(w'+T_0 z\) is
componentwise positive. Add rates \((w'_i+T_0z_i)/m\) to the
three targets \(me_i\), omitting a self arrow if present.
The resulting extra velocity is precisely \(w'\) since its
coordinates sum to zero. When \(\alpha\) is rational, clearing
the denominators globally is a constant change of time and leaves
the multiplier unchanged.
\end{proof}

\section{Conclusions and open questions}

For a quartic potential with four simple real roots and positive
leading coefficient, the two ovals require molecularity four.
The lower bound holds even for directed networks. Which other
quartic curves with two ovals force every trimolecular field
preserving them to vanish?

For directed systems the parity of \(k\) and the spacing of the roots
both matter. What is the largest directed cost among potentials
with \(k\ge5\) wells? If a higher-degree potential takes negative values
beyond the selected wells, can a weakly reversible system attain \(2k-1\)?

The fifteen-pair circuit for the two prescribed ovals is optimal in
their given coordinates. Can fewer pairs suffice for some choice
of field and placement? Our four-cycle examples distinguish the
number of positive periodic orbits from the number on prescribed
algebraic curves. Whether four can all be algebraic in a reversible
tetramolecular system is a separate question.

The cutoff \(2m-1\) is sharp for unrestricted polynomial fields.
At molecularity three the maximum potential degree is four.
For \(m\ge4\), reversible examples attain \(2m-2\). For which
\(m\) can a chemical system attain \(2m-1\)?

\paragraph{Exact verification.}
The programs
\path{analyze_quartic_potential_obstruction.py} and
\path{sage/audit_quartic_potential_obstruction.sage} independently
check the Darboux and coefficient identities. The SymPy program
also checks the axis derivatives, the residual minimum and the
affine parameter maps. The reports
\path{data/quartic_potential_obstruction.json} and
\path{data/quartic_potential_obstruction_sage.json}
retain alternative support and wedge calculations.
The tests in \path{test_quartic_potential_obstruction.py} check
identities and endpoint cases. Those in \path{test_potential_bounds.py}
check the reaction graph, the compression identities, the determinant
bounds for the original and modified fields, and the quintic examples.
The tests in \path{test_fifteen_pairs.py} and
\path{test_quartic_extra_cycles.py} check the circuit and estimates
for the additional cycles. Those in \path{test_quintic_threshold.py}
and \path{test_quintic_cyclicity.py} check the multiplier transition
and local unfolding calculations, as well as the final polynomial
inequality for the vertical side of the chemical cone.
The file \path{test_three_quartic.py} checks the smoothness minor,
the four regions and all 210 rates for the three attracting ovals.
The directed examples for \(3\le k\le7\) are checked in
\path{test_directed_wells.py}.
The finite-field determinants are reproduced in
\path{test_higher_centers.py}. The SageMath program
\path{verify_quartic_center.py} checks the two rational polynomial
determinants and the fifteen-pair circuit at the crossing.
The file \path{test_nine_cycles.py} checks the polynomial, moment
and graph calculations for Theorem~\ref{thm:nine-quartic}.
The interpolation in Theorem~\ref{thm:all-wells-sharp} is also
tested in degrees \(4,6,8,12\) in \path{test_potential_wells.py}.
The same file checks the cubic field and the leading terms in
the double-root construction of Theorem~\ref{thm:chemical-even-attainment}.
The program \path{quartic_multipliers.py} evaluates the integrals
in Theorem~\ref{thm:multiplier-coordinates} for
Figure~\ref{fig:quartic-multipliers}.

\appendix

\section{Decision table for the closed inequalities}
\label{app:strict-to-closed}

Throughout, \(D>0\). The first five groups exclude \(d\ne0\).
A zero of the top polynomial on a strictly positive ray forces
\(a=b=0\) by Lemma~\ref{lem:homogeneous-degenerations}, then
\(d=0\) by the pure facets. The last group rules out \(L\ne0\)
when \(d=0\).

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.34\textwidth}
>{\raggedright\arraybackslash}p{.60\textwidth}@{}}
\toprule
Placement and branch & Decisive inequality or equality\\
\midrule
\endhead
\multicolumn{2}{@{}l}{\textbf{Positive slopes}}\\
\(k,\ell>0\), endpoint equality &
\eqref{eq:positive-endpoints} and \eqref{eq:pure-endpoints} force
\(d=0\) if \(\lambda\mu=0\). Either ray equality gives \(d=0\).\\
\(0<k\le1\) & The pure facets give \(\ell^2-1\ge1/k^2-1\), contrary to \(D>0\).\\
\(\ell<1<k\) & On \(L_3=0\) the top margin is \((k+\rho)d<0\).\\
\(k=0,\ell>0\) & If \(\mu<0\), \eqref{eq:kzero-m12} forces \(m_{21}<0\).
Otherwise \(\lambda=\mu=0\), hence \(q_{30}=-d=0\).\\
\midrule
\multicolumn{2}{@{}l}{\textbf{Horizontal boundary, \(k>0\)}}\\
\(d<0\) & \(\lambda=-4d>0\) puts \(L_3=0\) on a ray of negative top margin.\\
\(d>0,\ k\ge1\) & \(m_{21}<0\) in \eqref{eq:horizontal-rows}.\\
\(d>0,\ k<1,\ x_v\le\xi\) & \(\dot w(\xi)<0\), including \(x_v=\xi\).\\
\(d>0,\ k<1,\ x_v>\xi\) & \(\dot u(0)\ge0\) at the point \(x=0\) forces
\(\nu>0\). Then \(q_{20}\ge0\) gives \(x_v<-3\theta<\xi\).\\
\midrule
\multicolumn{2}{@{}l}{\textbf{Nonpositive slopes, \(s=-\ell\)}}\\
\(s>1\) & \(9T^2>16(s^2-1)C\) gives \(3T\alpha>(s^2-1)\beta\).\\
\(s<1,\ T=0\) & \(J(0)=0\) forces \(J\equiv0\) despite \(J(\xi)>0\).\\
\(s\le1,\ T>0\) & \eqref{eq:axis-derivatives} gives \(\alpha>0\) and \(3T\alpha\le-\delta\beta\le0\).\\
\(s<1,\ T<0\) & \(J''(-a_0)\ge0\) forces \(\alpha>4r/\delta\).\\
\midrule
\multicolumn{2}{@{}l}{\textbf{Opposite slopes, \(k>0>\ell\), reflected to \(x_v\le0\)}}\\
\(d>0\) & The positive root of \(E_w\) gives \(\dot w<0\).\\
\(d<0,\ E_w(x_v)\le0\) & A root in \([x_v,0)\) gives \(\dot w<0\).\\
\(d<0,\ E_w(x_v)>0\) & \(p_{03}\ge0\) forces \(k>1\). A root left of \(x_v\) gives \(\dot u<0\).\\
\midrule
\multicolumn{2}{@{}l}{\textbf{Opposite slopes, \(k=-\kappa<0<\ell\)}}\\
\(\rho\le\kappa\) & Equality gives a zero top ray.
Otherwise \eqref{eq:S2-map} gives \(\rho'>\kappa'\).\\
\(\lambda=0\) & \eqref{eq:residual-lambda} forces \(q_{30}=0\), hence \(d=0\).\\
\(d<0,\ \mu<0\) & The top margin on \(L_3=0\) is \((\rho-\kappa)d<0\).\\
\(d<0,\ \mu\ge0\) & \eqref{eq:residual-p03-sign} forces \(\kappa>1\), hence a positive root with \(\dot u<0\).\\
\(d>0,\ y_v\le0\) & A root in \((-U,0)\) gives \(\dot u<0\), including \(y_v=0\).\\
\(d>0,\ y_v>0,\ e_1\le0\) & At the minimum of \(E_w\), \(J'(x_m)<0\).\\
\(d>0,\ y_v>0,\ e_1>0\) & \(E_w(x_v)<0\) and \(\nu\le4d/z\) give \(q_{10}<0\) in \eqref{eq:Y-q10}.\\
\midrule
\multicolumn{2}{@{}l}{\textbf{The case \(d=0\), after the indicated reflections}}\\
\(k\ge0,\ell>0\) & Top signs force \(\lambda=\mu=0\). The two boundary tests give \(\nu\ge0\) and \(\nu\le0\).\\
\(k,\ell\le0\) & A positive zero on each axis forces \(L\) to vanish on both lines.\\
\(k>0,\ell=0,x_v>0\) & A root of \(E_u\) gives \(L=\lambda u\), then \(q_{30}=0\) gives \(\lambda=0\).\\
\(k>0,\ell\le0,x_v\le0\) & \(L=\mu w\). For \(\mu<0\), \(m_{21}\ge0\) gives \(E_u(x_v)>0\) in \eqref{eq:zero-mixed}.\\
\(k<0<\ell,y_v\le0\) & \(L=\lambda u\). For \(\lambda>0\), \(m_{12}\ge0\) gives \(E_w(x_v)<0\) in \eqref{eq:zero-residual}.\\
\bottomrule
\end{longtable}

\section*{Statements and declarations}

\paragraph{Data and code availability.}
The paper and supporting files share one Zenodo record at
\url{https://doi.org/10.5281/zenodo.25820688}. The SymPy and SageMath identity validators,
machine-readable audit reports, regression tests, \texttt{pyproject.toml},
\texttt{uv.lock} and checksums accompany this
manuscript. The code is released under the Apache License, Version 2.0. The proof is
self-contained. In addition to symbolic checks, a regression test
interpolates the twelve rows directly from the field and tests all
triples of active constraints for feasible rays in four dimensions.
It uses exact arithmetic on 96 sampled placements (seed 25820688).
The sample checks the implementation and plays no role in the proof.
The replay requires \texttt{uv}, Python 3.14 and SageMath
(tested with version 10.9). After extracting \path{verification.tar.gz},
run \texttt{bash replay.sh}
in \path{verification/quartic_chemical_obstruction/} to check the hashes
and run the center verification, the independent SageMath audit of
the quartic obstruction and the Python tests.

\paragraph{Competing interests.}
The author declares no conflict of interest.

\paragraph{Author contributions.}
Kerem Kat is the sole author.

\subsection*{Use of AI}
OpenAI ChatGPT assisted with mathematical exploration, verification-code
development, literature organization, and manuscript drafting and revision.
The claims are supported by the stated proofs and reproducible exact checks;
the author is responsible for the mathematics, code, citations, and final text.

\end{document}